\documentclass{amsart}

\usepackage{tikz-cd}
\usepackage{booktabs,tabularx,array}
\usepackage{xcolor}
\usepackage[hyphens]{url}

\usepackage{amsthm,amsmath,amssymb,amsfonts,dsfont,amscd}
\usepackage[colorlinks, linkcolor=blue, citecolor=blue, urlcolor=blue]{hyperref}
\usepackage[indentafter]{titlesec}
\titleformat{name=\section}{}{\thetitle.}{0.8em}{\centering\scshape}
\usepackage{mathrsfs}
\usepackage{bm}
\usepackage{titlesec}
\numberwithin{equation}{section}
\titleformat{\subsection}[runin]
  {\normalfont\bfseries}{\thesubsection}{1em}{}
\makeatletter    
\def\l@section{\@tocline{1}{0,2pt}{2pc}{8mm}{\ \ }}

\newtheorem{definition}{\textbf{Definition}}[section]
\newtheorem{theorem}[definition]{\textbf{Theorem}}
\newtheorem{corollary}[definition]{\textbf{Corollary}}
\newtheorem{lemma}[definition]{\textbf{Lemma}}
\newtheorem{proposition}[definition]{\textbf{Proposition}}

\theoremstyle{definition}
\newtheorem{example}[definition]{\textbf{Example}}
\theoremstyle{plain}
\newtheorem{remark}[definition]{\textbf{Remark}}
\newtheorem{letterthm}{Theorem}

\newtheorem{lettercor}[letterthm]{Corollary}
\newtheorem*{introsemifiniteRtwo}{Theorem~\ref{app:letterthm semifinite R2}}
\newtheorem*{introgeneralR}{Theorem~\ref{app:letterthm general R action}}

\def\wx{\infty}

\def\d{\mathrm{d}}

\def\prob{\mathrm{Prob}}
\def\BL{B(L^2(M))}

\def\CB{\mathcal{B}}
\def\CP{\mathcal{P}}
\def\CA{\mathcal{A}}
\def\har{\mathrm{Har}}
\def\id {\mathrm{id}}
\def\lag {\langle}
\def\rag {\rangle}

\def\N {\mathbb{N}}
\def\R {\mathbb{R}}
\def\C {\mathbb{C}}

\def\AD{\mathrm{Ad}}

\title[Poisson boundaries, bicentralizers, and Kadison's problem]{A Poisson boundary solution to Connes' bicentralizer conjecture and Kadison's problem on MASA}
\author{Shuoxing Zhou}
\address{Mathematical Institute, University of Oxford, Oxford, United Kingdom}
\email{shuoxing.zhou@maths.ox.ac.uk}

\begin{document}

\begin{abstract}
We develop Poisson boundary theory for general von Neumann algebras with
separable preduals. As an application, we prove that, for every
inclusion $M\subset P$ of countably decomposable von Neumann algebras with a
normal faithful conditional expectation, $M\subset c(P)$ has the weak
Dixmier property, where $c(P)$ is the continuous core of $P$. As direct
consequences, via the characterizations of Haagerup and Marrakchi, we
have a completely new proof of Connes' bicentralizer conjecture and
prove Marrakchi's relative bicentralizer conjecture. We also give a new
proof of the solution to Kadison's problem on maximal abelian subalgebras
for inclusions of von Neumann algebras with expectation.
\end{abstract}
 \maketitle

\section{Introduction}\label{sec:introduction}

\subsection{Connes' bicentralizer conjecture and the weak Dixmier property.}

In the theory of von Neumann algebras, as in many areas of mathematics,
averaging and averagable objects are a central theme of
research. Amenability is the property that describes the possibility of
averaging and is a central property in geometric and ergodic group theory.
A discrete group $\Gamma$ is amenable if and only if there exists a
$\Gamma$-invariant mean on $\ell^\infty(\Gamma)$
\cite{vonNeumann1929Masses}.

For von Neumann algebras, \textbf{amenability} is equivalent to
\textbf{injectivity}. A von Neumann algebra $M\subset B(H)$ is injective
if and only if there exists a conditional expectation from $B(H)$ onto $M$.
The weak Dixmier property is an averaging property of inclusions
of von Neumann algebras. An inclusion $M\subset\CA$ has the \textbf{weak
Dixmier property} if every $x\in\CA$ can be averaged by unitaries of $M$
into the relative commutant $M'\cap\CA$, that is,
$$\overline{\operatorname{conv}}^{\mathrm{w}}\{uxu^*\mid u\in\mathcal U(M)\}\cap(M'\cap\CA)
\ne\emptyset\qquad(x\in\CA).$$
In his celebrated work, Connes \cite{Connes1976Injective} proved that a von Neumann algebra $M\subset B(H)$ with separable
predual is injective if and only if the inclusion $M\subset B(H)$ has the
weak Dixmier property.
These conditions are further equivalent to $M$
being \textbf{hyperfinite}, meaning that it can be approximated by
finite-dimensional subalgebras.
This connects averaging with finite-dimensional approximation and makes
it a tool for the classification of amenable von Neumann algebras.

The classification of von Neumann algebras was a central goal of
the work of Murray--von Neumann \cite{MurrayvonNeumann1936Rings}.
Von Neumann algebras with separable predual decompose as direct integrals
of \textbf{factors}, which are von Neumann algebras $M$ with trivial
center, i.e., $\mathcal Z(M)=M'\cap M=\C1$.
Murray--von Neumann divided factors into types $\mathrm{I}$,
$\mathrm{II}_1$, $\mathrm{II}_\infty$, and $\mathrm{III}$.
A type $\mathrm{I}$ factor is isomorphic to $B(H)$ for some Hilbert space $H$.
A type $\mathrm{II}_1$ factor admits a normal faithful finite trace, while a
type $\mathrm{II}_\infty$ factor admits a normal faithful semifinite trace
$\tau$ with $\tau(1)=\infty$. Type $\mathrm{III}$ factors admit no nonzero
normal semifinite trace.
Murray--von Neumann \cite{MurrayvonNeumann1943Rings} proved that, up to isomorphism,
there is a unique hyperfinite $\mathrm{II}_1$ factor.

Connes \cite{Connes1973Classification} refined this classification by dividing
type $\mathrm{III}$ into types $\mathrm{III}_\lambda$ for $0\leq\lambda\leq1$.
He subsequently classified the amenable factors with separable predual
of types $\mathrm{II}_1$, $\mathrm{II}_\infty$, and $\mathrm{III}_\lambda$
for $0\leq\lambda<1$ \cite{Connes1976Injective}. For the remaining type
$\mathrm{III}_1$ case, Connes \cite{Connes1985Factors} introduced the bicentralizer
conjecture and showed that a positive solution for amenable factors would
imply the uniqueness of the amenable type $\mathrm{III}_1$ factor.
Let $M$ be a countably decomposable von Neumann algebra and let $\phi$ be a
normal faithful state on $M$. The \textbf{bicentralizer}
$\mathrm B(M,\phi)$ consists of the $x\in M$ such that $[x,a_n]\to0$
strongly for every bounded sequence $(a_n)\subset M$ satisfying
$\|a_n\phi-\phi a_n\|\to0$; see Subsection~\ref{sec:centralizers}. Connes'
bicentralizer conjecture states that $\mathrm B(M,\phi)=\C1$
for every type $\mathrm{III}_1$ factor $M$ and every normal faithful state
$\phi$ on $M$.

The finite trace $\tau$ on a type $\mathrm{II}_1$ factor $M$ makes the
analogous bicentralizer statement immediate:
$\mathrm B(M,\tau)=\mathcal Z(M)=\C1$.
More generally, much of the power of averaging in finite von Neumann
algebras comes from the trace: it provides an invariant Hilbert-space
geometry in which convexity produces fixed points.
Type III algebras have no such trace.
For factors with separable predual of type $\mathrm{III}_\lambda$,
$0<\lambda<1$, the periodic modular structure gives a discrete
decomposition as a crossed product of a type $\mathrm{II}_\infty$ factor
by $\mathbb Z$ \cite{Connes1973Classification}.
This reduces many structural questions to the semifinite setting.
Such a periodic reduction is not available in general for type
$\mathrm{III}_1$ factors.
One must therefore find methods that work without either a trace on
the original algebra or such a discrete reduction.
This is one reason why the type $\mathrm{III}_1$ case often presents
the greatest difficulty.

The same difficulty appears in Popa's problem on the weak Dixmier
property (Corollary~\ref{lettercor expectation}) and Kadison's problem
on MASA (Theorem~\ref{letterthm kadison}), discussed below.
For inclusions $M\subset\CA$ with expectation and finite $M$, the weak
Dixmier property follows from classical averaging arguments.
The type $\mathrm{II}_1$ case of Kadison's problem was established by
Popa \cite{Popa1981Kadison} in 1981.
The type $\mathrm{III}_1$ cases of these problems were resolved only
much later, in 2019 and 2026, respectively.

Haagerup \cite[Theorem~2.3]{Haagerup1987Uniqueness} solved the bicentralizer problem for
amenable factors, thereby proving the uniqueness
of the amenable type $\mathrm{III}_1$ factor and completing the
classification of amenable factors with separable predual.
Haagerup \cite[Theorem~3.1]{Haagerup1987Uniqueness} proved that a type
$\mathrm{III}_1$ factor
$M$ with separable predual has trivial bicentralizer if and only if
$M\subset c(M)$ has the weak Dixmier property, where
$c(M)=M\rtimes_{\sigma^\phi}\R$ is the \textbf{continuous core} of $M$.
Here $\sigma^\phi$ is the \textbf{modular automorphism group} associated with
$\phi$; we refer to Subsection~\ref{sec:core-weights} for background on
modular theory and continuous cores.
For amenable $M$, hyperfiniteness allows us to average each element of
$c(M)$ by unitaries of $M$ into $M'\cap c(M)$ in the weak topology,
so $M\subset c(M)$ has the weak Dixmier property and hence $M$ has
trivial bicentralizer.

Houdayer--Marrakchi \cite[Theorem~C]{HM26} recently solved Connes'
bicentralizer conjecture for arbitrary type $\mathrm{III}_1$ factors. Their proof
does not follow Haagerup's approach. It relies on the bicentralizer flow
\cite{AHHM2020Bicentralizer}, on the ergodicity theorems for this flow proved by
Marrakchi \cite[Theorem~D]{Marrakchi2020Full}, \cite[Theorem~C]{Ma26}, and on a
resonance phenomenon, discovered in \cite{HM26}, for the joint action of
the modular flow and the dual bicentralizer flow. In particular, their
proof does not use Haagerup's theorem. It is therefore also a new proof that
amenable type $\mathrm{III}_1$ factors have trivial bicentralizer, and
hence, by \cite{Connes1985Factors}, a new proof of the uniqueness of the
amenable type $\mathrm{III}_1$ factor.

In this paper, we follow Haagerup's approach to give a new proof of
Connes' bicentralizer conjecture, independent of \cite{HM26}.
We prove the weak Dixmier property for $M\subset c(M)$ directly, and
more generally for $M\subset c(P)$ whenever $M\subset P$ admits a
normal faithful conditional expectation, and then apply Haagerup's
characterization. Our proof treats all factors uniformly,
with only minor adjustments between
the finite and properly infinite cases. In particular, the previously
most difficult type $\mathrm{III}_1$ case is treated by the same
argument as the other properly infinite cases, without using any recent
advances in modular and bicentralizer theory.

\begin{letterthm}
\label{letterthm relative bicentralizer}
Let $M\subset P$ be an inclusion of countably decomposable von Neumann
algebras with a normal faithful conditional expectation. Then
$M\subset c(P)$ has the weak Dixmier property. In particular,
$M\subset c(M)$ has the weak Dixmier property.
\end{letterthm}

By the result of Haagerup \cite[Theorem~3.1]{Haagerup1987Uniqueness},
Theorem~\ref{letterthm relative bicentralizer} implies Connes'
bicentralizer conjecture.

\begin{lettercor}[Connes' bicentralizer conjecture {\cite{HM26}}]
\label{lettercor Connes bicentralizer}
Let $M$ be a countably decomposable factor of type $\mathrm{III}_1$. Then
$$\mathrm B(M,\phi)=\C1$$
for every normal faithful state $\phi$ on $M$.
\end{lettercor}

By \cite[Theorem~D]{Ma25}, Theorem~\ref{letterthm relative bicentralizer}
also implies Marrakchi's relative bicentralizer conjecture
\cite[Conjecture~C]{Ma25}, which generalizes Connes' bicentralizer
conjecture. We refer to Subsection~\ref{sec:centralizers} for the
definition of the relative bicentralizer and the statement of the
relative bicentralizer conjecture.

\begin{lettercor}[The relative bicentralizer conjecture]
\label{lettercor relative bicentralizer}
Let $M\subset P$ be an inclusion of countably decomposable von Neumann
algebras with a normal faithful conditional expectation. Then $M\subset P$
satisfies the relative bicentralizer conjecture.
\end{lettercor}

The generating inner ucp maps and cutoff arguments used in the proof of
Theorem~\ref{letterthm relative bicentralizer} also apply to crossed
products by more general actions. We first obtain the following result
for $\R^2$-actions on semifinite von Neumann algebras.

\begin{introsemifiniteRtwo}
Let $M\subset N$ be an inclusion of von Neumann algebras.
Assume that $M$ has separable predual, that $\tau$ is a normal faithful
semifinite trace on $M$, and that $E:N\to M$ is a normal faithful
conditional expectation. Let $\alpha:\R^2\curvearrowright N$ be an
ultraweakly continuous action such that
$$\alpha_t(M)=M,\qquad
\tau\circ\alpha_t|_M=e^{\ell(t)}\tau\qquad(t\in\R^2),$$
with $\ell:\R^2\to\R$ linear.
Then $M\subset N\rtimes_\alpha\R^2$ has the weak Dixmier property.
\end{introsemifiniteRtwo}

Passing to compatible continuous cores and applying Takesaki duality,
we then obtain the following result for general flows.

\begin{introgeneralR}
Let $\mathcal M\subset\mathcal N$ be an inclusion of von Neumann algebras.
Assume that $\mathcal M$ is properly infinite with separable predual and that
$E:\mathcal N\to\mathcal M$ is a normal faithful conditional expectation.
Let $\alpha:\R\curvearrowright\mathcal N$ be an ultraweakly continuous action
such that
$$
\alpha_t(\mathcal M)=\mathcal M,\qquad
E\circ\alpha_t=\alpha_t|_{\mathcal M}\circ E\qquad(t\in\R).
$$
Then $\mathcal M\subset\mathcal N\rtimes_\alpha\R$ has the weak Dixmier property.
\end{introgeneralR}

We present these extensions in Appendix~\ref{app:general-actions} to keep
the main text focused on the direct proof of
Theorem~\ref{letterthm relative bicentralizer} and its bicentralizer
consequences. The appendix explains how the same averaging argument
combines with two-dimensional cutoff estimates and passage to compatible
continuous cores to treat more general actions.

\subsection{The weak Dixmier property via Poisson boundaries.}\label{sec:intro-weak-dixmier-pb}

The Poisson boundary of a group is also an object defined through
averaging. Let $\Gamma$ be a countable discrete group, and let
$\mu\in\prob(\Gamma)$ be a generating probability measure, i.e.,
$\bigcup_{n\geq1}(\operatorname{supp}\mu)^n=\Gamma$. Define the Markov
operator $P_\mu$ on $\ell^\infty(\Gamma)$ by
$$P_\mu(f)(g)=\sum_{s\in\Gamma}\mu(s)f(gs)\qquad(g\in\Gamma).$$
Hence $P_\mu$ can be viewed as a $\mu$-weighted averaging operator. Let
$\har(\Gamma,\mu)=\{f\in\ell^\infty(\Gamma)\mid P_\mu(f)=f\}$
be the space of bounded $\mu$-harmonic functions.

The \textbf{Poisson boundary} of $(\Gamma,\mu)$ is the essentially unique
nonsingular $\Gamma$-probability space $(B,\nu_B)$ such that the Poisson
transform
$$P_{\nu_B}:L^\infty(B,\nu_B)\longrightarrow
\har(\Gamma,\mu),\qquad
P_{\nu_B}(F)(g)=\int_B F(gb)\,\d\nu_B(b)$$
is an isometric isomorphism \cite{Fu63a}.

For example, let $\Gamma$ be a non-elementary hyperbolic group with a
finite generating set $S$, and let $\mu$ be a generating probability
measure supported on $S$. Then its Poisson boundary can be identified
with the Gromov boundary $(\partial_\infty\Gamma,\nu_\infty)$ of the Cayley graph
with respect to $S$, where
$\nu_\infty$ is the hitting measure of the $\mu$-random walk
\cite[Theorems~7.6 and~7.7]{Kai00}.

Another example comes from lattices in semisimple Lie groups.
Furstenberg \cite{Fu67} proved that, for every irreducible lattice $\Gamma<G$ in a
connected semisimple real Lie group with finite center and no compact
factors, there exists a fully supported probability measure $\mu$ on
$\Gamma$ such that the $(\Gamma,\mu)$-Poisson boundary is $(G/P,\nu_P)$,
where $P<G$ is a minimal parabolic subgroup.
A major application of Poisson boundary theory is the proof of
Margulis' superrigidity theorem for irreducible lattices in higher rank
semisimple Lie groups \cite[Chapter~VII]{Mar91}.

Izumi \cite{Izu02,Izu04} developed a noncommutative Poisson boundary
construction for normal ucp maps on von Neumann algebras, motivated by
the study of discrete quantum groups.
Building on Izumi's construction, Das--Peterson \cite{DP20} initiated
Poisson boundary theory for finite von Neumann algebras, which was
subsequently studied in
\cite{Zh23,Zh23b,Zh24,Zh25}. We extend this theory to general von Neumann algebras $M$
with separable preduals. In this general setting, as analogues of
generating probability measures on groups, our main objects are
\textbf{normal, regular, strongly generating (nrsg) hyperstates} on
$B(L^2(M))$ (Definition~\ref{def strong generation}). More concretely
(see Example~\ref{exists nrsg hyperstate}),
given any normal faithful state $\phi$ on $M$ with canonical cyclic vector
$\xi_\phi\in L^2(M)$, we can always construct a normal faithful state
$\varphi$ on $B(L^2(M))$
with $\varphi|_M=\phi$ and sequences $(z_k),(y_k)\subset M$ such that
$$\overline{\C[z_k]}^{\,\mathrm{w}}=\overline{\C[y_k]}^{\,\mathrm{w}}=M,\qquad
\sum_k z_k^*z_k=\sum_k y_ky_k^*=1.$$
The corresponding normal inner ucp maps
$$\CP_\varphi(T)=\sum_k(Jz_k^*J)T(Jz_kJ),\qquad
\CP_\varphi^o(T)=\sum_k y_kTy_k^*$$
satisfy
\begin{equation}\label{eq:intro-hyperstate-representations}
\varphi(T)=\langle\CP_\varphi(T)\xi_\phi,\xi_\phi\rangle
=\langle\CP_\varphi^o(T)\xi_\phi,\xi_\phi\rangle
\qquad(T\in B(L^2(M))).
\end{equation}
Here $J$ is the modular conjugation on $L^2(M)$, and $\C[z_k]$ and
$\C[y_k]$ are the unital subalgebras (rather than the unital $*$-subalgebras)
generated by $(z_k)$ and $(y_k)$, respectively.

Let $\har(\CP_\varphi)=\{T\in B(L^2(M))\mid \CP_\varphi(T)=T\}$.
We define the \textbf{Poisson boundary} $\CB_\varphi$ to be the
von Neumann algebra isomorphic to $\har(\CP_\varphi)$ as operator systems
(Definition~\ref{def:poisson-boundary}). Its existence and uniqueness are
proved in Proposition~\ref{amenability of PB}. Under this identification, $M$ is a
von Neumann subalgebra of $\CB_\varphi$.

For example, let $\Gamma$ be a countable discrete group, let
$\mu\in\prob(\Gamma)$ be a generating probability measure, and let
$(B,\nu_B)$ be its Poisson boundary. For $M=L(\Gamma)$, consider the
hyperstate $\varphi\in B(\ell^2(\Gamma))_*$ defined by
$\varphi(T)=\sum_{g\in\Gamma}\mu(g)\langle T\delta_g,\delta_g\rangle$.
Izumi \cite{Izu04} proved that $M\subset\CB_\varphi$ is naturally
isomorphic to the inclusion
$L(\Gamma)\subset L^\infty(B,\nu_B)\rtimes\Gamma$.

We have the following
sufficient condition for the weak Dixmier property in terms of maps
into $\CB_\varphi$.

\begin{letterthm}[Theorem~\ref{Thm ucp to PB}]\label{letterthm ucp to PB}
Let $M$ be a von Neumann algebra with separable predual, and let $\varphi$
be an nrsg hyperstate on $\BL$ with Poisson
boundary $\CB_\varphi$. Assume that one of the following conditions holds:
\begin{itemize}
\item[(i)] $M$ is properly infinite, i.e.,
$M=M_{\mathrm{I}_\wx}\oplus M_{\mathrm{II}_\wx}\oplus M_{\mathrm{III}}$;
\item[(ii)] $M$ is finite with a normal faithful trace $\tau$, and
$\varphi=\int_{\mathcal U(M)}\langle\,\cdot\,u\xi_\tau,u\xi_\tau\rangle\,\d\mu(u)$
for some $\mu\in\prob(\mathcal U(M))$.
\end{itemize}
Then every W$^*$-inclusion $M\subset\CA$ equipped with a normal faithful
ucp map $\CP:\CA\to\CB_\varphi$ satisfying $\CP|_M=\id_M$ has the weak
Dixmier property.
\end{letterthm}

As a direct corollary, we give a new proof of the weak Dixmier property
for W$^*$-inclusions with a normal faithful conditional expectation,
a problem posed by Popa \cite[Remark~1.5]{Pop99} and solved by
Marrakchi \cite{Mar19}.

\begin{lettercor}[{\cite{Pop99,Mar19}}, Corollary~\ref{cor expectation}]\label{lettercor expectation}
Let $M\subset\CA$ be an inclusion of countably decomposable von Neumann
algebras with a normal faithful conditional expectation. Then
$M\subset\CA$ has the weak Dixmier property.
\end{lettercor}

We also prove a semifinite version of
Theorem~\ref{letterthm ucp to PB}, replacing the normal faithful ucp map
into $\CB_\varphi$ by a normal faithful semifinite $M$-bimodular positive
map $\mathcal{T}:\CA_+\to\widehat{\CB_\varphi}_+$, with the averaging
conclusion for positive elements $x$ such that $\mathcal{T}(x)$ is bounded
(Theorem~\ref{Thm semifinite map}). In particular, we have a new proof
of the weak Dixmier result of Isono \cite{Iso25} for inclusions $M\subset\CA$
of countably decomposable von Neumann algebras with a normal faithful semifinite
operator-valued weight (Corollary~\ref{cor OVW}).

The proof of Theorem~\ref{letterthm ucp to PB} is rather simple.
We explain the key case where $M$ is properly infinite with separable
predual, and there is a normal faithful conditional expectation
$E:\CA\to M$. Fix a normal faithful state $\phi$ on $M$ and take an
nrsg hyperstate $\varphi$ extending $\phi$ as above. Using the
coefficients $(y_k)$ of $\CP_\varphi^o$, we define the normal $M$-inner
ucp map
$$Q:\CA\to\CA,\qquad Q(a)=\sum_k y_kay_k^*\qquad(a\in\CA),$$
and let $\har(Q,\CA)=\{a\in\CA\mid Q(a)=a\}$.
We first prove that $\har(Q,\CA)=M'\cap\CA$.

Define $\varphi_\CA=\phi\circ E$.
For $a\in\CA$ with $Q(a)=a$, by Kadison's inequality we have
$$Q(aa^*)-aa^*=Q(aa^*)-Q(a)Q(a)^*\geq0.$$
By (\ref{eq:intro-hyperstate-representations}),
$\phi\circ Q|_M=\phi$. Since $E$ is $M$-bimodular, we also have
\begin{equation}\label{eq:intro-weight-preserving}
\varphi_\CA\circ Q=\phi\circ E\circ Q
=\phi\circ Q\circ E=\phi\circ E=\varphi_\CA.
\end{equation}
Hence $\varphi_\CA(Q(aa^*)-aa^*)=0$, and by faithfulness we have
$Q(aa^*)=aa^*$. Since $Q(a^*)=a^*$, we have
\begin{equation}\label{eq:intro-commutator}
\begin{aligned}
&\sum_k(y_ka-ay_k)(y_ka-ay_k)^*\\
={}&\sum_k\bigl(y_kaa^*y_k^*-y_kay_k^*a^*
-ay_ka^*y_k^*+ay_ky_k^*a^*\bigr)\\
={}&Q(aa^*)-Q(a)a^*-aQ(a^*)+aa^*=0.
\end{aligned}
\end{equation}
Hence $y_ka=ay_k$ for every
$k$. Since $\C[y_k]$ is weakly dense in $M$, we have
$a\in M'\cap\CA$, proving $\har(Q,\CA)=M'\cap\CA$.

For every $a\in\CA$, any weak cluster point of the Ces\`aro averages
$(1/n)\sum_{j=0}^{n-1}Q^j(a)$ lies in $\har(Q,\CA)=M'\cap\CA$.
If $y_k=\|y_k\|u_k$ with $u_k\in\mathcal U(M)$,
these averages would lie in the weakly closed
convex hull of the unitary orbit of $a$, giving the weak Dixmier
property for $M\subset\CA$ directly. In general, the coefficients
$(y_k)$ need not have this form. Nevertheless, the same argument shows
that $M\subset\CA$ has the inner UCP-Dixmier property defined below.

\begin{definition}\label{def:intro-inner-ucp-dixmier}
Let $M\subset\CA$ be a W$^*$-inclusion. A ucp map $\CP:\CA\to\CA$ is called
\textbf{$M$-inner} if
$$\CP(a)=\sum_k z_kaz_k^*,\qquad \sum_k z_kz_k^*=1,$$
for a sequence $(z_k)\subset M$. We say that $M\subset\CA$ has the
\textbf{inner UCP-Dixmier property} if, for every $a\in\CA$,
$$\overline{\{\CP(a)\mid \CP\text{ is an }M\text{-inner ucp map}\}}^{\mathrm{w}}
\cap(M'\cap\CA)\ne\emptyset.$$
\end{definition}

Indeed, each Ces\`aro averaging map $(1/n)\sum_{j=0}^{n-1}Q^j$
is $M$-inner, so $M\subset\CA$ has the inner UCP-Dixmier property.

We prove that the two properties are equivalent when $M$ is properly
infinite, which completes the proof in the case considered above.
The proof uses proper infiniteness to pass from inner ucp maps to unitary
averages, an idea similar to that used by Haagerup
\cite[Section~2]{Haagerup1985Injectivity}.

\begin{letterthm}[Theorem~\ref{Thm inner UCP eq to Dixmier}]
\label{letterthm inner UCP eq to Dixmier}
Let $M\subset\CA$ be a W$^*$-inclusion such that $M$ is properly infinite.
Then $M\subset\CA$ has the weak Dixmier property if and only if it has
the inner UCP-Dixmier property.
\end{letterthm}

To summarize, the Poisson boundary theory provides inner ucp maps
with the properties needed to prove the inner UCP-Dixmier property
in Definition~\ref{def:intro-inner-ucp-dixmier}; when $M$ is properly
infinite, we then apply Theorem~\ref{letterthm inner UCP eq to Dixmier}
to obtain the weak Dixmier property.

\subsection{Proof strategy for Theorem~\ref{letterthm relative bicentralizer}.}

Let $M\subset P$ be a W$^*$-inclusion with a normal faithful conditional
expectation $E:P\to M$ as in
Theorem~\ref{letterthm relative bicentralizer}. The proof of the weak
Dixmier property for $M\subset c(P)$ is in the same spirit as the
preceding argument, with modular-theoretic adaptations to the special
case $\CA=c(P)$.

We again focus on the key case where $M$ is properly infinite with
separable predual. Fix a normal faithful state $\phi$ on $M$, and let
$\rho=\phi\circ E$. We take a more special nrsg $(M,\phi)$-hyperstate
$\varphi$ with symmetry from Example~\ref{exists nrsg hyperstate}.
Let $\CA=c_\rho(P)$, and define $Q(x)=\sum_k y_kxy_k^*$ ($x\in\CA$)
using the coefficients $(y_k)$ of $\CP_\varphi^o$.
As in Subsection~\ref{sec:intro-weak-dixmier-pb}, to prove the weak
Dixmier property for $M\subset\CA$, we only need to prove that
$\har(Q,\CA)=M'\cap\CA$.

Let $\mathcal T:\CA_+\to\widehat P_+$ be the canonical normal faithful
semifinite operator-valued weight of the continuous core. Define
$\varphi_\CA=\rho\circ\mathcal T$, the dual weight of $\rho$; see
Subsection~\ref{sec:core-weights}.
By (\ref{eq:intro-commutator}), to prove $\har(Q,\CA)=M'\cap\CA$,
we only need to prove that $Q(aa^*)=aa^*$ for every $a\in\har(Q,\CA)$.
Fix such an $a$, and let $d:=Q(aa^*)-aa^*\geq0$.

As in (\ref{eq:intro-weight-preserving}), we have
$\varphi_\CA\circ Q=\varphi_\CA$.
Intuitively, this would give
$\varphi_\CA(d)=\varphi_\CA(Q(aa^*))-\varphi_\CA(aa^*)=0$,
but this calculation is justified only when $\varphi_\CA(aa^*)<\infty$.
Instead, Lemma~\ref{lem:positive-localization} shows that, for every
$0\ne d'\in\CA_+$, there exists $x'\in\CA_+$ such that
$0\ne x'\leq d'$ and $0<\varphi_\CA(x')<\infty$.
Hence we only need to prove that every $x\in\CA_+$ satisfying
$x\leq d$ and $\varphi_\CA(x)<\infty$ must satisfy $x=0$.
Since $x\leq d=Q(aa^*)-aa^*$ and
$\sum_{k=0}^{n-1}Q^k(d)=Q^n(aa^*)-aa^*$, we have
$$\sum_{k=0}^{n-1}Q^k(x)\leq C1\qquad\text{with }C=\|a\|^2\qquad(n\geq1).$$
We prove in Lemmas~\ref{lem:partial-sum-estimate}
and~\ref{lem:cutoff-estimates} that such an $x$ must be $0$.

The estimates use a noncommutative analogue of the classical cutoff
argument for recurrence of symmetric Markov operators; see
\cite[Section~1.6, Theorem~1.6.3]{FOT11}.
To explain this argument, we present a commutative model in which
$L^\infty(\R,\d t)$, equipped with the weight induced by Lebesgue measure,
plays the role of $(\CA,\varphi_\CA)$. Our choice of a symmetric measure
$\nu\in\prob(\R)$ corresponds to the choice of a symmetric nrsg hyperstate
$\varphi$.

\begin{proposition}\label{prop:commutative-recurrence-model}
Let $\nu\in\prob(\R)$ be symmetric, and assume that
$m_2=\int_\R s^2\,\d\nu(s)<\infty$. Define the Markov operator $Q$ on
$L^\infty(\R,\d t)$ by
$$Q(b)(t)=\int_\R b(t+s)\,\d\nu(s)\qquad(b\in L^\infty(\R,\d t)).$$
Let $x\in L^\infty(\R,\d t)_+$ with $\int_\R x(t)\,\d t<\infty$.
If there exists $0\leq C<\infty$ such that
\begin{equation}\label{eq:commutative-bounded-sums}
\sum_{k=0}^{n-1}Q^k(x)\leq C1\qquad(n\geq1),
\end{equation}
then $x=0$.
\end{proposition}

\begin{proof}
We first prove that $Q$ preserves the integral and is a self-adjoint
contraction on $L^2(\R)$ (cf. Lemma~\ref{lem:pairing}). Tonelli's theorem
and translation invariance give $\int_\R Q(b)\,\d t=\int_\R b\,\d t$
for $b\in L^1(\R)_+$. By Kadison's inequality, we then have
$\|Q(b)\|_2\leq\|b\|_2$ for $b\in L^2\cap L^\infty(\R)$, and hence on
$L^2(\R)$ by density. Since $\nu$ is symmetric, $Q$ is self-adjoint, so $1-Q\geq0$.

We may assume that $\int_\R x\,\d t>0$.
Take a real $f\in C_c^\infty(\R)$ with
$0\leq f\leq1$, equal to $1$ near $0$, even and nonincreasing in $|t|$.
Let $F_R(t)=f(t/R)$ for $R\geq1$. Then $F_R\nearrow1$ pointwise
$(R\to\infty)$ and $\int_\R F_R\,\d t<\infty$.

We next prove the partial-sum estimate
(cf. Lemma~\ref{lem:partial-sum-estimate})
\begin{equation}\label{eq:commutative-pairing-bound}
\int_\R x\,\d t\leq\liminf_{R\to\infty}C\|(1-Q)^{1/2}F_R\|_2^2.
\end{equation}
Let $a_n=\sum_{k=0}^{n-1}Q^k(x)$. Then $0\leq a_n\leq C1$,
$\int_\R a_n\,\d t=n\int_\R x\,\d t$, and $a_n\in L^1\cap L^\infty(\R)\subset L^2(\R)$.
Since $(1-Q)a_n=x-Q^n(x)$,
$$\|(1-Q)^{1/2}a_n\|_2^2=\int_\R a_n\bigl(x-Q^n(x)\bigr)\,\d t\leq C\int_\R x\,\d t.$$
For fixed $R$, by the Cauchy--Schwarz inequality we therefore have
\begin{equation}\label{eq:commutative-partial-cutoff}
\left|\int_\R F_R\bigl(x-Q^n(x)\bigr)\,\d t\right|^2\leq C\left(\int_\R x\,\d t\right)\|(1-Q)^{1/2}F_R\|_2^2.
\end{equation}
By (\ref{eq:commutative-bounded-sums}) and monotone convergence,
$$\sum_{n=0}^\infty\int_\R F_RQ^n(x)\,\d t\leq C\int_\R F_R\,\d t<\infty.$$
Hence $\int_\R F_RQ^n(x)\,\d t\to0$ $(n\to\infty)$, so
by (\ref{eq:commutative-partial-cutoff}) we have
$$\left(\int_\R F_Rx\,\d t\right)^2\leq C\left(\int_\R x\,\d t\right)\|(1-Q)^{1/2}F_R\|_2^2.$$
Dominated convergence as $R\to\infty$ and division by
$\int_\R x\,\d t>0$ give (\ref{eq:commutative-pairing-bound}).

We now prove the cutoff estimate (cf. Lemma~\ref{lem:cutoff-estimates}).
Expanding the squared difference, for $b\in L^2(\R)$ we have
\begin{equation}\label{eq:commutative-difference}
\|(1-Q)^{1/2}b\|_2^2=\frac12\int_\R\|b(\,\cdot\,+s)-b\|_2^2\,\d\nu(s).
\end{equation}
The fundamental theorem of calculus and the Cauchy--Schwarz inequality give
\begin{equation}\label{eq:commutative-translation}
\|F_R(\,\cdot\,+s)-F_R\|_2\leq|s|\|F_R'\|_2=\frac{|s|}{\sqrt R}\|f'\|_2\qquad(s\in\R).
\end{equation}
Recall that $m_2=\int_\R s^2\,\d\nu(s)<\infty$.
By (\ref{eq:commutative-difference}) and (\ref{eq:commutative-translation}), we have
\begin{equation}\label{eq:commutative-cutoff-bound}
\|(1-Q)^{1/2}F_R\|_2^2\leq\frac{\|f'\|_2^2}{2R}\int_\R s^2\,\d\nu(s)=\frac{m_2\|f'\|_2^2}{2R}.
\end{equation}
Hence $\|(1-Q)^{1/2}F_R\|_2^2\to0$ $(R\to\infty)$, so
by (\ref{eq:commutative-pairing-bound}) we have $\int_\R x\,\d t=0$ and $x=0$.
\end{proof}

\begin{remark}
Symmetry of $Q$ is essential in
Proposition~\ref{prop:commutative-recurrence-model}. Indeed, let
$S(f)(t)=f(t-1)$ be the nonsymmetric translation on $L^\infty(\R)$,
and let $x=\mathds{1}_{[0,1)}$. Then $x\ne0$, but
$$\sum_{n=0}^\infty S^n(x)=\mathds{1}_{[0,\infty)}\leq1.$$
This is why our proof of Theorem~\ref{letterthm relative bicentralizer}
uses the symmetric nrsg hyperstate constructed in
Example~\ref{exists nrsg hyperstate}, whereas the argument in
Subsection~\ref{sec:intro-weak-dixmier-pb} works with an arbitrary nrsg
hyperstate.
\end{remark}

\subsection{Kadison's problem on MASA.}

Our Poisson boundary theory has another important application: a new and
highly simplified proof of the solution to Kadison's problem on maximal
abelian subalgebras (MASA). In 1967, Kadison \cite{Kadison1967Problems} asked
whether, for every inclusion of factors $M\subset P$ with $M'\cap P=\C1$,
there is a maximal abelian subalgebra $A\subset M$ which is maximal
abelian in $P$, that is, $A'\cap P=A$. In 1981, Popa \cite{Popa1981Kadison} answered
this question affirmatively when $M$ is of type $\mathrm{II}$ and there
is a normal faithful conditional expectation from $P$ onto $M$, by
constructing the desired maximal abelian
subalgebra as the limit of an increasing sequence of finite-dimensional
abelian subalgebras. Ge--Popa \cite[Corollary~5.1]{GP98} showed that the answer
can be negative without such a conditional expectation, even when $M$
is a type $\mathrm{II}_1$ factor and $P$ is a type $\mathrm{II}_\infty$
factor, and asked whether the existence of a normal
faithful conditional expectation suffices for factors of arbitrary type;
see the discussion after \cite[Corollary~5.1]{GP98} and
\cite[Problem~7.6]{Popa2021Ergodic}. Marrakchi \cite[Theorem~A]{Ma25} solved
this problem when $M$ is not of type $\mathrm{III}_1$, or when $M$ is a
type $\mathrm{III}_1$ factor with trivial bicentralizer. Marrakchi \cite[Theorem~A(2)]{Ma26} completed the solution for arbitrary
type $\mathrm{III}_1$ factors, by reducing to the
case of approximately finite-dimensional subalgebras
\cite[Theorem~B]{Ma26}, which relies on the ergodicity of the relative
bicentralizer flow \cite[Theorem~C]{Ma26}.

We give a new proof of the solution to Kadison's problem, different from
the proofs of Marrakchi \cite{Ma25,Ma26}. As in our proof
of Theorem~\ref{letterthm relative bicentralizer}, we treat all factors
uniformly, with only minor adjustments for finite factors and factors of
type $\mathrm{I}_\infty$. In particular, the most difficult type
$\mathrm{III}_1$ case is treated by the same argument as the other
continuous properly infinite cases, without using any recent advances in
modular and bicentralizer theory. Moreover, this proof is completely
independent of our proof of the bicentralizer conjecture
(Theorem~\ref{letterthm relative bicentralizer}
and Corollaries~\ref{lettercor Connes bicentralizer}
and~\ref{lettercor relative bicentralizer}).

\begin{letterthm}[{\cite{Popa1981Kadison,Ma25,Ma26}}]\label{letterthm kadison}
Let $M\subset P$ be an inclusion of von Neumann algebras with separable preduals.
Assume that $M'\cap P=\mathcal Z(M)$ and that there is a normal faithful
conditional expectation $E:P\to M$. Then there is an abelian von
Neumann subalgebra $A\subset M$ such that
$$A'\cap P=A.$$
\end{letterthm}

We briefly explain the proof of Theorem~\ref{letterthm kadison} in the
key case where $M$ is continuous and properly infinite. Let $Q$ be the
map of Subsection~\ref{sec:intro-weak-dixmier-pb} for $\CA=P$, that is,
$Q(x)=\sum_ky_kxy_k^*$ $(x\in P)$. The argument given there shows that
$\har(Q,P)=M'\cap P=\mathcal Z(M)$. Hence the Ces\`aro means
$C_n=(1/n)\sum_{\ell=0}^{n-1}Q^\ell$ satisfy $\|\theta\circ C_n\|\to0$
for every $\theta\in P_*$ with $\theta|_{\mathcal Z(M)}=0$
(Corollary~\ref{cor:kadison-predual}). The key point is that we use these
Ces\`aro means to construct matrix algebras in $M$. Each $C_n$ is a
normal $M$-inner ucp map. Since $M$ is properly infinite,
Lemmas~\ref{lem:kadison-truncation} and~\ref{lem:kadison-endomorphism}
approximate $\theta\circ C_n$ by $\theta\circ\alpha$, where $\alpha$ is a
normal unital injective endomorphism of $P$ with $\alpha(P)=F'\cap P$ for
a unital full matrix algebra $F\subset M$. Since
$\|\theta|_{F'\cap P}\|=\|\theta\circ\alpha\|$, for such $\theta$ and
every $\varepsilon>0$ we have a unital full matrix algebra
$F_{\theta,\varepsilon}\subset M$ such that
$\|\theta|_{F_{\theta,\varepsilon}'\cap P}\|<\varepsilon$
(Proposition~\ref{prop:kadison-matrix}). This construction replaces the
passage used by Marrakchi \cite[Theorem~B]{Ma26} through an approximately
finite-dimensional subalgebra with the same relative commutant,
where the ergodicity of the relative bicentralizer flow
\cite[Theorem~C]{Ma26} was used.

Once the matrix algebras $F_{\theta,\varepsilon}$ are constructed, the
remaining argument follows the well-established route of Popa
\cite{Popa1981Kadison}. We pass from $F_{\theta,\varepsilon}$ to
finite-dimensional abelian subalgebras $D\subset M$ with
$\|\theta|_{D'\cap P}\|<\varepsilon$. Along a norm dense sequence
$(\theta_j)$ in $\{\theta\in P_*\mid\theta|_M=0\}$, we then construct
finite-dimensional abelian subalgebras $D_1\subset D_2\subset\cdots$ of
$M$ such that $A_0=\bigvee_nD_n$ satisfies $\theta_j|_{A_0'\cap P}=0$ for
every $j$. Hence $A_0'\cap P\subset M$, and every maximal abelian
subalgebra $A$ of $M$ containing $A_0$ satisfies $A'\cap P=A$.

\subsection*{Independent and concurrent work.}
Our solution to the relative bicentralizer conjecture
(Theorem~\ref{letterthm relative bicentralizer} and
Corollary~\ref{lettercor relative bicentralizer}) was obtained in parallel
with and independently of the concurrent work \cite{OAI26}, using a
completely different approach. Their proof builds on \cite{HM26}, while
ours is based on the Poisson boundary techniques developed here.

\subsection*{Acknowledgments.}
The author thanks Cyril Houdayer, Amine Marrakchi, Soham Chakraborty and Stuart White for many helpful discussions and encouragement. Proposition~\ref{exists Pphi} benefited
from a short note written by Soham Chakraborty and Se-Jin (Sam) Kim.
Theorem~\ref{Thm inner UCP eq to Dixmier} benefited from a discussion
with Amine Marrakchi during the author's visit to ENS Lyon in October 2025.

\subsection*{AI-assisted research methodology.}
It is well known that AI can help solve a given problem by identifying
techniques whose relevance had previously gone unnoticed. Our solution to
the relative bicentralizer conjecture, however, illustrates the reverse
process: starting from a given body of techniques, AI helped identify a solvable
problem whose connection with these techniques the author had not
previously noticed.

The underlying Poisson boundary theory in Section~\ref{sec:poisson-boundaries}
and the weak Dixmier arguments through Section~\ref{sec:isono-theorem}
were developed by the author
between February 2025 and May 2026, benefiting from helpful discussions
with Cyril Houdayer, Amine Marrakchi, and Soham Chakraborty, and with
limited assistance from the \$20 version of Gemini 3.1 Pro during April
2026 for language editing only (in the current version).
GPT-6 Astra was subsequently used to help
identify and repair gaps in this draft.

In September 2026, the author began using GPT-6 Astra to investigate
whether every type $\mathrm{II}_1$ factor admits a type $\mathrm{III}_1$
Poisson boundary, a question that had interested the author since the
early stages of his doctoral studies. This investigation did not resolve
the original question. The author then asked the model to consider the
weaker conclusion that every type $\mathrm{II}_1$ factor admits an
irreducible embedding into the hyperfinite type $\mathrm{III}_1$ factor.
This led to a construction using Poisson boundaries and crossed products.
To extend this construction to arbitrary continuous factors, the author
supplied the model with his existing manuscript on Poisson boundaries of
type $\mathrm{III}$ factors. The model then helped develop the corresponding
embedding arguments. To keep this paper concise and focused, these
irreducible embedding results are not included in the present version.
We refer interested readers to a preliminary version of the paper \cite{hexagon:2610.00134v2}.

Having recognized Poisson boundaries as an extremely powerful tool,
the author then asked GPT-6 Astra on 26 September 2026 which other open
problems might be solved using the existing Poisson boundary theory. The
model suggested three problems that were still open at the time, before
OpenAI's public release on 6 October 2026:
\begin{enumerate}
\item the relative bicentralizer conjecture;
\item the free group factor problem;
\item the vanishing cohomology conjecture of Kadison--Ringrose.
\end{enumerate}
The author chose the relative bicentralizer conjecture for further study.
The investigation proceeded smoothly and yielded a proof on 27 September
2026, since most of the tools needed for the proof had already been
developed in the Poisson boundary manuscript.
The author later also asked GPT-6 Astra to investigate the other two
problems, but neither attempt was successful. In particular, for the free
group factor problem, the author had steered the investigation in the
wrong direction by seeking to prove nonisomorphism.

Following the successful treatment of the weak Dixmier property for
inclusions with expectation and the relative bicentralizer conjecture,
the author recognized the parallels between these two problems: both are
formulated for general von Neumann algebras, with classical type
$\mathrm{II}_1$ cases but extremely difficult type $\mathrm{III}_1$ cases.
The author himself then identified Kadison's problem on MASA as another
problem in a similar situation. On 9 October 2026, with AI assistance, the author obtained a
substantially simplified proof of the solution to Kadison's problem using
inner ucp maps associated with Poisson boundaries.

Lean was also used to check a formalization of a short note consisting of
the preliminaries in Subsection~\ref{sec:core-weights},
Example~\ref{exists nrsg hyperstate},
Theorem~\ref{Thm inner UCP eq to Dixmier}, and the whole of
Section~\ref{sec relative bicentralizer}. These components form the main
line of the proof of Theorem~\ref{letterthm relative bicentralizer}.
Results from the published literature were taken as explicit assumptions.

The author is responsible for the mathematical claims, citations, and
final presentation.

\setcounter{tocdepth}{1}
\tableofcontents

\section{Preliminaries}\label{sec:preliminaries}
\subsection{The standard form of von Neumann algebras.}

Let $M$ be a countably decomposable von Neumann algebra. Following \cite{Ha75},
the standard form of $M$ is a quadruple $(M,H,J,P)$ such that $H$ is a
Hilbert space with $M\subset B(H)$; $J:H\to H$ is an anti-unitary with
$J^2=1$; $P\subset H$ is a self-dual cone, i.e., its dual cone
$P^{\mathrm{o}}:=\{\xi\in H\mid\langle\xi,\eta\rangle\geq0,\ \forall\eta\in P\}$
satisfies $P^{\mathrm{o}}=P$; and the following conditions hold:
\begin{itemize}
    \item[(1)] $JMJ=M'\cap B(H)$;
    \item[(2)] $JcJ=c^*$ for any $c\in\mathcal Z(M)$, the center of $M$;
    \item[(3)] $J\xi=\xi$ for any $\xi\in P$;
    \item[(4)] $a(JaJ)P\subset P$ for any $a\in M$.
\end{itemize}
The standard form is unique up to unitary equivalence. Assume that
$(M,\tilde H,\tilde J,\tilde P)$ is another quadruple satisfying the
above conditions. Then there exists a unique unitary $u:H\to\tilde H$
such that
\begin{itemize}
    \item[(a)] $\pi_{\tilde H}(a)=u\pi_H(a)u^*$ ($a\in M$), where
    $\pi_H:M\to B(H)$ and $\pi_{\tilde H}:M\to B(\tilde H)$ are the
    representations of $M$ on $H$ and $\tilde H$, respectively;
    \item[(b)] $\tilde J=uJu^*$;
    \item[(c)] $\tilde P=uP$.
\end{itemize}
Therefore, the standard form of $M$ depends only on $M$ itself, and we
denote it by $(M,L^2(M),J_M,L^2(M)_+)$. In particular, for any normal
faithful state $\varphi$ on $M$, we can take
$$(M,L^2(M),J_M,L^2(M)_+)=(M,L^2(M,\varphi),J_\varphi,L^2(M,\varphi)_+),$$
where $J_\varphi$ is the modular conjugation operator determined by the
polar decomposition $S_\varphi=J_\varphi\Delta_\varphi^{1/2}$ of the
Tomita operator, and $L^2(M,\varphi)_+$ is the closure of
$\{a(J_\varphi aJ_\varphi)\xi_\varphi\mid a\in M\}$
\cite[Lemma~2.9]{Ha75}.

By \cite[Lemma~2.10]{Ha75}, any normal positive functional
$\omega\in M_*^+$ admits a unique representing vector
$\xi_\omega\in L^2(M)_+$, i.e.,
$\omega=\langle\,\cdot\,\xi_\omega,\xi_\omega\rangle$.
Moreover, $\xi\mapsto\omega_\xi=\langle\,\cdot\,\xi,\xi\rangle$
is a homeomorphism between $L^2(M)_+$ and $M_*^+$.

\subsection{Centralizers and bicentralizers.}\label{sec:centralizers}

Let $M$ be a countably decomposable von Neumann algebra, and let $\phi$ be a
normal faithful state on $M$. The \textbf{centralizer} of $\phi$ is
$$
M_\phi=\{a\in M\mid \phi(ax)=\phi(xa),\ \forall x\in M\}
=\{a\in M\mid \sigma_t^\phi(a)=a,\ \forall t\in\R\}.
$$
The \textbf{asymptotic centralizer} of $\phi$ is
$$
\operatorname{AC}(M,\phi)
=\{(a_n)\in\ell^\infty(\N,M)\mid \|a_n\phi-\phi a_n\|_{M_*}\to0\},
$$
where $(a\phi)(x)=\phi(xa)$ and $(\phi a)(x)=\phi(ax)$ for $a,x\in M$.
For a W$^*$-inclusion $M\subset P$, the \textbf{relative bicentralizer}
is defined by
$$
\mathrm B(M\subset P,\phi)
=\{x\in P\mid [x,a_n]\xrightarrow{\mathrm{s}}0,\quad
\forall(a_n)\in\operatorname{AC}(M,\phi)\},
$$
where $\mathrm{s}$ denotes strong operator convergence; see
\cite[Definition~3.1]{AHHM2020Bicentralizer}.
For $P=M$, we have the \textbf{bicentralizer} of $\phi$:
$$
\mathrm B(M,\phi)=\mathrm B(M\subset M,\phi).
$$

Marrakchi's \textbf{relative bicentralizer conjecture}
\cite[Conjecture~C]{Ma25} asserts that, for every inclusion $M\subset P$
of countably decomposable von Neumann algebras with a normal faithful
conditional expectation $E:P\to M$ and every normal faithful state
$\phi$ on $M$,
\begin{equation}\label{eq:target}
\mathrm B(M\subset c(P),\phi)
=\{\phi^{it}\mid t\in\R\}''\vee(M'\cap c(P)).
\end{equation}
Here we use the compatible realizations
$c_\phi(M)\subset c_{\phi\circ E}(P)=c(P)$, and $\phi^{it}$ denotes
the canonical implementing unitary in $c_\phi(M)$. We refer to
Subsection~\ref{sec:core-weights} for the definition of the continuous core.

\subsection{Continuous cores and dual weights.}\label{sec:core-weights}

For background on modular theory and continuous cores, we refer to
\cite{TakII}.

Let $P$ be a countably decomposable von Neumann algebra, and let $\rho$
be a normal faithful state on $P$. Let $\xi_\rho\in L^2(P)_+$ be the
vector representing $\rho$. The Tomita operator $S_\rho$ is the closure
on $L^2(P)$ of the densely defined antilinear map
$x\xi_\rho\mapsto x^*\xi_\rho$ ($x\in P$). Define the modular operator by
$\Delta_\rho=S_\rho^*S_\rho$. The modular automorphism group
$\sigma^\rho:\R\to\operatorname{Aut}(P)$ is given by
$$\sigma_t^\rho(x)=\Delta_\rho^{it}x\Delta_\rho^{-it}
\qquad(x\in P,\ t\in\R).$$
We say that $x\in P$ is \textbf{entire analytic} for $\sigma^\rho$ if
$t\mapsto\sigma_t^\rho(x)$ extends to a map
$z\mapsto\sigma_z^\rho(x)$ from $\C$ to $P$ such that
$z\mapsto\omega(\sigma_z^\rho(x))$ is entire for every $\omega\in P_*$.

Define the continuous core of $P$ by
$$\CA=c_\rho(P)=P\rtimes_{\sigma^\rho}\R.$$
We identify $P$ with its canonical image in $\CA$ and denote by
$(\lambda_t)_{t\in\R}$ the canonical implementing unitaries, satisfying
$\lambda_t x\lambda_t^*=\sigma_t^\rho(x)$ ($x\in P$, $t\in\R$).
The dual action $\widehat\sigma:\R\curvearrowright\CA$ is determined by
$$\widehat\sigma_r(x)=x,\qquad
\widehat\sigma_r(\lambda_t)=e^{-irt}\lambda_t
\qquad(x\in P,\ r,t\in\R).$$
The canonical operator-valued weight $T:\CA_+\to\widehat P_+$ is defined by
$$T(x)=\int_\R\widehat\sigma_r(x)\,\d r\qquad(x\in\CA_+).$$
The dual weight of $\rho$ is $\varphi_\CA=\rho\circ T$.
Write $\tau_\CA$ for the canonical trace on $\CA$, and let
$$h=\frac{\d\varphi_\CA}{\d\tau_\CA},\qquad H=\log h,\qquad
\lambda_t=h^{it}=e^{itH}.$$
Products of measurable operators are understood as closed products.

We next prove two lemmas that will be used in
Section~\ref{sec relative bicentralizer}.

\begin{lemma}\label{prop:core-integration}
For every positive integrable function $g$ on $\R$,
\begin{equation}\label{eq:core-normalization}
\varphi_\CA(g(H))=\rho(T(g(H)))=\int_\R g(s)\,\d s.
\end{equation}
In particular, we have
\begin{equation}\label{eq:tail}
\tau_\CA(\mathds{1}_{(s,\infty)}(h))=\frac1s\qquad(s>0).
\end{equation}
\end{lemma}
\begin{proof}
For $r,t\in\R$, by functional calculus we have
$$e^{it\widehat\sigma_r(H)}
=\widehat\sigma_r(e^{itH})
=\widehat\sigma_r(\lambda_t)
=e^{-irt}e^{itH}
=e^{it(H-r)}.$$
By uniqueness of the self-adjoint generator of a strongly continuous
unitary group,
\begin{equation}\label{eq:dual-action-H}
\widehat\sigma_r(H)=H-r.
\end{equation}
Let $\mathcal E_H$ be the spectral measure of $H$. For a positive integrable
function $g$, by (\ref{eq:dual-action-H}) we have
\begin{equation}\label{eq:core-operator-valued-normalization}
T(g(H)) =\int_\R g(H-r)\,\d r =\int_\R\left(\int_\R g(s-r)\,\d r\right)\,\d\mathcal E_H(s) =\left(\int_\R g(s)\,\d s\right)1.
\end{equation}
Since $\varphi_\CA=\rho\circ T$ and $\rho(1)=1$,
by (\ref{eq:core-operator-valued-normalization}) we have (\ref{eq:core-normalization}).

For $s>0$, the definition of $h$ and (\ref{eq:core-normalization}) give
$$
\tau_\CA(\mathds{1}_{(s,\infty)}(h)) =\varphi_\CA\bigl(h^{-1}\mathds{1}_{(s,\infty)}(h)\bigr) =\varphi_\CA\bigl(e^{-H}\mathds{1}_{(\log s,\infty)}(H)\bigr) =\int_{\log s}^{\infty}e^{-t}\,\d t=\frac1s.
$$
See also \cite[Theorem~1.2(2)]{Ha79Lp}.
In particular, $h$ is $\tau_\CA$-measurable.
\end{proof}

\begin{lemma}\label{lem:positive-localization}
For every $0\ne d\in\CA_+$, there exists $x\in\CA_+$ such that
$$0\ne x\leq d,\qquad\varphi_\CA(x)<\infty.$$
\end{lemma}
\begin{proof}
Take $\delta>0$ such that $\mathds{1}_{[\delta,\infty)}(d)\ne0$.
By semifiniteness of $\tau_\CA$, there is a nonzero projection
$$p\leq\mathds{1}_{[\delta,\infty)}(d),\qquad 0<\tau_\CA(p)<\infty.$$
By (\ref{eq:tail}), take $s>0$ such that
$\tau_\CA(\mathds{1}_{(s,\infty)}(h))<\tau_\CA(p)$, and let
$e=\mathds{1}_{[0,s]}(h)$ and $q=p\wedge e$.
Let $(1-e)p=v|(1-e)p|$ be the polar decomposition.
The kernel of $(1-e)p$ inside the range of $p$ is the range of
$q=p\wedge e$, and the range of $(1-e)p$ is contained in the range
of $1-e$. Hence
$$v^*v=p-q,\qquad vv^*\leq1-e.$$
Hence $p-q\sim vv^*\leq1-e$, so $p-q\precsim1-e$ and
$$\tau_\CA(q)\geq\tau_\CA(p)-\tau_\CA(1-e)>0.$$
Since $q\leq e$, we have
$$\varphi_\CA(q)=\tau_\CA(qhq)=\tau_\CA(q(ehe)q)\leq s\tau_\CA(q)<\infty.$$
Hence $x=\delta q$ satisfies
$$0\ne x=\delta q\leq\delta p\leq d,\qquad
\varphi_\CA(x)=\delta\varphi_\CA(q)<\infty.$$
\end{proof}

\section{Poisson boundaries of general von Neumann algebras}\label{sec:poisson-boundaries}
In this section, we develop the Poisson boundary theory for general von Neumann
algebras, following the framework of Das--Peterson \cite{DP20} for tracial
von Neumann algebras.
The proofs of ergodicity, double ergodicity, and rigidity are in the same
spirit as those of \cite{DP20}. However, the coefficient families $(z_k)$
and $(y_k)$ for $\CP_\varphi$ and $\CP_\varphi^o$ need not coincide in the
nontracial case, whereas we can take $y_k=z_k$ if $\varphi|_M$ is tracial
(Remark~\ref{rem:tracial-hyperstate-coefficients}). Thus, in the general
setting, we cannot recover all the results obtained in \cite{DP20} for
finite von Neumann algebras.

Throughout this section, we fix a von Neumann algebra $M$ with
separable predual.

\begin{definition}
Let $M \subset \mathcal{A}$ be a W$^*$-inclusion. A normal state $\varphi$ on $\mathcal{A}$ is called an \textbf{$M$-hyperstate} if its restriction $\varphi|_M$ to $M$ is faithful. Given a fixed normal faithful state $\phi$ on $M$, we say that $\varphi$ is an \textbf{$(M,\phi)$-hyperstate} if $\varphi|_M = \phi$.
\end{definition}

The framework of Das--Peterson \cite{DP20} concerns $(M,\tau)$-hyperstates
for tracial von Neumann algebras $(M,\tau)$, whereas we work with general $M$-hyperstates
without fixing a normal faithful state $\phi$ on $M$ in advance.

The following proposition associates with each normal
$M$-hyperstate on $\BL$ an $M$-bimodular ucp map,
which we use to define the Poisson boundary.

\begin{proposition}\label{exists Pphi}
Let $\varphi \in B(L^2(M))_*$ be a normal $M$-hyperstate. Set $\phi = \varphi|_M$, and let $\xi_\phi \in L^2(M)_+$ be the canonical cyclic and separating vector implementing $\phi$. Then there exists a unique normal $M$-bimodular ucp map $\mathcal{P}_\varphi : B(L^2(M)) \to B(L^2(M))$ such that for all $T \in B(L^2(M))$,
$$ \varphi(T) = \langle \mathcal{P}_\varphi(T)\xi_\phi, \xi_\phi \rangle. $$
Moreover, there exists a (not necessarily unique) sequence $(z_k)_{k=1}^\infty \subset M$ such that
$$
\mathcal P_\varphi(T)=\sum_{k=1}^\infty(Jz_k^*J)T(Jz_kJ)
$$
for all $T \in B(L^2(M))$, where $J$ is the modular conjugation operator on $L^2(M)$.
\end{proposition}

\begin{proof}
We first prove the existence and construct the explicit form of $\mathcal{P}_\varphi$. 

Since $\varphi$ is normal, there exists a sequence $(\xi_k)\subset L^2(M)$ such that
$$\varphi(T)=\sum_k\langle T\xi_k,\xi_k\rangle\qquad(T\in B(L^2(M))).$$

For any $x \in M$, since $\varphi|_M = \phi$, we have:
$$ \|x\xi_\phi\|^2 = \phi(x^*x) = \varphi(x^*x) = \sum_k \|x\xi_k\|^2. $$
Hence
\begin{equation}\label{eq:vector-component-bound}
\|x\xi_n\|^2\leq\|x\xi_\phi\|^2
\qquad(x\in M,\ n\geq1).
\end{equation}

Define the operator $R_n : M\xi_\phi \to L^2(M)$ by $R_n(x\xi_\phi) = x\xi_n$.
By (\ref{eq:vector-component-bound}),
$\|R_n(x\xi_\phi)\| \le \|x\xi_\phi\|$, so $R_n$ extends to a contraction on $L^2(M)$. 
Furthermore, for any $x, y \in M$, we have $R_n(yx\xi_\phi) = yx\xi_n = yR_n(x\xi_\phi)$.
Hence $R_n\in M'$.
By standard Tomita--Takesaki theory, $M' = J M J$, so there exists $z_n \in M$ such that $R_n = J z_n J$.

Now, for any $x, y \in M$ and $T \in B(L^2(M))$, we calculate:
\begin{equation}\label{eq:hyperstate-bimodule-calculation}
\begin{aligned}
\varphi(y^*Tx) &= \sum_k \langle Tx\xi_k,y\xi_k\rangle
= \sum_k \langle T R_k(x\xi_\phi), R_k(y\xi_\phi) \rangle \\
&= \sum_k \langle T J z_k J x\xi_\phi, J z_k J y\xi_\phi \rangle \\
&= \left\langle \left( \sum_k J z_k^* J \, T \, J z_k J \right) x\xi_\phi, y\xi_\phi \right\rangle.
\end{aligned}
\end{equation}

Let $\mathcal{P}_\varphi(T) = \sum_k (J z_k^* J) T ( J z_k J)$. 
By (\ref{eq:hyperstate-bimodule-calculation}),
$\varphi(y^*Tx)=\langle\mathcal P_\varphi(T)x\xi_\phi,y\xi_\phi\rangle$.
Taking $x=y=1$, we immediately obtain $\varphi(T) = \langle \mathcal{P}_\varphi(T) \xi_\phi, \xi_\phi \rangle$.

Since $M\xi_\phi$ is dense in $L^2(M)$, the identity
$$\langle\mathcal P_\varphi(T)x\xi_\phi,y\xi_\phi\rangle=\varphi(y^*Tx)$$
uniquely determines $\mathcal P_\varphi(T)$ for every $T$. Hence $\mathcal P_\varphi$ is unique.

Taking $T=1$ in (\ref{eq:hyperstate-bimodule-calculation}) and using
$\varphi|_M=\phi$, we have $\sum_k z_k^*z_k=1$.
Since $Jz_kJ\in M'$, $\mathcal P_\varphi$ is a normal $M$-bimodular ucp map.
\end{proof}

\begin{definition}\label{def:poisson-boundary}
Let $\varphi$ be a normal $M$-hyperstate on $\BL$.
Let $\har(\CP_\varphi) = \{ T \in \BL \mid \CP_\varphi(T) = T \}$ denote the space of \textbf{$\varphi$-harmonic operators}. The \textbf{Poisson boundary} $(\CB_\varphi,\zeta)$ is defined as a von Neumann algebra that is isomorphic to $\har(\CP_\varphi)$ as an operator system, together with the canonical hyperstate $\zeta:=\varphi|_{\har(\CP_\varphi)}$.
\end{definition}

The next proposition shows that the Poisson boundary is well
defined and amenable.

\begin{proposition}\label{amenability of PB}
Let $\varphi$ be a normal $M$-hyperstate on $\BL$.
The Poisson boundary $\CB_\varphi$ always exists, is unique, and is amenable.
\end{proposition}

\begin{proof}
Let $\omega \in \beta\N \setminus \N$ be a free ultrafilter. We define a conditional expectation $E : \BL \to \har(\CP_\varphi)$ by 
$$E(T) = \operatorname*{wo-lim}_{n \to \omega} \frac{1}{n} \sum_{k=0}^{n-1} \CP_\varphi^k(T) \quad \text{for all } T \in \BL.$$

By the Choi--Effros theorem \cite{CE77}, equipping the operator system $\har(\CP_\varphi)$ with the \textbf{Choi--Effros product} defined by
$$x \circ y = E(xy) \quad \text{for } x, y \in \har(\CP_\varphi)$$
makes $(\har(\CP_\varphi),\circ)$ a C$^*$-algebra with its original norm. The harmonic operator system is ultraweakly closed, hence this C$^*$-algebra is a von Neumann algebra, with its canonical ultraweak topology agreeing with the inherited one; see also \cite{Izu02}. The inclusion $M\subset\har(\CP_\varphi)$ is multiplicative for this product, since $E$ is $M$-bimodular.

The uniqueness of $\CB_\varphi$ follows from the fact that any two von Neumann algebras that are completely isometrically isomorphic as operator systems are necessarily *-isomorphic.

Finally, since $\CB_\varphi\cong \har(\CP_\varphi)$ as injective operator systems, $\CB_\varphi$ is amenable as a von Neumann algebra.
\end{proof}

The following symmetry condition allows us to represent
$\varphi$ also by an $M$-inner ucp map.

\begin{definition}
We say that a normal $M$-hyperstate $\varphi \in B(L^2(M))_*$ is \textbf{regular} if $\varphi(Jz^*J) = \varphi(z)$ for all $z \in M$.
\end{definition}

For regular hyperstates, Proposition~\ref{exists Pphi} has
the following counterpart, with $M$ and $JMJ$ interchanged.

\begin{proposition}\label{prop:regular_P_phi_o}
Let $\varphi\in\BL_*$ be a normal regular $M$-hyperstate, and let
$\phi=\varphi|_M$. Then there exists a sequence $(y_k)_{k=1}^\infty\subset M$
with $\sum_k y_ky_k^*=1$ such that
$$\mathcal P_\varphi^o(T)=\sum_k y_kTy_k^*\qquad(T\in\BL)$$
defines a normal $JMJ$-bimodular ucp map satisfying
$$\varphi(T)=\langle\mathcal P_\varphi^o(T)\xi_\phi,\xi_\phi\rangle
\qquad(T\in\BL).$$
\end{proposition}

\begin{proof}
Let $\phi^o=\varphi|_{JMJ}$.
Since $\varphi$ is regular and $J\xi_\phi=\xi_\phi$, we have
$$\langle Jz^*J\xi_\phi,\xi_\phi\rangle=\phi(z)=\phi^o(Jz^*J)
\qquad(z\in M).$$
Hence $\xi_\phi$ is the canonical cyclic and separating vector implementing
$\phi^o$. By applying Proposition~\ref{exists Pphi} to $JMJ$, we have
the required map and coefficients.
\end{proof}

\begin{remark}\label{rem:tracial-hyperstate-coefficients}
In general, $(y_k)$ need not coincide with $(z_k)$ from
Proposition~\ref{exists Pphi}. If $\phi$ is tracial, we can take $y_k=z_k$.
This is the main case studied in the Das--Peterson framework \cite{DP20}.
\end{remark}

\begin{definition}\label{def strong generation}
Let $\varphi$ be a normal regular $M$-hyperstate.
We say that $\varphi$ is \textbf{strongly generating} if there exist
sequences $(z_k),(y_k)\subset M$ with
$$\overline{\C[z_k]}^{\,\mathrm{w}}=\overline{\C[y_k]}^{\,\mathrm{w}}=M$$
such that $\CP_\varphi$ and $\CP_\varphi^o$ have the standard forms
$$\CP_\varphi(T)=\sum_k(Jz_k^*J)T(Jz_kJ),\qquad
\CP_\varphi^o(T)=\sum_k y_kTy_k^*\qquad(T\in\BL).$$
Here $\C[z_k]$ and $\C[y_k]$ are the unital subalgebras (rather than $*$-algebras) generated by $(z_k)$ and $(y_k)$, respectively. We abbreviate \textbf{normal regular strongly generating} hyperstate as \textbf{nrsg} hyperstate. In the nontracial setting we assume both density conditions; we do not assert that one follows from the other.
\end{definition}

We next prove some basic properties of nrsg hyperstates.

\begin{proposition}\label{prop generation consequences}
Let $\varphi$ be an nrsg $M$-hyperstate.
For $k \ge 0$, we define the \textbf{$k$-th convolution} $\varphi^{*k}$ by $\varphi^{*k}(T) = \langle \mathcal{P}_\varphi^k(T)\xi_\phi, \xi_\phi \rangle$.
Then the normal state
$$\overline\varphi=\sum_{n=0}^{\infty}2^{-n-1}\varphi^{*n}$$
is faithful on $\BL$. In particular,
$\zeta=\varphi|_{\har(\CP_\varphi)}$ is a normal faithful state on the
Poisson boundary $\CB_\varphi$. Moreover, $M$ is the largest von Neumann
subalgebra of $\har(\CP_\varphi)$ for the original operator product
on $\BL$.
\end{proposition}

\begin{proof}
Write $\phi=\varphi|_M$. Let $T\in\BL_+$ satisfy
$\overline\varphi(T)=0$. Since all the coefficients are positive,
$\varphi^{*n}(T)=0$ for every $n\geq0$. Expanding the iterates of $\CP_\varphi$
and using positivity, we have
$$\langle T(JwJ)\xi_\phi,(JwJ)\xi_\phi\rangle=0$$
for every word $w$ in $(z_k)$, including the empty word.
The weak density of $\C[z_k]$ implies that the vectors
$(JwJ)\xi_\phi$ have dense linear span in $L^2(M)$.
Hence $T=0$, proving that $\overline\varphi$ is faithful.
Since $\varphi^{*n}(T)=\varphi(T)$ for $T\in\har(\CP_\varphi)$ and
$n\geq0$, we have $\zeta=\overline\varphi|_{\har(\CP_\varphi)}$.
Hence $\zeta$ is normal and faithful on $\CB_\varphi$.

Let $\mathcal N\subset\har(\CP_\varphi)$ be a von Neumann subalgebra
for the original operator product, and let $v_k=Jz_k^*J$.
For $T\in\mathcal N$, the operators $T,T^*,TT^*$ are fixed by
$\CP_\varphi$, so
\begin{equation}\label{vT-Tv}
\sum_k(v_kT-Tv_k)(v_kT-Tv_k)^*
=\CP_\varphi(TT^*)-\CP_\varphi(T)T^*-T\CP_\varphi(T^*)+TT^*=0.
\end{equation}
Hence $[T,v_k]=0$ for every $k$. By applying (\ref{vT-Tv}) to
$T^*$, we also have $[T,v_k^*]=0$ for every $k$.
By the weak density of $\C[\{z_k\}_{k\geq1}]$, we have
$T\in(JMJ)'=M$. Since $M$ itself is contained in the harmonic
space, it is the largest such subalgebra.
\end{proof}

In the following example, we construct an nrsg hyperstate for any pair $(M,\phi)$.
The additional conditions (\ref{eq symmetric hyperstate moments}) and
(\ref{eq symmetric coefficient involution}) will be used in
Section~\ref{sec relative bicentralizer}. The generating inner
ucp map will also be used in Section~\ref{sec:kadison}.

\begin{example}\label{exists nrsg hyperstate}
Let $\phi$ be a normal faithful state on $M$, and write
$\xi=\xi_\phi$. There exists a faithful nrsg
$(M,\phi)$-hyperstate $\varphi$ on $\BL$ with inner ucp coefficients
$(y_k)\subset M$ for $\CP_\varphi^o$ having the following properties:
\begin{itemize}
\item[(i)] The series $\sum_k y_ky_k^*$ converges strongly to $1$,
and the normal ucp map
$$Q(a)=\sum_k y_kay_k^*\qquad(a\in M),$$
satisfies $\phi\circ Q=\phi$.
\item[(ii)] The hyperstate is given by
$$\varphi(T)=\sum_k\langle Ty_k^*\xi,y_k^*\xi\rangle
\qquad(T\in\BL),$$
and satisfies
\begin{equation}\label{eq symmetric hyperstate moments}
\begin{gathered}
\varphi(JT^*J)=\varphi(T)\quad(T\in\BL),\\
\varphi(\Delta_\phi)=\varphi(\Delta_\phi^{-1})<\infty,
\qquad \varphi((\log\Delta_\phi)^2)<\infty.
\end{gathered}
\end{equation}
\item[(iii)] Each $y_k^*$ admits a bounded modular continuation to
$i/2$, and the map
\begin{equation}\label{eq symmetric coefficient involution}
y_k\longmapsto\sigma_{i/2}^\phi(y_k^*)
\end{equation}
permutes the family $(y_k)$.
\item[(iv)] If $\phi$ is tracial, we may further take
$$y_k=\lambda_k u_k,\qquad
\lambda_k>0,\quad u_k\in\mathcal U(M),\quad
\sum_k\lambda_k^2=1.$$
\end{itemize}
Expectations of positive unbounded operators are defined by monotone
spectral truncation.
\end{example}

\begin{proof}
Take elements $a_n\in M$, entire analytic for $\sigma^\phi$,
whose linear span is weakly dense in $M$ and such that
$\{a_n\xi\mid n\geq1\}$ has dense linear span in $L^2(M)$. One obtains
such a sequence by applying the Gaussian regularizations
$$a\longmapsto(r/\pi)^{1/2}\int_\R e^{-rt^2}\sigma_t^\phi(a)\,\d t
\qquad(r\in\N),$$
to a countable strongly dense subset of the unit ball;
see \cite[Lemma~VIII.2.3 and its proof, pp.~98--99]{TakII}.

Let $b_n=\sigma_{-i/2}^\phi(a_n^*)$. The standard-form identities give
$$Ja_n\xi=b_n\xi,\qquad a_n\xi=Jb_nJ\xi.$$
Take $c_n>0$ such that
$$\sum_n c_n(\|a_n\|_\infty^2+\|b_n\|_\infty^2)<\infty.$$
Rescaling the coefficients, we may assume that
\begin{equation}\label{eq nrsg normalization}
C=\sum_n c_n(a_n^*a_n+b_n^*b_n),\qquad \|C\|_\infty=1,
\end{equation}
where the series converges in norm. In particular, $0\leq C\leq1$.
For $\eta\in L^2(M)$, write
$\omega_\eta(T)=\langle T\eta,\eta\rangle$, and set
$$\psi=\left.\sum_n c_n(\omega_{a_n\xi}+\omega_{Ja_n\xi})\right|_M.$$
Since $Ja_nJ,Jb_nJ\in M'$, for $x\in M_+$ we have
$$\psi(x)=\langle JCJx^{1/2}\xi,x^{1/2}\xi\rangle
\leq\phi(x).$$
By \cite[Lemma~2.10(1)]{Ha75}, let $\eta\in L^2(M)_+$ with
$\phi-\psi=\langle\,\cdot\,\eta,\eta\rangle$, and define
$$\varphi=\sum_n c_n(\omega_{a_n\xi}+\omega_{Ja_n\xi})+\omega_\eta.$$
Then $\varphi|_M=\phi$. Since $J\eta=\eta$ and
$\omega_v(JT^*J)=\omega_{Jv}(T)$, the state $\varphi$ is
$J$-symmetric and hence regular. The totality of $(a_n\xi)$ makes
$\varphi$ faithful on $\BL$.

By the same argument as in the proof of Proposition~\ref{exists Pphi},
the inequality $\phi-\psi\leq\phi$ implies that the map
$x\xi\mapsto x\eta$ extends to a contraction $JwJ\in M'$ with $w\in M$.
Then
$$w\xi=\eta=JwJ\xi,\qquad \|w\|_\infty\leq1.$$
The two coefficient families associated with $\varphi$ are
$$(z_k)=\big(\sqrt{c_n}b_n,\sqrt{c_n}a_n\big)_{n\geq1}\cup\{w\},\qquad (y_k)=\big(\sqrt{c_n}a_n^*,\sqrt{c_n}b_n^*\big)_{n\geq1}\cup\{w^*\}.$$
The two representations are
\begin{equation}\label{eq:nrsg-vector-representations}
\varphi(T) =\sum_k\langle TJz_kJ\xi,Jz_kJ\xi\rangle =\sum_k\langle Ty_k^*\xi,y_k^*\xi\rangle \qquad(T\in\BL).
\end{equation}
Since $\varphi|_M=\phi$ and $\varphi(Ja^*J)=\phi(a)$ for $a\in M$,
$$\sum_kz_k^*z_k=1,\qquad\sum_ky_ky_k^*=1$$
strongly. Moreover,
$$a_n\in\C[z_k],\qquad a_n^*\in\C[y_k],\qquad
\overline{\C[z_k]}^{\,\mathrm{w}}=\overline{\C[y_k]}^{\,\mathrm{w}}=M,$$
so $\varphi$ is nrsg. By (\ref{eq:nrsg-vector-representations}),
$$\phi(Q(a))=\sum_k\langle ay_k^*\xi,y_k^*\xi\rangle
=\varphi(a)=\phi(a)\qquad(a\in M).$$
This proves (i) and the first assertion of (ii).

To prove (iii), note that
$$\sigma_{i/2}^\phi(a_n)=b_n^*,\qquad
\sigma_{i/2}^\phi(b_n)=a_n^*.$$
It remains to treat $w^*$. For $r>0$, define
$$w_r=(r/\pi)^{1/2}\int_\R e^{-rt^2}\sigma_t^\phi(w)\,\d t.$$
The identity $Jw\xi=w\xi$ and the commutation relation
$J\Delta_\phi^{it}=\Delta_\phi^{it}J$ give $Jw_r\xi=w_r\xi$.
The Tomita identity and the separating property of $\xi$ imply
$$\sigma_{-i/2}^\phi(w_r^*)=w_r,\qquad
\sigma_{i/2}^\phi(w_r)=w_r^*.$$
The boundary values on the half-strip are bounded by $\|w\|_\infty$.
The three-lines theorem and the ultraweak closedness of the analytic
generator give $\sigma_{i/2}^\phi(w)=w^*$; see
\cite[p.~5]{VD14}. Hence (\ref{eq symmetric coefficient involution})
exchanges the paired coefficients and fixes $w^*$.

We next check (\ref{eq symmetric hyperstate moments}). The vectors $a_n\xi$, $b_n\xi$
and $w\xi$ belong to the domain of the Tomita operator
$S_\phi=J\Delta_\phi^{1/2}$. Hence
$$\varphi(\Delta_\phi) =\sum_n c_n\bigl(\|a_n^*\xi\|^2+\|b_n^*\xi\|^2\bigr) +\|w^*\xi\|^2 \leq\sum_n c_n(\|a_n\|_\infty^2+\|b_n\|_\infty^2)+1<\infty.$$
Here the equality follows by monotone spectral truncation.
Since $J\Delta_\phi J=\Delta_\phi^{-1}$, by $J$-symmetry we have
$\varphi(\Delta_\phi^{-1})=\varphi(\Delta_\phi)$.
The inequality $(\log t)^2\leq t+t^{-1}-2$ ($t>0$) proves
$\varphi((\log\Delta_\phi)^2)<\infty$. In particular,
$$
\varphi(|\log\Delta_\phi|)<\infty,
\qquad\varphi(\log\Delta_\phi)=0.
$$
Indeed, $J(\log\Delta_\phi)J=-\log\Delta_\phi$, so by $J$-symmetry we have
$\varphi(\log\Delta_\phi)=-\varphi(\log\Delta_\phi)$.

(iv): Assume that $\phi$ is tracial. The modular action $\sigma^\phi$ is
trivial, so every element
of $M$ is entire analytic. Since $M$ is
linearly spanned by its unitaries, we may take $a_n\in\mathcal U(M)$ in
the preceding construction with the same density properties.
For this choice, $b_n=a_n^*$, and hence
$$C=2\left(\sum_n c_n\right)1.$$
By (\ref{eq nrsg normalization}),
$2\sum_n c_n=1$. Since each $\omega_{a_n\xi}$ restricts to $\phi$
on $M$, we have $\psi=\phi$. Hence $\eta=0$ and $w=0$.
Omitting the zero coefficient, the inner ucp coefficients of $Q$ are
$$y_{2n-1}=\sqrt{c_n}a_n^*,\qquad
y_{2n}=\sqrt{c_n}a_n\qquad(n\geq1).$$
This has the required form $y_k=\lambda_ku_k$, with
$\sum_k\lambda_k^2=2\sum_n c_n=1$, which finishes the proof.
\end{proof}

\begin{remark}\label{rem:nrsg-construction-motivation}
The construction in Example~\ref{exists nrsg hyperstate} is natural.
Although regularity only concerns the restrictions to $M$ and $JMJ$,
it is easier to impose $J$-symmetry on all of $\BL$.
Indeed, for any normal faithful state $\varphi_0$ on $\BL$, the state
$\varphi(T)=\frac{1}{2}\bigl(\varphi_0(T)+\varphi_0(JT^*J)\bigr)$
$(T\in\BL)$
is a normal faithful $J$-symmetric $M$-hyperstate, and hence regular.

Let $\xi=\xi_\phi$. To construct a strongly generating symmetric
hyperstate, we want the coefficient families $(z_k)$ and $(y_k)$ in
(\ref{eq:nrsg-vector-representations}) to generate $M$ and satisfy
$$\sum_k\langle Ty_k^*\xi,y_k^*\xi\rangle
=\sum_k\langle TJy_k^*\xi,Jy_k^*\xi\rangle\qquad(T\in\BL).$$
This equality holds if $(Jy_k^*\xi)$ is a permutation of $(y_k^*\xi)$. For analytic coefficients, we have
$$Jy_k^*\xi=\sigma_{-i/2}^\phi(y_k)\xi
=\bigl(\sigma_{i/2}^\phi(y_k^*)\bigr)^*\xi.$$
Hence we ask that $y_k\mapsto\sigma_{i/2}^\phi(y_k^*)$ permute
the coefficient family,
as in (\ref{eq symmetric coefficient involution}).
On the $z_k$ side, the corresponding identity is
$Jz_k\xi=\sigma_{-i/2}^\phi(z_k^*)\xi$.
We therefore take an analytic family $(a_n)$ with weakly dense linear
span and pair each $a_n$ with $b_n=\sigma_{-i/2}^\phi(a_n^*)$, using
the same weight $c_n$ for the two vector states
$\omega_{a_n\xi}$ and $\omega_{b_n\xi}$.

For a prescribed restriction $\varphi|_M=\phi$, we take these weights
small enough that the restriction $\psi$ of the paired sum satisfies
$\psi\leq\phi$. Let $\eta\in L^2(M)_+$ represent $\phi-\psi$. Since $J\eta=\eta$, the sum of the paired
vector states and $\omega_\eta$ is still $J$-symmetric and restricts
to $\phi$ on $M$.

Finally, the finiteness
$\varphi(\Delta_\phi)=\varphi(\Delta_\phi^{-1})<\infty$
follows from simply taking $c_n$ such that
$\sum_n c_n(\|a_n\|_\infty^2+\|b_n\|_\infty^2)<\infty$.
\end{remark}

\textbf{From now on, we fix a normal faithful state $\phi$ on $M$ and
an nrsg $(M,\phi)$-hyperstate $\varphi$ in the sense of
Definition~\ref{def strong generation}, and let $(\CB_\varphi,\zeta)$
denote its Poisson boundary.}

We prove ergodicity, double ergodicity, and rigidity
for Poisson boundaries. The proofs are in the same spirit as
Das--Peterson \cite{DP20}.

The following is a well-known result \cite[Lemma~2.6]{DP20}, which also
appears in earlier literature such as \cite{FNW94},
\cite[Lemma~3.4]{BJKW00}, and \cite[Lemma~3.1]{CD20}.

\begin{lemma}\label{lem:faithful-state-fixed-points}
Let $\CA$ be a unital C$^*$-algebra, and let $\CP:\CA\to\CA$ be a ucp map
preserving a faithful state on $\CA$. Then
$$\har(\CA,\CP)=\{x\in\CA\mid \CP(x)=x\}$$
is a C$^*$-subalgebra of $\CA$. If $\CA$ is a von Neumann algebra and
$\CP$ is normal, then $\har(\CA,\CP)$ is a von Neumann subalgebra of $\CA$.
\end{lemma}

\begin{proposition}\label{ergodicity of PB}
We have the \textbf{ergodicity} of the Poisson boundary, that is,
$M'\cap \CB_\varphi=\mathcal{Z}(M)$.
\end{proposition}

\begin{proof}
By identifying $\CB_\varphi$ with $\har(\CP_\varphi)$, we consider elements in $M' \cap \har(\CP_\varphi)$. Note that $M' \cap B(L^2(M)) = JMJ$. Hence, we only need to compute $JMJ \cap \har(\CP_\varphi)$. 

By the standard form of $\CP_\varphi$, we have $\CP_\varphi(JMJ)\subset JMJ$. Since $\varphi$ is regular, for any $T\in JMJ$, we have:
$$\phi^o(\CP_\varphi(T))=\langle\CP_\varphi(T)\xi_\phi,\xi_\phi\rangle
=\varphi(T)=\phi^o(T).$$
Here the first equality uses $\CP_\varphi(T)\in JMJ$ and the fact that $\xi_\phi$ implements $\phi^o$ on $JMJ$.
Hence, the restriction $\CP_\varphi|_{JMJ}$ preserves the normal faithful state $\phi^o$ on $JMJ$. By Lemma~\ref{lem:faithful-state-fixed-points}, the fixed-point space $\har(JMJ, \CP_\varphi|_{JMJ})$ is a von Neumann subalgebra of $JMJ$.

Because $\varphi$ is strongly generating, $M$ is the largest von Neumann subalgebra contained in $\har(\CP_\varphi)$. Therefore, $\har(\CP_\varphi) \cap JMJ \subset M$, which implies $\har(\CP_\varphi) \cap JMJ \subset M \cap JMJ = \mathcal{Z}(M)$. Since $\mathcal{Z}(M) \subset \har(\CP_\varphi)$ is trivial, we conclude $M'\cap \CB_\varphi=\mathcal{Z}(M)$.
\end{proof}

We next prove the double ergodicity of the Poisson boundary.

\begin{proposition}\label{double ergodicity}
Let $M \subset \CA$ be a W$^*$-inclusion, then $\CP_\varphi^o:T\mapsto\sum_k y_k Ty_k^*$ can be naturally defined on $\CA$. Let
$$\har(\CP_\varphi^o, \CA) =\{T\in \CA\mid \CP_\varphi^o(T)=T\}.$$
Assume there exists a normal faithful ucp map $\CP: \CA \to \CB_\varphi$ such that $\CP|_M = \id_M$. Then we have $\har(\CP_\varphi^o, \CA) = M' \cap \CA$.

In particular, we have the \textbf{double ergodicity} of the Poisson boundary:
$$ \har(\CP_\varphi) \cap \har(\CP_\varphi^o) = \mathcal{Z}(M). $$
\end{proposition}

\begin{proof}
Let $\zeta$ be the normal faithful stationary state on the Poisson boundary $\CB_\varphi$. We define a normal faithful state $\varphi_\CA$ on $\CA$ by $\varphi_\CA = \zeta \circ \CP$.

Because $\CP|_M = \id_M$, $\CP$ is an $M$-bimodular map.
Hence
\begin{equation}\label{eq:PB-map-intertwining}
\CP(\CP_\varphi^o(T))
=\sum_{k=1}^\infty\CP(y_kTy_k^*)
=\sum_{k=1}^\infty y_k\CP(T)y_k^*
=\CP_\varphi^o(\CP(T)).
\end{equation}
We now prove that $\zeta$ is $\CP_\varphi^o$-invariant on $\CB_\varphi$. Identifying $\CB_\varphi$ with $\har(\CP_\varphi)$, the state is implemented by the vector state $\zeta(\,\cdot\,) =\lag \CP_\varphi(\,\cdot\,) \xi_\phi, \xi_\phi \rag= \lag\,\cdot\,\xi_\phi, \xi_\phi \rag$, which coincides with the original hyperstate $\varphi$ on this space. By the defining construction of $\CP_\varphi^o$, we have $\lag \CP_\varphi^o(T)\xi_\phi, \xi_\phi \rag = \varphi(T)$ for any $T\in\BL$. Hence, for any $S \in \CB_\varphi$, we have:
\begin{equation}\label{eq:boundary-stationarity}
\zeta(\CP_\varphi^o(S))
=\lag\CP_\varphi^o(S)\xi_\phi,\xi_\phi\rag
=\varphi(S)=\zeta(S).
\end{equation}

By (\ref{eq:PB-map-intertwining}) and (\ref{eq:boundary-stationarity}), for $T\in\CA$,
$$ \varphi_\CA(\CP_\varphi^o(T)) = \zeta(\CP(\CP_\varphi^o(T))) = \zeta(\CP_\varphi^o(\CP(T))) = \zeta(\CP(T)) = \varphi_\CA(T). $$
This shows that $\CP_\varphi^o$ preserves the normal faithful state $\varphi_\CA$. By Lemma~\ref{lem:faithful-state-fixed-points}, the fixed-point space $\CA_0 = \har(\CP_\varphi^o, \CA)$ is a von Neumann subalgebra of $\CA$.

Clearly, if $T \in M' \cap \CA$, then $\CP_\varphi^o(T) = \sum_{k=1}^\infty y_k T y_k^* = \sum_{k=1}^\infty y_k y_k^* T = T$, so $M' \cap \CA \subset \CA_0$.

Conversely, suppose $T \in \CA_0$. Because $\CA_0$ is a von Neumann subalgebra, we also have $TT^* \in \CA_0$, meaning $\CP_\varphi^o(T) = T$ and $\CP_\varphi^o(TT^*) = TT^*$. We compute the following sum of positive elements:
\begin{equation}\label{yT-Ty}
\begin{aligned}
&\sum_{k=1}^\infty (y_k T - T y_k)(y_k T - T y_k)^* \\
=& \sum_{k=1}^\infty (y_k T T^* y_k^* - y_k T y_k^* T^* - T y_k T^* y_k^* + T y_k y_k^* T^*) \\
=& \CP_\varphi^o(TT^*) - \CP_\varphi^o(T)T^* - T\CP_\varphi^o(T^*) + T \left(\sum_{k=1}^\infty y_k y_k^*\right) T^* \\
=& TT^* - TT^* - TT^* + TT^* \\
=& 0.
\end{aligned}
\end{equation}
By (\ref{yT-Ty}),
$[y_k,T]=0$ for every $k$. Since $\overline{\C[y_k]}^{\,\mathrm{w}}=M$,
$T\in M'\cap\CA$. Hence $\har(\CP_\varphi^o,\CA)=M'\cap\CA$.

For the double ergodicity of $\CB_\varphi$, we set $\CA = \CB_\varphi \cong \har(\CP_\varphi)$ and let $\CP = \id_{\CB_\varphi}$. The hypothesis is trivially satisfied, yielding:
$$ \har(\CP_\varphi) \cap \har(\CP_\varphi^o) = \har(\CP_\varphi^o, \CB_\varphi) = M' \cap \CB_\varphi. $$
By Proposition~\ref{ergodicity of PB},
$M'\cap\CB_\varphi=\mathcal Z(M)$, which concludes the proof.
\end{proof}

As a consequence, the Ces\`aro means of $\CP_\varphi^o$ give
the inner UCP-Dixmier property.

\begin{corollary}\label{Cor inner UCP}
Let $M \subset \CA$ be a W$^*$-inclusion, and assume there exists a normal faithful ucp map $\CP: \CA \to \CB_\varphi$ such that $\CP|_M = \id_M$. Then $M \subset \CA$ has the inner UCP-Dixmier property.
\end{corollary}
\begin{proof}
Let $\omega\in\beta\mathbb N\setminus\mathbb N$ be a free ultrafilter. By Proposition~\ref{double ergodicity}, we can define a conditional expectation $E:\CA\to M'\cap\CA$ by
$$ E(x) := \operatorname*{wo-lim}_{n \to \omega} \frac{1}{n} \sum_{k=1}^n (\CP_\varphi^o)^k(x). $$

Recall that $\CP_\varphi^o$ is an $M$-inner ucp map. Therefore, $E(x)$ lies in the weak closure of the inner UCP orbit of $x$:
$$ E(x) \in \overline{\{ \CP(x) \mid \CP \text{ is an } M\text{-inner ucp map} \}}^{\mathrm{w}} \cap(M'\cap\CA). $$
Hence $M\subset\CA$ has the inner UCP-Dixmier property.
\end{proof}

We now prove the rigidity of the Poisson boundary.

\begin{theorem}\label{rigidity of PB}
Let $\mathcal{C}$ be a weakly closed operator system such that $M\subset\mathcal{C}\subset \CB_\varphi$ and $M\mathcal{C}+\mathcal{C}M\subset \mathcal{C}$. If $\Psi:\mathcal{C}\to\CB_\varphi$ is a normal ucp map such that $\Psi|_M=\id_M$, then $\Psi=\id_\mathcal{C}$.
\end{theorem}

\begin{proof}
We identify $\mathcal{C}$ with its image under the isomorphism $\CB_\varphi\cong\har(\CP_\varphi)$. Then $\Psi$ is a normal ucp map from $\mathcal{C}$ to $\har(\CP_\varphi)$. Since $\Psi|_M = \id_M$, the map $\Psi$ is $M$-bimodular. Using the explicit formula $\CP_\varphi^o(T)=\sum_{k=1}^{\infty}y_kTy_k^*$, for any $T\in\mathcal{C}$ we have:
$$\lag\Psi(\CP_\varphi^o(T))\xi_\phi,\xi_\phi\rag = \sum_{k=1}^\infty \lag \Psi(y_kTy_k^*)\xi_\phi,\xi_\phi\rag = \sum_{k=1}^\infty \lag y_k\Psi(T)y_k^*\xi_\phi,\xi_\phi\rag = \lag \CP_\varphi^o(\Psi(T))\xi_\phi,\xi_\phi\rag.$$
Since $\Psi(T) \in \har(\CP_\varphi)$ and $\varphi$ is regular, the term on the right evaluates to:
$$ \lag \CP_\varphi(\Psi(T))\xi_\phi,\xi_\phi\rag = \lag \Psi(T)\xi_\phi,\xi_\phi\rag. $$
Hence, $\lag\Psi(\CP_\varphi^o(T))\xi_\phi,\xi_\phi\rag = \lag\Psi(T)\xi_\phi,\xi_\phi\rag$ for all $T\in\mathcal{C}$. By linearity, this invariance extends to Cesàro means:
$$ \left\lag \Psi\left(\frac{1}{N}\sum_{n=1}^N (\CP_\varphi^o)^n(T)\right)\xi_\phi, \xi_\phi \right\rag = \lag\Psi(T)\xi_\phi,\xi_\phi\rag. $$
Let $\omega\in\beta\N\setminus\N$ be a free ultrafilter. By normality and Proposition~\ref{double ergodicity}, we have
$$z:=\operatorname*{wo-lim}_{N\to\omega}\frac{1}{N}\sum_{n=1}^N(\CP_\varphi^o)^n(T)\in\har(\CP_\varphi)\cap\har(\CP_\varphi^o)=\mathcal Z(M).$$

Since $z\in M$, we have $\Psi(z)=z$. By normality of $\Psi$, we have the first equality below.
The last equality follows from (\ref{eq:boundary-stationarity}) and normality of $\zeta$:
$$ \lag\Psi(T)\xi_\phi,\xi_\phi\rag = \lag\Psi(z)\xi_\phi,\xi_\phi\rag = \lag z\xi_\phi,\xi_\phi\rag = \lag T\xi_\phi,\xi_\phi\rag. $$
Now, for any $a,b\in M$ and $T\in\mathcal{C}$, the element $b^*Ta$ is still in $\mathcal{C}$. Using the $M$-bimodularity of $\Psi$, we have:
$$ \lag\Psi(T)a\xi_\phi, b\xi_\phi\rag = \lag\Psi(b^*Ta)\xi_\phi,\xi_\phi\rag = \lag b^*Ta\xi_\phi,\xi_\phi\rag = \lag Ta\xi_\phi, b\xi_\phi\rag. $$
Because $M\xi_\phi$ is dense in $L^2(M)$, this forces $\Psi(T)=T$ for all $T\in\mathcal{C}$. Hence, $\Psi=\id_\mathcal{C}$.
\end{proof}

\section{Weak Dixmier properties via Poisson boundaries}\label{sec:isono-theorem}

In this section, we use Poisson boundaries to give a sufficient condition
for a W$^*$-inclusion $M\subset\CA$ to have the weak Dixmier property.
We begin by proving Theorem~\ref{letterthm inner UCP eq to Dixmier}, which
shows that, for properly infinite $M$, inner ucp averages can be replaced
by unitary averages.

\begin{theorem}[Thm.~\ref{letterthm inner UCP eq to Dixmier}]\label{Thm inner UCP eq to Dixmier}
Let $M \subset \CA$ be a W$^*$-inclusion such that $M$ is properly infinite. Then $M \subset \CA$ has the weak Dixmier property if and only if it has the inner UCP-Dixmier property. Here $\CA$ need not have separable predual.
\end{theorem}
\begin{proof}
We use a dilation argument similar to that of Haagerup
\cite[Proposition~2.1 and the proof of Theorem~2.2]{Haagerup1985Injectivity},
passing from completely positive maps to unitary conjugations by using
proper infiniteness.
We only need to prove the if direction, since every finite convex combination of unitary conjugations is an $M$-inner ucp map. Assume that $M \subset \CA$ has the inner UCP-Dixmier property.

Because $M$ is properly infinite, it contains an infinite sequence of mutually orthogonal projections $(p_k)_{k=1}^\infty$ such that $p_k \sim 1_M$ for all $k$ and $\sum_{k=1}^\infty p_k = 1_M$. Take isometries $v_k\in M$ with $v_kv_k^*=p_k$. By this partition of unity, we have a spatial isomorphism
$$\Theta:\CA\xrightarrow{\sim}\CA\bar\otimes B(H),\qquad
\Theta(a)=(v_i^*av_j)_{i,j\geq1},$$
where $H=\ell^2(\N)$. Its restriction maps $M$ onto $M\bar\otimes B(H)$ and $p_k$ to $1_M\otimes e_{kk}$, where $(e_{ij})_{i,j\geq1}$ are the standard matrix units of $B(H)$. Indeed, on a Hilbert space on which $\CA$ acts, the unitary $\xi\otimes e_k\mapsto v_k\xi$ implements this isomorphism. Hence we identify the inclusion $M\subset\CA$ with
$$M\bar\otimes B(H)\subset\CA\bar\otimes B(H).$$
We only need to prove the weak Dixmier property for an arbitrary element $x\in\CA\bar\otimes B(H)$. Write
$$K_x=\overline{\operatorname{conv}}^{\mathrm{w}}
\{UxU^*\mid U\in\mathcal U(M\bar\otimes B(H))\}.$$

Since $B(H)$ is hyperfinite, take increasing unital full matrix algebras
$F_n\cong\mathrm M_{2^n}(\C)$ in $B(H)$ with $(\bigcup_nF_n)''=B(H)$.
For a free ultrafilter $\omega$ on $\N$, by normalized Haar averaging we have
$$a\otimes1_{B(H)}:=\operatorname*{wo-lim}_{n\to\omega}\int_{\mathcal U(F_n)}
(1_M\otimes u)x(1_M\otimes u^*)\,\d u\in K_x\qquad(a\in\CA).$$
Since $K_x$ is weakly closed, convex and invariant under these unitary conjugations, it also contains the weakly closed convex hull of the unitary orbit of $a\otimes1_{B(H)}$.

We only need to prove that for any $M$-inner ucp map
$$\CP(a)=\sum_{k=1}^\infty z_kaz_k^*,\qquad
z_k\in M,\qquad\sum_{k=1}^\infty z_kz_k^*=1_M,$$
the element $\CP(a)\otimes1_{B(H)}$ is contained in the weak closure of the convex hull of the unitary orbit of $a\otimes1_{B(H)}$.

Fix an integer $n\geq1$. We construct a partial isometry $Z_n\in M\bar\otimes B(H)$ structured as a block matrix where each block is of size $n\times n$. The first block-row consists of a zero block followed by scaled identity matrices $z_k\mathrm I_n$, and all subsequent block-rows are identically zero:
$$Z_n=
\begin{pmatrix}
0_{n\times n}&z_1\mathrm I_n&z_2\mathrm I_n&z_3\mathrm I_n&\cdots\\
0_{n\times n}&0_{n\times n}&0_{n\times n}&0_{n\times n}&\cdots\\
0_{n\times n}&0_{n\times n}&0_{n\times n}&0_{n\times n}&\cdots\\
\vdots&\vdots&\vdots&\vdots&\ddots
\end{pmatrix}.$$

The strong convergence of $\sum_{k=1}^\infty z_kz_k^*=1_M$ makes this row a bounded operator. Let $E_n=\sum_{j=1}^n e_{jj}$. Then
$$Z_nZ_n^*=1_M\otimes E_n.$$
Hence, $Z_n^*$ is a partial isometry with initial projection $1_M\otimes E_n$. Because the first block-column of $Z_n$ is identically zero, its final projection $Z_n^*Z_n$ is orthogonal to $1_M\otimes E_n$. Since $M$ is properly infinite, each $1_M\otimes e_{jj}$ is equivalent to $1_{M\bar\otimes B(H)}$. Hence
$$1-Z_n^*Z_n\geq1_M\otimes E_n
\geq1_M\otimes e_{11}\sim1_{M\bar\otimes B(H)}.$$
We also have
$$1-(1_M\otimes E_n)\geq
1_M\otimes e_{n+1,n+1}\sim1_{M\bar\otimes B(H)}.$$
Therefore, the orthogonal complements of both projections are Murray--von Neumann equivalent to the identity:
$$1-(1_M\otimes E_n)\sim1-Z_n^*Z_n
\sim1_{M\bar\otimes B(H)}.$$
Hence there exists a partial isometry $W_n\in M\bar\otimes B(H)$ with
$$W_n^*W_n=1-Z_n^*Z_n,\qquad
W_nW_n^*=1-(1_M\otimes E_n).$$
Define $U_n=Z_n+W_n$. Since the initial and final projections of $Z_n$ and $W_n$ are respectively orthogonal, all mixed terms vanish. Therefore,
$$U_n^*U_n=Z_n^*Z_n+W_n^*W_n=1,\qquad
U_nU_n^*=Z_nZ_n^*+W_nW_n^*=1.$$
Hence we complete the partial isometry into a unitary $U_n\in\mathcal U(M\bar\otimes B(H))$. Since $(1_M\otimes E_n)W_n=0$, the first block-row of $U_n$ remains the first block-row of $Z_n$. In block-row notation, we write
$$U_n=\begin{pmatrix}Z_n\\W_n\end{pmatrix}.$$

We conjugate $a\otimes1_{B(H)}$ by $U_n$. Since
$$Z_n(a\otimes1_{B(H)})Z_n^*=\CP(a)\otimes E_n,$$
we have, with respect to the first $n$ coordinates and their orthogonal complement,
\begin{equation}\label{eq:unitary-block-conjugate}
U_n(a\otimes1_{B(H)})U_n^*=
\begin{pmatrix}
\CP(a)\mathrm I_n&\ast\\
\ast&\ast
\end{pmatrix}.
\end{equation}
Let $\mathcal D\subset B(H)$ be the abelian von Neumann algebra of diagonal operators, and apply the conditional expectation onto the relative commutant of $1_\CA\otimes\mathcal D$:
$$E_{\mathcal D'}:\CA\bar\otimes B(H)
\longrightarrow\CA\bar\otimes\mathcal D.$$
This expectation is approximated weakly by convex combinations of diagonal unitary conjugations. Indeed, for $t\in[0,1]$, let
$$U_t=1_M\otimes\sum_{k=1}^\infty e^{2k\pi it}e_{kk}
\in\mathcal U(1_M\otimes\mathcal D).$$
Then
\begin{equation}\label{eq:diagonal-averaging}
E_{\mathcal D'}(T)=\int_0^1U_tTU_t^*\,\d t,
\end{equation}
where the integral is taken ultraweakly. By
(\ref{eq:diagonal-averaging}) and (\ref{eq:unitary-block-conjugate}),
$$E_{\mathcal D'}\bigl(U_n(a\otimes1_{B(H)})U_n^*\bigr)
=\CP(a)\otimes E_n+b_n,$$
where
$$b_n=(1-1_\CA\otimes E_n)b_n(1-1_\CA\otimes E_n),
\qquad\|b_n\|\leq\|a\|.$$

As $n\to\infty$, $E_n\nearrow1_{B(H)}$ strongly. Hence, the support and uniform norm bound of $b_n$ give $b_n\to0$ strongly, and hence weakly. Moreover, $\CP(a)\otimes E_n\to \CP(a)\otimes1_{B(H)}$ weakly. Therefore,
$$\operatorname*{wo-lim}_{n\to\infty}
E_{\mathcal D'}\bigl(U_n(a\otimes1_{B(H)})U_n^*\bigr)
=\CP(a)\otimes1_{B(H)}.$$

Because this holds for any $M$-inner ucp map $\CP$, the entire set
$$\{\CP(a)\otimes1_{B(H)}\mid
\CP\text{ is an }M\text{-inner ucp map}\}$$
is contained in $K_x$.

By the assumption that the original inclusion $M\subset\CA$ has the inner UCP-Dixmier property, there exists an element
$$y\in\overline{\{\CP(a)\mid
\CP\text{ is an }M\text{-inner ucp map}\}}^{\mathrm{w}}\cap(M'\cap\CA).$$
Because the mapping $T\mapsto T\otimes1_{B(H)}$ is normal, the element $y\otimes1_{B(H)}$ lies in the weak closure of $\{\CP(a)\otimes1_{B(H)}\}$. Since $K_x$ is already weakly closed, it contains $y\otimes1_{B(H)}$.

Hence, $y\otimes1_{B(H)}$ belongs to
$$(M\bar\otimes B(H))'\cap(\CA\bar\otimes B(H))
=(M'\cap\CA)\bar\otimes\C1_{B(H)}$$
and lies in the weakly closed convex hull of the unitary orbit of $x$, which finishes the proof.
\end{proof}

Combining Theorem~\ref{Thm inner UCP eq to Dixmier} with
Corollary~\ref{Cor inner UCP}, we have the weak Dixmier property for
inclusions that map into a Poisson boundary.

\begin{theorem}[Thm.~\ref{letterthm ucp to PB}]\label{Thm ucp to PB}
Let $M$ be a von Neumann algebra with separable predual and $\varphi$ be an nrsg hyperstate on $\BL$ with the Poisson boundary $\CB_\varphi$. Assume that one of the following conditions holds:
\begin{itemize}
    \item [(i)] $M$ is properly infinite, i.e., $M=M_{\mathrm{I}_\wx}\oplus M_{\mathrm{II}_\wx}\oplus M_{\mathrm{III}}$;
    \item [(ii)] $M$ is finite with normal faithful trace $\tau$ and $\varphi=\int_{\mathcal{U}(M)}\lag\,\cdot\,u\xi_\tau,u\xi_\tau\rag\d\mu(u)$ for some $\mu\in\prob(\mathcal{U}(M))$.
\end{itemize}
Then any W$^*$-inclusion $M\subset \CA$ equipped with a normal faithful ucp map $\CP:\CA\to\CB_\varphi$ with $\CP|_M=\id_M$ has the weak Dixmier property.
\end{theorem}

\begin{proof}
Let $M \subset \CA$ be a W$^*$-inclusion equipped with a normal faithful ucp map $\CP: \CA \to \CB_\varphi$ satisfying $\CP|_M = \id_M$. By Corollary \ref{Cor inner UCP}, $M \subset \CA$ has the inner UCP-Dixmier property.

We consider the two cases separately.

\textbf{Case (i):} Assume $M$ is properly infinite. By Theorem \ref{Thm inner UCP eq to Dixmier}, for properly infinite von Neumann algebras, the weak Dixmier property is equivalent to the inner UCP-Dixmier property. Since $M \subset \CA$ already has the inner UCP-Dixmier property by Corollary \ref{Cor inner UCP}, it has the weak Dixmier property.

\textbf{Case (ii):} Assume $M$ is finite with trace $\tau$, and $\varphi = \int_{\mathcal{U}(M)} \lag\,\cdot\,u\xi_\tau, u\xi_\tau \rag \d\mu(u)$ for some probability measure $\mu \in \prob(\mathcal{U}(M))$. In this setting, the associated ucp map $\CP_\varphi^o : \CA \to \CA$ is given by
$ \CP_\varphi^o(x) = \int_{\mathcal{U}(M)} u^* x u \,\d\mu(u) \quad \text{for all } x \in \CA. $
The adjoint direction follows from the vector-state convention $\varphi=\int\omega_{u\xi_\tau}\,\d\mu(u)$.
Because $\CP_\varphi^o$ is an integral of unitary conjugations, its iterates $(\CP_\varphi^o)^k$ and their Cesàro means $C_N(x) = (1/N) \sum_{k=1}^N (\CP_\varphi^o)^k(x)$ lie in the weakly closed convex hull of the unitary orbit of $x$:
$$ C_N(x) \in \overline{\operatorname{conv}}^{\mathrm{w}} \{ u x u^* \mid u \in \mathcal{U}(M) \}. $$
By the proof of Corollary \ref{Cor inner UCP}, any weak limit point $z$ of the sequence $(C_N(x))_{N=1}^\infty$ is an element of $M' \cap \CA$. Since the weakly closed convex hull of the unitary orbit is weakly closed, the limit point $z$ remains within it. Hence:
$$ z \in \overline{\operatorname{conv}}^{\mathrm{w}} \{ u x u^* \mid u \in \mathcal{U}(M) \} \cap (M' \cap \CA) \neq \emptyset. $$
This proves that $M \subset \CA$ has the weak Dixmier property.

\end{proof}

As a first application, we recover the weak Dixmier
property for inclusions with expectation.

\begin{corollary}[Cor.~\ref{lettercor expectation}, \cite{Pop99,Mar19}]\label{cor expectation}
Let $M\subset\CA$ be an inclusion of countably decomposable
von Neumann algebras with a normal faithful conditional expectation.
Then $M\subset\CA$ has the weak Dixmier property.
\end{corollary}
\begin{proof}
Let $E:\CA\to M$ be the given normal faithful conditional expectation.
As in \cite[p.~122, proof of the main theorem]{Mar19}, take an increasing
net $(M_i)_{i\in I}$ of von Neumann subalgebras with separable preduals
and normal faithful conditional expectations $E_{M_i}:M\to M_i$,
such that $(\bigcup_iM_i)''=M$. For $x\in\CA$, let
$$K_x^i=\overline{\operatorname{conv}}^{\mathrm{w}}\{uxu^*\mid u\in\mathcal U(M_i)\}.$$
We only need to prove that $K_x^i\cap M_i'\ne\varnothing$ for every $i$:
by weak compactness, any choice $y_i\in K_x^i\cap M_i'$ has a weak
cluster point in
$$\overline{\operatorname{conv}}^{\mathrm{w}}\{uxu^*\mid u\in\mathcal U(M)\}\cap(M'\cap\CA).$$
Since $E_{M_i}\circ E:\CA\to M_i$ is a normal faithful conditional
expectation, we may therefore assume that $M$ has separable predual.
No separability assumption on $\CA$
is needed in the argument below or in the auxiliary averaging results
used here.
Decompose $M=M_{\mathrm{fin}}\oplus M_\infty$ into its finite and properly infinite parts, omitting zero summands, and write $p_1,p_\infty$ for their units. Averaging by $p_1+e^{2\pi it}p_\infty$ removes the off-diagonal terms of every $x\in\CA$:
\begin{equation}\label{eq:central-block-average}
\int_0^1(p_1+e^{2\pi it}p_\infty)x(p_1+e^{2\pi it}p_\infty)^*\,\d t
=p_1xp_1+p_\infty xp_\infty.
\end{equation}
The restrictions $E_i:p_i\CA p_i\to p_iM$ are normal faithful conditional expectations.

Take a normal faithful trace $\tau$ on $M_{\mathrm{fin}}$, a countable adjoint-closed family of unitaries $(u_k)$ generating $M_{\mathrm{fin}}$, and $c_k>0$ with $\sum_kc_k=1$. The state
$$\varphi_1=\sum_k c_k\langle\,\cdot\,u_k\xi_\tau,u_k\xi_\tau\rangle$$
is normal and regular. Both strong generation conditions follow from the weak density of $\C[u_k]$, since $(u_k)$ is adjoint-closed. Composing $E_1$ with $M_{\mathrm{fin}}\subset\CB_{\varphi_1}$, by Theorem~\ref{Thm ucp to PB}(ii), we have that $M_{\mathrm{fin}}\subset p_1\CA p_1$ has the weak Dixmier property.

For $M_\infty$, take an nrsg hyperstate by Example~\ref{exists nrsg hyperstate}. Composing $E_\infty$ with the boundary inclusion and applying Theorem~\ref{Thm ucp to PB}(i), we have the same conclusion for this corner. Product nets of the two unitary averaging nets, after applying (\ref{eq:central-block-average}), give an element of $M'\cap\CA$ in the closed convex unitary orbit of $x$.
\end{proof}

We now turn to the partial weak Dixmier property.
\begin{definition}\label{def:M-bimodular-semifinite-map}
Let $M\subset\CA$ and $M\subset\CB$ be W$^*$-inclusions.
A map $\mathcal{T}:\CA_+\to\widehat{\CB}_+$ is called an
\textbf{$M$-bimodular semifinite positive map} if it is additive,
positively homogeneous and satisfies
$$
\mathcal{T}(a^*xa)=a^*\mathcal{T}(x)a\qquad(x\in\CA_+,\ a\in M).
$$
We require normality, meaning preservation of increasing bounded nets,
faithfulness, and ultraweak density of
$$
\mathfrak m_{\mathcal{T}}^+=\{x\in\CA_+\mid \mathcal{T}(x)\in \CB_+\}.
$$
Here $\widehat{\CB}_+$ is the extended positive cone, and
$\mathcal{T}(x)<\infty$ will always mean that $\mathcal{T}(x)$ is bounded.
\end{definition}

For every $\rho\in \CB_*^+$, the function $\rho\circ\mathcal{T}$ is a normal
weight. In particular, its sublevel sets are ultraweakly closed. It follows
that, for $C<\infty$, the set
\begin{equation}\label{eq:weight-sublevel}
\{x\in\CA_+\mid \mathcal{T}(x)\leq C1\}
\end{equation}
is ultraweakly closed.
 We use this scalar interpretation of lower
semicontinuity throughout; see \cite[Sections~1--2]{Ha79OVW}.

When the invariant state is replaced by an invariant
semifinite weight, Ces\`aro limits still satisfy the following
multiplicativity.

\begin{lemma}\label{lemma weight preserving}
Let $\varphi_\CA$ be a normal faithful semifinite weight on a von Neumann
algebra $\CA$, and let $\CP:\CA\to\CA$ be a normal ucp map satisfying
$\varphi_\CA\circ \CP=\varphi_\CA$. Fix a free ultrafilter $\omega$ and define
$$
E(x)=\operatorname*{wo-lim}_{n\to\omega}
\frac1n\sum_{k=0}^{n-1}\CP^k(x).
$$
If $x\in\CA_+$ and $\varphi_\CA(x)<\infty$, then
$\CP(E(x))=E(x)$ and $\CP(E(x)^2)=E(x)^2$.
\end{lemma}
\begin{proof}
Write $C_n(x)=(1/n)\sum_{k=0}^{n-1}\CP^k(x)$ and $y=E(x)$.
Since $\|\CP(C_n(x))-C_n(x)\|\le2\|x\|/n$, by normality of $\CP$, we have
$\CP(y)=y$. Lower semicontinuity and invariance of the weight give
$$
\varphi_\CA(y)\le\varphi_\CA(x)<\infty,
\qquad
\varphi_\CA(y^2)\le\|y\|\varphi_\CA(y)<\infty.
$$
By Kadison's inequality, $\CP(y^2)-y^2\geq0$. Since
$\varphi_\CA\circ \CP=\varphi_\CA$ and $\varphi_\CA(y^2)<\infty$,
$$\varphi_\CA(\CP(y^2)-y^2)
=\varphi_\CA(\CP(y^2))-\varphi_\CA(y^2)=0.$$
By faithfulness, we have $\CP(y^2)=y^2$.
\end{proof}

By this lemma, we have the following semifinite version of
Proposition~\ref{double ergodicity}.

\begin{theorem}\label{stronger double ergodicity}
Let $M\subset\CA$ be a W$^*$-inclusion. Assume that $M$ has separable
predual, and let $\varphi$ be an nrsg $M$-hyperstate. Assume that there exists a normal
faithful semifinite $M$-bimodular positive map
$\mathcal{T}:\CA_+\to\widehat{\CB_\varphi}_+$ in the preceding sense.
Set $Q=\CP_\varphi^o$, acting on $\CA$ by
$Q(x)=\sum_k y_kxy_k^*$. For any $x\in\CA_+$ with $\mathcal{T}(x)<\infty$, every
ultraweak cluster point of
$(1/n)\sum_{k=0}^{n-1}Q^k(x)$
belongs to $M'\cap\CA$.
\end{theorem}
\begin{proof}
Let $\zeta$ be the canonical normal faithful state on $\CB_\varphi$ and
let $\varphi_\CA=\zeta\circ\mathcal{T}$. This is a normal faithful weight.
It is semifinite because its finite positive domain contains the ultraweakly
dense cone $\mathfrak m_{\mathcal{T}}^+$.

Normality and $M$-bimodularity give, in the extended positive cone,
$$
\mathcal{T}(Q(x))=\sum_k y_k\mathcal{T}(x)y_k^*=Q(\mathcal{T}(x)).
$$
By (\ref{eq:boundary-stationarity}), $\zeta\circ Q=\zeta$ on
$(\CB_\varphi)_+$. This identity extends
to the extended positive cone by monotone approximation. Hence
$\varphi_\CA\circ Q=\varphi_\CA$.

Let $T$ be an ultraweak cluster point of $(1/n)\sum_{k=0}^{n-1}Q^k(x)$.
 By the proof
of Lemma~\ref{lemma weight preserving}, applied along a convergent subnet,
we have $Q(T)=T$ and $Q(T^2)=T^2$. Hence,
$$
\sum_k(y_kT-Ty_k)(y_kT-Ty_k)^*
=Q(T^2)-Q(T)T-TQ(T)+T^2=0.
$$
Hence $[T,y_k]=0$ for every $k$. Since
$\overline{\C[y_k]}^{\,\mathrm{w}}=M$, $T\in M'\cap\CA$.
\end{proof}

As in Theorem~\ref{Thm ucp to PB}, we can convert these
Ces\`aro limits into unitary averages.

\begin{theorem}\label{Thm semifinite map}
Let $M$ have separable predual and let $\varphi$ be an nrsg hyperstate.
Assume that one of the following conditions holds:
\begin{itemize}
\item[(i)] $M$ is properly infinite;
\item[(ii)] $M$ is finite with a normal faithful tracial state $\tau$ and
\begin{equation}\label{eq:unitary-measure-hyperstate}
\varphi(T)=\int_{\mathcal U(M)}
\langle Tu\xi_\tau,u\xi_\tau\rangle\,\mathrm d\mu(u)
\end{equation}
for some $\mu\in\prob(\mathcal U(M))$.
\end{itemize}
Let $M\subset\CA$ be a W$^*$-inclusion
and let $\mathcal{T}:\CA_+\to\widehat{\CB_\varphi}_+$ be a normal faithful
semifinite $M$-bimodular positive map. Then, for $x\in\CA_+$ with
$\mathcal{T}(x)<\infty$,
$$
\overline{\operatorname{conv}}^{\mathrm{w}}
\{uxu^*\mid u\in\mathcal U(M)\}\cap(M'\cap\CA)\ne\emptyset.
$$
\end{theorem}
\begin{proof}
Let $C=\|\mathcal{T}(x)\|$ and
$K_x=\overline{\operatorname{conv}}^{\mathrm{w}}\{uxu^*\mid u\in\mathcal U(M)\}$.
For $u\in\mathcal U(M)$, $\mathcal{T}(uxu^*)=u\mathcal{T}(x)u^*\leq C1$.
By the ultraweak closedness of (\ref{eq:weight-sublevel}),
$$\mathcal{T}(b)\leq C1\qquad(b\in K_x).$$

Suppose first that $M$ is properly infinite. Take isometries
$(v_i)\subset M$ with $v_i^*v_j=\delta_{ij}1$ and
$\sum_i v_iv_i^*=1$, and use the isomorphism
$$
\Theta:\CA\xrightarrow{\sim}\CA\bar\otimes B(\ell^2(\mathbb N)),
\qquad
\Theta(b)=\sum_{i,j}v_i^*bv_j\otimes e_{ij}.
$$
It maps $M$ onto $M\bar\otimes B(\ell^2(\mathbb N))$. As in the proof
of Theorem~\ref{Thm inner UCP eq to Dixmier}, by unitary averaging over the
type I tensor factor, we have $a\otimes1\in\Theta(K_x)$ for some $a\in\CA_+$.
Let $b=\Theta^{-1}(a\otimes1)$. Since $b\in K_x$ and $a=v_1^*bv_1$,
$$
\mathcal{T}(a)=v_1^*\mathcal{T}(b)v_1\le C1.
$$
By Theorem~\ref{stronger double ergodicity}, an ultraweak cluster point
$c$ of the Ces\`aro means of $(\CP_\varphi^o)^k(a)$ belongs to
$M'\cap\CA$.

The matrix-dilation argument in the proof of
Theorem~\ref{Thm inner UCP eq to Dixmier} applies to each $M$-inner ucp
map. Hence every Ces\`aro mean of $(\CP_\varphi^o)^k(a)$, tensored with
$1$, belongs to the weakly closed unitary convex hull of $a\otimes1$.
That hull is contained in $\Theta(K_x)$, so $c\otimes1\in\Theta(K_x)$.
Since $c\otimes1\in(M\bar\otimes B(\ell^2(\mathbb N)))'$,
$$\Theta^{-1}(c\otimes1)\in K_x\cap(M'\cap\CA).$$

Suppose now that $M$ is finite and $\varphi$ satisfies
(\ref{eq:unitary-measure-hyperstate}).
With the present vector-state convention,
$$
\CP_\varphi^o(b)=\int_{\mathcal U(M)}u^*bu\,\mathrm d\mu(u).
$$
Its iterates and Ces\`aro means preserve $K_x$. Their ultraweak cluster
points belong to $M'\cap\CA$ by
Theorem~\ref{stronger double ergodicity}, which proves the assertion.
\end{proof}

Composing an operator-valued weight onto $M$ with the
boundary inclusion recovers Isono's result.

\begin{corollary}[\cite{Iso25}]\label{cor OVW}
Let $M\subset\CA$ be an inclusion
of countably decomposable von Neumann algebras,
and let $\mathcal{T}:\CA_+\to\widehat M_+$ be a normal faithful semifinite
operator-valued weight. For every $x\in\CA_+$ such that $\mathcal{T}(x)$ is bounded,
$$
\overline{\operatorname{conv}}^{\mathrm{w}}
\{uxu^*\mid u\in\mathcal U(M)\}\cap(M'\cap\CA)\ne\emptyset.
$$
\end{corollary}
\begin{proof}
As in the beginning of the proof of Corollary~\ref{cor expectation},
we may assume that $M$ has separable predual.
Write $M=M_{\mathrm{fin}}\oplus M_\infty$ for its finite and properly infinite parts,
with units $p_1,p_\infty$. Averaging over the unitaries
$p_1+e^{2\pi it}p_\infty$ sends $x$ to
$p_1xp_1+p_\infty xp_\infty$ within its unitary convex hull.

The restrictions $\mathcal{T}_i:(p_i\CA p_i)_+\to\widehat{p_iM}_+$ are normal,
faithful and semifinite. Indeed, compression of the ultraweakly dense
finite positive domain of $\mathcal{T}$ is ultraweakly dense in $(p_i\CA p_i)_+$,
and
$$
\mathcal{T}_i(p_iap_i)=p_i\mathcal{T}(a)p_i.
$$
Moreover, $\mathcal{T}_i(p_ixp_i)$ is bounded.

On $M_{\mathrm{fin}}$ take an atomic measure on a countable symmetric family of
unitaries generating $M_{\mathrm{fin}}$, with every atom having positive mass. Then we
have an nrsg hyperstate with respect to a
normal faithful tracial state. On $M_\infty$ use
Example~\ref{exists nrsg hyperstate}. Compose each $\mathcal{T}_i$ with the
extension to extended positive cones of the canonical embedding
$p_iM\subset\CB_{\varphi_i}$. These composites satisfy the hypotheses of
Theorem~\ref{Thm semifinite map}; no normalization on $p_iM$ is required.
Apply that theorem separately to the two positive diagonal blocks.

Finally, block-diagonal unitaries in
$\mathcal U(M_{\mathrm{fin}})\oplus\mathcal U(M_\infty)$ belong to $\mathcal U(M)$.
Taking product nets of the two averaging nets, we have a limit in
$M'\cap\CA$, still in the original unitary convex hull.
\end{proof}

\section{The relative bicentralizer conjecture}
\label{sec relative bicentralizer}

In this section, we prove Theorem~\ref{letterthm relative bicentralizer}.
Fix an inclusion $M\subset P$ of countably decomposable von Neumann algebras with
a normal faithful conditional expectation $E:P\to M$. We only need to
prove that $M\subset c(P)$ has the weak Dixmier property.

By the same argument as in the beginning of the proof of
Corollary~\ref{cor expectation}, we may assume that $M$ has separable
predual; see also \cite[Theorems~D and~E(6)]{Ma25}.
For the remainder of this section, we therefore assume that $M$ has separable predual,
while $P$ need only be countably decomposable.
Fix a normal faithful state $\phi$ on $M$, and let $\rho=\phi\circ E$.
We use the compatible realizations
$$c_\phi(M)\subset c_\rho(P)=P\rtimes_{\sigma^\rho}\R.$$
We write $\phi^{it}$ for the canonical implementing unitaries in $c_\phi(M)$.
Let $\CA=c_\rho(P)$, and let $\varphi_\CA=\rho\circ T$
be the dual weight of $\rho$, where $T:\CA_+\to\widehat P_+$ is the canonical
operator-valued weight. We use the notation
$h=\frac{\d\varphi_\CA}{\d\tau_\CA}$ and $H=\log h$ from
Subsection~\ref{sec:core-weights}, where $\tau_\CA$ is the canonical trace on
$\CA$. Here $\lambda_t=h^{it}=\phi^{it}$.
The modular action $\sigma_t^{\varphi_\CA}=\operatorname{Ad}(\lambda_t)$ restricts to
$\sigma_t^\phi$ on $M$. Take the $(M,\phi)$-hyperstate
$\varphi$ and the inner ucp coefficients $(y_k)$ from
Example~\ref{exists nrsg hyperstate}, and define
\begin{equation}\label{eq:core-inner-map}
Q(x)=\sum_k y_kxy_k^*\qquad(x\in\CA).
\end{equation}

To prove that $M\subset\CA$ has the inner
UCP-Dixmier property, we only need to prove that
$d:=Q(aa^*)-aa^*=0$ for every $a\in\har(Q,\CA)$.
As in the proof of Proposition~\ref{double ergodicity} and the argument
showing $E(x)\in\har(\CP)$ in Lemma~\ref{lemma weight preserving},
followed by Ces\`aro averaging, we have
$$
\begin{aligned}
&Q(aa^*)=aa^*\quad(a\in\har(Q,\CA))\\
\Longrightarrow\quad &\har(Q,\CA)=M'\cap\CA\\
\Longrightarrow\quad &M\subset\CA\text{ has the inner UCP-Dixmier property}.
\end{aligned}
$$

Fix $a\in\har(Q,\CA)$. By Kadison's inequality, $d\geq0$.
Lemma~\ref{lem:positive-localization} reduces $d=0$ to proving that
every $x\in\CA_+$ with $0\leq x\leq d$ and
$\varphi_\CA(x)<\infty$ must be $x=0$. Such an $x$ satisfies
$$\sum_{k=0}^{n-1}Q^k(x)\leq\sum_{k=0}^{n-1}Q^k(d)
=Q^n(aa^*)-aa^*\leq C1\qquad\text{with }C=\|a\|^2.$$
After constructing the pairing and the self-adjoint contraction $S$
in Lemma~\ref{lem:pairing}, Lemmas~\ref{lem:partial-sum-estimate} and \ref{lem:cutoff-estimates} prove $\varphi_\CA(x)=0$ for such $x$.
By faithfulness, we then have $x=0$.

Theorem~\ref{Thm inner UCP eq to Dixmier} converts the inner
UCP-Dixmier property into the weak Dixmier property when $M$ is properly infinite.
For finite $M$, we take $\phi$ tracial so that the Ces\`aro means are
already unitary averages. The general case follows by decomposing
$M$ into its finite and properly infinite parts.
\medskip

Since $\phi\circ Q=\phi$, normality and $M$-bimodularity of $E$ and $T$ give
\begin{equation}\label{eq:weight-preserving}
\varphi_\CA\circ Q =\phi\circ E\circ T\circ Q =\phi\circ Q\circ E\circ T =\phi\circ E\circ T=\varphi_\CA,
\end{equation}
where the compositions are understood on the extended positive cone.

Define
$$\mathfrak m_{\varphi_\CA}
=\operatorname{span}\{a\in\CA_+\mid \varphi_\CA(a)<\infty\},\qquad
\xi(a)=h^{1/4}ah^{1/4}\quad(a\in\mathfrak m_{\varphi_\CA}).$$
On $L^2(\CA,\tau_\CA)$ we use the inner product
$\langle X,Y\rangle_2=\tau_\CA(Y^*X)$, linear in the first variable.

Define $S:D\to D$, where $D=\{\xi(a)\mid a\in\mathfrak m_{\varphi_\CA}\}$, by
\begin{equation}\label{eq:implementation}
S\xi(a)=\xi(Q(a))\qquad(a\in\mathfrak m_{\varphi_\CA}).
\end{equation}
This is well-defined since $\xi$ is injective and
$Q(\mathfrak m_{\varphi_\CA})\subset\mathfrak m_{\varphi_\CA}$
by (\ref{eq:weight-preserving}).

\begin{lemma}\label{lem:pairing}\label{lem:kms}
For every $a\in\mathfrak m_{\varphi_\CA}$, we have $\xi(a)\in L^2(\CA,\tau_\CA)$.
Let $x\in\CA_+$ satisfy $\varphi_\CA(x)<\infty$. Then
$$\omega_x(a)=\tau_\CA(h^{1/2}xh^{1/2}a)\qquad(a\in\CA)$$
defines a finite normal positive functional on $\CA$, with
$\omega_x(1)=\varphi_\CA(x)$, and
\begin{equation}\label{eq:pairing}
\langle \xi(a),\xi(x)\rangle_2=\omega_x(a)
\qquad(a\in\mathfrak m_{\varphi_\CA}).
\end{equation}
Moreover, $S$ extends to a self-adjoint contraction on $L^2(\CA,\tau_\CA)$.
\end{lemma}
\begin{proof}

For $a\in\mathfrak m_{\varphi_\CA}$, let
$$k(a)=h^{1/2}ah^{1/2}\in L^1(\CA,\tau_\CA).$$
We first prove the assertions about $\xi$ and $\omega_x$.
Both $ah^{1/2}$ and $h^{1/2}a$ belong to $L^2(\CA,\tau_\CA)$.
Traciality and the Cauchy--Schwarz inequality give
\begin{equation}\label{eq symmetric embedding bound}
\begin{aligned}
\|\xi(a)\|_2^2
&=\tau_\CA(h^{1/4}a^*h^{1/2}ah^{1/4})\\
&=\tau_\CA\bigl((ah^{1/2})^*(h^{1/2}a)\bigr)\\
&\leq\|ah^{1/2}\|_2\|h^{1/2}a\|_2\\
&=\tau_\CA(h^{1/2}a^*ah^{1/2})^{1/2}
  \tau_\CA(h^{1/2}aa^*h^{1/2})^{1/2}\\
&=\varphi_\CA(a^*a)^{1/2}\varphi_\CA(aa^*)^{1/2}.
\end{aligned}
\end{equation}
The calculation is first made for $a_n=e_nae_n$, where
$e_n=\mathds{1}_{[1/n,n]}(h)$. The convergences
$a_nh^{1/2}\to ah^{1/2}$ and $h^{1/2}a_n\to h^{1/2}a$
in $L^2$ justify passage to the limit.

Since $k(x)\in L^1(\CA,\tau_\CA)_+$ and $\tau_\CA(k(x))=\varphi_\CA(x)$,
$\omega_x$ is a finite normal positive functional with
$\omega_x(1)=\varphi_\CA(x)$.
To prove (\ref{eq:pairing}), let
$$e_n=\mathds{1}_{[\frac1n,n]}(h),\qquad x_n=e_nxe_n,\qquad a_n=e_nae_n.$$
By (\ref{eq:tail}), the projections $e_n$ have finite trace.
By traciality in $e_n\CA e_n$, we have
$$\langle \xi(a_n),\xi(x_n)\rangle_2
=\tau_\CA(h^{1/2}x_nh^{1/2}a_n).$$
Since $e_nh=he_n$ and $e_n\nearrow1$ strongly,
$$
k(x_n)=e_nk(x)e_n\longrightarrow k(x)\quad\text{in }L^1,\qquad \xi(x_n)=e_n\xi(x)e_n\longrightarrow\xi(x)\quad\text{in }L^2,\qquad \xi(a_n)\longrightarrow\xi(a)\quad\text{in }L^2.
$$
Moreover,
$$\sup_n\|a_n\|\leq\|a\|,\qquad
a_n\longrightarrow a\quad\text{$\ast$-strongly}.$$
Passing to the limit proves (\ref{eq:pairing}).

We next prove that $S$ extends to a self-adjoint contraction.
Identifying $\CA_*$ with $L^1(\CA,\tau_\CA)$,
we first show that the preadjoint of $Q$ satisfies
\begin{equation}\label{eq:kms}
Q_*k(a)=k(Q(a))\qquad(a\in\mathfrak m_{\varphi_\CA}).
\end{equation}
Let $v_k=\sigma_{i/2}^\phi(y_k^*)$. By
Example~\ref{exists nrsg hyperstate}, $(v_k)$ is a permutation of
$(y_k)$. We have
\begin{equation}\label{eq:half-strip-products}
y_k^*h^{1/2}=h^{1/2}v_k,\qquad
h^{1/2}y_k=v_k^*h^{1/2}.
\end{equation}
Formula (\ref{eq:half-strip-products}) follows first on compact spectral
vectors for $H$, and then for the closed measurable products.
For $a\in\CA_+$ with $\varphi_\CA(a)<\infty$, we have
$$y_k^*k(a)y_k=k(v_kav_k^*).$$
By (\ref{eq:half-strip-products}), the positive partial sums
$\sum_{k\leq n}y_k^*k(a)y_k$ converge in $L^1$, since
$$\tau_\CA\left(\sum_{k\leq n}y_k^*k(a)y_k\right)
=\tau_\CA\left(k(a)\sum_{k\leq n}y_ky_k^*\right)
\nearrow\varphi_\CA(a).$$
By monotone convergence of the corresponding quadratic forms, we have
$$Q_*k(a)=\sum_k y_k^*k(a)y_k
=k\left(\sum_kv_kav_k^*\right)=k(Q(a)).$$
This proves (\ref{eq:kms}) for positive $a$, and the general case
follows by linearity.

By (\ref{eq:kms}) and (\ref{eq:pairing}), for
$a,b\in\mathfrak m_{\varphi_\CA}\cap\CA_+$,
$$
\langle S\xi(a),\xi(b)\rangle_2 =\tau_\CA(k(b)Q(a))=\tau_\CA(Q_*k(b)a) =\tau_\CA(k(Q(b))a)=\langle\xi(a),S\xi(b)\rangle_2.
$$
By linearity, we have $\langle Sv,w\rangle_2=\langle v,Sw\rangle_2$
for $v,w\in D$. Also $S(D)\subset D$
by (\ref{eq:weight-preserving}). For $a\in\mathfrak m_{\varphi_\CA}$,
(\ref{eq:implementation}), (\ref{eq symmetric embedding bound}), Kadison's inequality for
$Q^n$, and $\varphi_\CA\circ Q^n=\varphi_\CA$ give
\begin{align*}
\|S^n \xi(a)\|_2^2
&=\|\xi(Q^n(a))\|_2^2\\
&=\|h^{1/4}Q^n(a)h^{1/4}\|_2^2\\
&=\tau_\CA(h^{1/2}Q^n(a)^*h^{1/2}Q^n(a))\\
&\leq\varphi_\CA((Q^n(a))^*Q^n(a))^{1/2}
       \varphi_\CA(Q^n(a)(Q^n(a))^*)^{1/2}\\
&\leq\varphi_\CA(Q^n(a^*a))^{1/2}
       \varphi_\CA(Q^n(aa^*))^{1/2}\\
&=\varphi_\CA(a^*a)^{1/2}\varphi_\CA(aa^*)^{1/2}.
\end{align*}
Hence
$$C_v:=\sup_{m\geq0}\|S^m v\|_2<\infty\qquad(v\in D).$$
For $v\in D$, by symmetry, we have
\begin{equation}\label{eq:S-square-bound}
\|Sv\|_2^2=\langle S^2v,v\rangle_2
\leq\|S^2v\|_2\|v\|_2.
\end{equation}
Iterating (\ref{eq:S-square-bound}), we have
$$\|Sv\|_2
\leq\|S^{2^n}v\|_2^{1/2^n}\|v\|_2^{1-1/2^n}
\leq C_v^{1/2^n}\|v\|_2^{1-1/2^n}
\longrightarrow\|v\|_2.$$

It remains to check that $D$ is dense. With
$e_n=\mathds{1}_{[1/n,n]}(h)$, both $h$ and $h^{-1}$ are bounded on $e_n$,
and $\tau_\CA(e_n)<\infty$. Every bounded $b\in e_n\CA e_n$ has the form
$$b=\xi(h^{-1/4}bh^{-1/4}),\qquad
h^{-1/4}bh^{-1/4}\in e_n\CA e_n\subset\mathfrak m_{\varphi_\CA}.$$
These finite-corner elements are dense in $L^2(\CA,\tau_\CA)$.
Therefore $S$ extends to a self-adjoint contraction.
\end{proof}

Let $f\in C_c^\infty(\R)$ be real with $0\leq f\leq1$, equal to $1$
near $0$, even and nonincreasing in $|s|$. Define $H_R=f(H/R)$,
$R\geq1$. Then $H_R\nearrow1$ strongly as $R\to\infty$, and
by (\ref{eq:core-normalization}), we have
$$\varphi_\CA(H_R)=R\int_\R f(s)\,\d s<\infty.$$

\begin{lemma}\label{lem:partial-sum-estimate}
Let $x\in\CA_+$ satisfy $\varphi_\CA(x)<\infty$. Assume that there
is a constant $0\leq C<\infty$ such that
\begin{equation}\label{eq:bounded-positive-sums}
\sum_{k=0}^{n-1}Q^k(x)\leq C1\qquad(n\geq1).
\end{equation}
Then
\begin{equation}\label{eq:finite-weight-pairing-bound}
\varphi_\CA(x)
\leq\liminf_{R\to\infty}
C\|(1-S)^{1/2}\xi(H_R)\|_2^2.
\end{equation}
\end{lemma}
\begin{proof}
The case $\varphi_\CA(x)=0$ is immediate. Assume that $\varphi_\CA(x)>0$.
Let $a_n=\sum_{k=0}^{n-1}Q^k(x)\leq C1$.
By (\ref{eq:weight-preserving}) and (\ref{eq:implementation}),
$$\varphi_\CA(a_n)=n\varphi_\CA(x)<\infty,\qquad
(1-S)\xi(a_n)=\xi(x-Q^n(x)).$$
By (\ref{eq:pairing}) and positivity,
\begin{equation}\label{eq:partial-sum-bound}
\|(1-S)^{1/2}\xi(a_n)\|_2^2 =\langle\xi(x-Q^n(x)),\xi(a_n)\rangle_2 =\omega_x(a_n)-\omega_{a_n}(Q^n(x)) \leq\omega_x(a_n) \leq C\omega_x(1)=C\varphi_\CA(x).
\end{equation}
Fix $R\geq1$.
By (\ref{eq:pairing}) and positivity,
$\omega_x(H_R)=\overline{\omega_{H_R}(x)}=\omega_{H_R}(x)$.
Since $a_n-Q(a_n)=x-Q^n(x)$ and $1-S\geq0$,
(\ref{eq:implementation}) and (\ref{eq:partial-sum-bound}) give
\begin{equation}\label{eq:partial-sum-cutoff-bound}
\begin{aligned}
&|\omega_x(H_R)-\omega_{H_R}(Q^n(x))|^2\\
=&\bigl|\omega_{H_R}(x-Q^n(x))\bigr|^2\\
=&\bigl|\langle\xi(x-Q^n(x)),\xi(H_R)\rangle_2\bigr|^2\\
=&\bigl|\langle(1-S)\xi(a_n),\xi(H_R)\rangle_2\bigr|^2\\
=&\bigl|\langle(1-S)^{1/2}\xi(a_n),
                  (1-S)^{1/2}\xi(H_R)\rangle_2\bigr|^2\\
\leq&\|(1-S)^{1/2}\xi(a_n)\|_2^2
          \|(1-S)^{1/2}\xi(H_R)\|_2^2\\
\leq&C\varphi_\CA(x)\|(1-S)^{1/2}\xi(H_R)\|_2^2.
\end{aligned}
\end{equation}
By (\ref{eq:bounded-positive-sums}), for every $N\geq1$,
$$\sum_{n=0}^{N-1}\omega_{H_R}(Q^n(x)) =\omega_{H_R}\left(\sum_{n=0}^{N-1}Q^n(x)\right) \leq C\omega_{H_R}(1)=C\varphi_\CA(H_R)<\infty.$$
Letting $N\to\infty$, we have
$$\sum_{n=0}^{\infty}\omega_{H_R}(Q^n(x))
\leq C\varphi_\CA(H_R)<\infty,$$
so $\omega_{H_R}(Q^n(x))\to0$ as $n\to\infty$.
Letting $n\to\infty$ in (\ref{eq:partial-sum-cutoff-bound}), we have
\begin{equation}\label{eq:cutoff-pairing-bound}
|\omega_x(H_R)|^2
\leq C\varphi_\CA(x)\|(1-S)^{1/2}\xi(H_R)\|_2^2
\qquad(R\geq1).
\end{equation}
Since $H_R\nearrow1$ strongly as $R\to\infty$, normality of $\omega_x$
and (\ref{eq:cutoff-pairing-bound}) give
$$
\varphi_\CA(x)^2=|\omega_x(1)|^2 =\lim_{R\to\infty}|\omega_x(H_R)|^2 \leq\liminf_{R\to\infty} C\varphi_\CA(x)\|(1-S)^{1/2}\xi(H_R)\|_2^2.
$$
Dividing by $\varphi_\CA(x)$ proves (\ref{eq:finite-weight-pairing-bound}).
\end{proof}

Let $\nu$ be the spectral distribution of $\log\Delta_\phi$ under
$\varphi$. By (\ref{eq symmetric hyperstate moments}),
$$m_2:=\int_\R s^2\,\d\nu(s)
=\varphi((\log\Delta_\phi)^2)<\infty.$$

\begin{lemma}\label{lem:cutoff-estimates}
For every $R\geq1$,
\begin{equation}\label{eq:cutoff-quadratic-form}
\|(1-S)^{1/2}\xi(H_R)\|_2^2\leq\frac{m_2\|f'\|_2^2}{2R}.
\end{equation}
Moreover, if $x\in\CA_+$ satisfies $\varphi_\CA(x)<\infty$ and
$\sum_{k=0}^{n-1}Q^k(x)\leq C1$ for some $0\leq C<\infty$ and every $n\geq1$, then $x=0$.
\end{lemma}
\begin{proof}
Let $g\in C_c^\infty(\R)$ be real. By (\ref{eq:core-normalization}),
$g(H)\in\mathfrak m_{\varphi_\CA}$, and $g(H)\in\CA_{\varphi_\CA}$.
Expanding the commutators, we have
$$\sum_k[y_k,g(H)][y_k,g(H)]^*
=Q(g(H)^2)-Q(g(H))g(H)-g(H)Q(g(H))+g(H)^2.$$
By Kadison's inequality, (\ref{eq:weight-preserving}), and
(\ref{eq:core-normalization}),
$$\varphi_\CA(Q(g(H))^2)\leq\varphi_\CA(Q(g(H)^2))
=\varphi_\CA(g(H)^2)=\int_\R |g(s)|^2\,\d s<\infty.$$
Hence all four terms on the right belong to
$\mathfrak m_{\varphi_\CA}$. Applying $\varphi_\CA$ and using the $\varphi_\CA$-centralizer property of $g(H)$,
the linear extension of (\ref{eq:pairing}) to self-adjoint elements,
and (\ref{eq:implementation}), we have
\begin{equation}\label{eq:commutator-quadratic-form}
\begin{aligned}
\sum_k\varphi_\CA([y_k,g(H)][y_k,g(H)]^*)
&=2\bigl(\varphi_\CA(g(H)^2)-\varphi_\CA(g(H)Q(g(H)))\bigr)\\
&=2\bigl(\langle\xi(g(H)),\xi(g(H))\rangle_2
       -\langle S\xi(g(H)),\xi(g(H))\rangle_2\bigr)\\
&=2\|(1-S)^{1/2}\xi(g(H))\|_2^2.
\end{aligned}
\end{equation}
We compute the left-hand side by proving
\begin{equation}\label{eq:commutator-integral}
\sum_k\varphi_\CA([y_k,g(H)][y_k,g(H)]^*)
=\int_\R\int_\R|g(r+s)-g(r)|^2\,\d r\,\d\nu(s).
\end{equation}
We use the unitary Fourier transform
$$\widehat g(t)=(2\pi)^{-1/2}\int_\R e^{-itr}g(r)\,\d r.$$
By the crossed-product relation, we have
\begin{equation}\label{eq:commutator-fourier}
[y_k,g(H)]=(2\pi)^{-1/2}\int_\R
\widehat g(t)(y_k-\sigma_t^\phi(y_k))\lambda_t\,\d t.
\end{equation}
With the normalization in (\ref{eq:core-normalization}), for $X=(2\pi)^{-1/2}\int_\R a_t\lambda_t\,\d t=(2\pi)^{-1/2}\int_\R a_t e^{itH}\,\d t$, we have
\begin{equation}\label{eq:dual-weight-plancherel}
\varphi_\CA(X^*X)=\int_\R\rho(a_t^*a_t)\,\d t,\qquad
\varphi_\CA(XX^*)=\int_\R\rho(a_ta_t^*)\,\d t,
\end{equation}
The identities in (\ref{eq:dual-weight-plancherel}) hold first on the crossed-product Hilbert algebra
and extend by its $L^2$ isometry; see \cite{Ha78Dual}.
In the first identity in (\ref{eq:dual-weight-plancherel}), the zeroth coefficient is
$\int_\R\sigma_{-t}^\rho(a_t^*a_t)\,\d t$, and the modular invariance
of $\rho$ removes this twist.

By $\varphi=\sum_k\langle\,\cdot\,y_k^*\xi_\phi,y_k^*\xi_\phi\rangle$
and the definition of $\nu$ as the spectral distribution of $\log\Delta_\phi$ under $\varphi$, we have
\begin{align*}
\sum_k\phi\bigl((y_k-\sigma_t^\phi(y_k))
                  (y_k-\sigma_t^\phi(y_k))^*\bigr)
&=\sum_k\|(1-\Delta_\phi^{it})y_k^*\xi_\phi\|^2\\
&=\sum_k\big\langle(1-\Delta_\phi^{-it})(1-\Delta_\phi^{it})
       y_k^*\xi_\phi,y_k^*\xi_\phi\big\rangle\\
&=\varphi\bigl((1-\Delta_\phi^{-it})(1-\Delta_\phi^{it})\bigr)\\
&=\int_\R(1-e^{-its})(1-e^{its})\,\d\nu(s)\\
&=\int_\R|1-e^{its}|^2\,\d\nu(s).
\end{align*}
By (\ref{eq:commutator-fourier}), (\ref{eq:dual-weight-plancherel}),
and scalar Plancherel,
$$
\begin{aligned}
\sum_k\varphi_\CA([y_k,g(H)][y_k,g(H)]^*)
&=\int_\R|\widehat g(t)|^2
       \int_\R|1-e^{its}|^2\,\d\nu(s)\,\d t\\
&=\int_\R\int_\R|\widehat g(t)|^2|1-e^{its}|^2\,\d t\,\d\nu(s)\\
&=\int_\R\int_\R|g(r+s)-g(r)|^2\,\d r\,\d\nu(s).
\end{aligned}
$$
This proves (\ref{eq:commutator-integral}). Now take $g(r)=f(r/R)$,
so $g(H)=H_R$. Since
$\|g(\,\cdot\,+s)-g\|_2
\leq|s|\|g'\|_2
=\frac{|s|}{\sqrt R}\|f'\|_2,$
by (\ref{eq:commutator-integral}), we have
\begin{equation}\label{eq:cutoff-commutator-bound}
\sum_k\varphi_\CA([y_k,H_R][y_k,H_R]^*)
\leq\frac{m_2\|f'\|_2^2}{R}.
\end{equation}

Combining (\ref{eq:commutator-quadratic-form}) with $g(H)=H_R$ and
(\ref{eq:cutoff-commutator-bound}) proves (\ref{eq:cutoff-quadratic-form}).

Now let $x$ satisfy the hypotheses of Lemma~\ref{lem:partial-sum-estimate}.
By (\ref{eq:finite-weight-pairing-bound}) and (\ref{eq:cutoff-quadratic-form}),
$$0\leq\varphi_\CA(x)
\leq\liminf_{R\to\infty}\frac{Cm_2\|f'\|_2^2}{2R}=0.$$
Hence $\varphi_\CA(x)=0$, and by faithfulness of $\varphi_\CA$, we have $x=0$.
\end{proof}

We can now identify $\har(Q,\CA)$.
\begin{proposition}\label{prop:fixed}
The fixed-point space of $Q$ is
$$\har(Q,\CA)=M'\cap\CA.$$
\end{proposition}
\begin{proof}
We only need to prove that $\har(Q,\CA)\subset M'\cap\CA$.
Let $a\in\har(Q,\CA)$. By Kadison's inequality,
$$d:=Q(aa^*)-aa^*=Q(aa^*)-Q(a)Q(a)^*\geq0.$$
We have
$$\sum_{k=0}^{n-1}Q^k(d)=Q^n(aa^*)-aa^*
\leq\|a\|^2 1\qquad(n\geq1).$$
Suppose that $d\ne0$. By Lemma~\ref{lem:positive-localization},
take $0\ne x\leq d$ with $\varphi_\CA(x)<\infty$. Then
$$\sum_{k=0}^{n-1}Q^k(x)\leq\sum_{k=0}^{n-1}Q^k(d)
\leq\|a\|^2 1\qquad(n\geq1).$$
By Lemma~\ref{lem:cutoff-estimates}, we have $x=0$, a contradiction.
Hence $Q(aa^*)=aa^*$. Applying the same argument to $a^*\in\har(Q,\CA)$,
we have $Q(a^*a)=a^*a$, so $a$ belongs to the multiplicative domain of $Q$.
Expanding as in (\ref{yT-Ty}), we have
$$\sum_k(y_ka-ay_k)(y_ka-ay_k)^*=0.$$
Hence $[a,y_k]=0$ for every $k$. Since
$\overline{\C[y_k]}^{\,\mathrm{w}}=M$, $a\in M'\cap\CA$.
\end{proof}

Marrakchi proved the relative bicentralizer conjecture, in particular,
when $M$ is amenable, has no type $\mathrm{III}_1$ direct summand,
is a tensor product of two type $\mathrm{III}_1$ von Neumann algebras,
or admits a Cartan subalgebra \cite[Theorem~E(1)--(4)]{Ma25}.
For completeness, we give a new proof covering these cases as well.
We now finish the proof by applying
Theorem~\ref{Thm inner UCP eq to Dixmier}.
\begin{proof}[Proof of Theorem~\ref{letterthm relative bicentralizer}]
As in the beginning of the proof of Corollary~\ref{cor expectation},
we may assume that $M$ has separable predual.

Suppose first that $M$ is either finite or properly infinite.
Fix a normal faithful state $\phi$ on $M$, taking $\phi$ tracial
when $M$ is finite.
Let $Q$ be the map in (\ref{eq:core-inner-map}) on
$\CA=c_{\phi\circ E}(P)$, with coefficients from
Example~\ref{exists nrsg hyperstate}.
For $x\in\CA$, define
$$C_n(x)=\frac1n\sum_{k=0}^{n-1}Q^k(x),\qquad
K_x=\overline{\operatorname{conv}}^{\,\mathrm{w}}
\{uxu^*\mid u\in\mathcal U(M)\}.$$
Since
$$\|Q(C_n(x))-C_n(x)\|\leq\frac{2\|x\|}{n},$$
normality of $Q$ and Proposition~\ref{prop:fixed} imply that every
ultraweak cluster point of $(C_n(x))$ belongs to $M'\cap\CA$.

If $M$ is properly infinite, each $C_n$ is an $M$-inner ucp map.
Hence $M\subset\CA$ has the inner UCP-Dixmier property, and
by Theorem~\ref{Thm inner UCP eq to Dixmier}, we have the weak Dixmier
property.

If $M$ is finite, by the tracial choice in
Example~\ref{exists nrsg hyperstate}, we have
$$y_k=\lambda_ku_k,\qquad
Q(x)=\sum_k\lambda_k^2u_kxu_k^*,\qquad
\sum_k\lambda_k^2=1.$$
Hence $Q(K_x)\subset K_x$ and $C_n(x)\in K_x$ for every $n$.
Every ultraweak cluster point belongs to $K_x\cap(M'\cap\CA)$,
which proves the finite case.

For general $M$, write
$$M=M_{\mathrm{fin}}\oplus M_\infty$$
for its finite and properly infinite parts. We may assume that both
summands are nonzero.
Let $p_1,p_2$ be their units and let $P_i=p_iPp_i$. There is a
normal faithful conditional expectation
$$F:P\to P_1\oplus P_2,\qquad F(a)=p_1ap_1+p_2ap_2.$$
The restrictions
$$E_1=E|_{P_1}:P_1\to M_{\mathrm{fin}},\qquad
E_2=E|_{P_2}:P_2\to M_\infty$$
are normal faithful conditional expectations.

Take a normal faithful state $\phi$ on $M$ whose restriction to
$M_{\mathrm{fin}}$ is tracial, and let $\rho=\phi\circ E$,
$\CA=c_\rho(P)$, and $\rho_i=\rho|_{P_i}/\rho(p_i)$.
Since $p_i\in M_\phi$, by bimodularity, we have $p_i\in P_\rho$.
Hence $F$ preserves $\rho$ and extends to a normal faithful conditional
expectation
$$\widetilde F:\CA\to p_1\CA p_1\oplus p_2\CA p_2,\qquad
p_i\CA p_i\cong c_{\rho_i}(P_i).$$
For $x\in\CA$, since $p_1-p_2\in\mathcal U(M)$,
$$\widetilde F(x)=p_1xp_1+p_2xp_2
=\frac12\bigl(x+(p_1-p_2)x(p_1-p_2)\bigr)\in K_x.$$
The finite and properly infinite cases give the weak Dixmier property
for $M_{\mathrm{fin}}\subset p_1\CA p_1$ and
$M_\infty\subset p_2\CA p_2$, respectively.
As in the proof of Corollary~\ref{cor expectation}, taking product nets
of the two unitary averaging nets, we have
$$K_x\cap(M'\cap\CA)\ne\emptyset.$$
This proves that $M\subset c(P)$ has the weak Dixmier property.
Taking $P=M$, we have the last assertion.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{lettercor Connes bicentralizer}]
By Theorem~\ref{letterthm relative bicentralizer}, $M\subset c(M)$ has
the weak Dixmier property. Since $M$ is of type $\mathrm{III}_1$,
by \cite[Theorem~3.1]{Haagerup1987Uniqueness}, we have $\mathrm B(M,\phi)=\C1$ for every
normal faithful state $\phi$ on $M$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{lettercor relative bicentralizer}]
By Theorem~\ref{letterthm relative bicentralizer}, we have the weak Dixmier
property for $M\subset c(P)$. Hence by \cite[Theorem~D]{Ma25}, we have
(\ref{eq:target}) for every normal faithful state $\phi$ on $M$.
\end{proof}

\section{Kadison's problem on MASA}\label{sec:kadison}

In this section, we use the generating inner ucp map associated with an
nrsg hyperstate to give a new proof of the solution to Kadison's problem
(Theorem~\ref{letterthm kadison}).

Fix an inclusion $M\subset P$ of von Neumann algebras with separable
preduals and a normal faithful conditional expectation $E:P\to M$ as in
Theorem~\ref{letterthm kadison}. Fix a normal faithful state $\phi$ on $M$,
and let $\rho=\phi\circ E$.
Since $\rho$ is faithful, the only $x\in P$ with $\rho(ax)=0$ for all
$a\in P$ is $x=0$. By the Hahn--Banach theorem,
\begin{equation}\label{eq:faithful-density}
\overline{\{\rho(a\,\cdot\,)\mid a\in P\}}^{\|\,\cdot\,\|}=P_*.
\end{equation}

For a unital finite-dimensional subalgebra $F\subset P$, define
$$\Psi_F(x)=\int_{\mathcal U(F)}uxu^*\,\d u\qquad(x\in P),$$
where $\d u$ is the normalized Haar measure on $\mathcal U(F)$.
Then $\Psi_F$ is the normal conditional expectation onto $F'\cap P$.
For a finite-dimensional unital abelian subalgebra $D\subset P$, let
$\operatorname{At}(D)$ denote the set of minimal projections of $D$, and define
$$\Phi_D(x)=\sum_{p\in\operatorname{At}(D)}pxp\qquad(x\in P).$$
Then $\Phi_D=\Psi_D$ is the normal conditional expectation onto $D'\cap P$.
In particular,
\begin{equation}\label{eq:pinching-norm}
\|\theta\circ\Phi_D\|=\|\theta|_{D'\cap P}\|\qquad(\theta\in P_*).
\end{equation}
We use the same notation for a corner $ePe$ in place of $P$.

Take an nrsg $(M,\phi)$-hyperstate $\varphi$
with inner ucp coefficients $(y_k)\subset M$. For example, we can take
the hyperstate constructed in Example~\ref{exists nrsg hyperstate}.
In particular,
$$
\sum_k y_ky_k^*=1,\qquad
\overline{\C[y_k]}^{\,\mathrm{w}}=M.
$$
Define the normal $M$-inner ucp map
\begin{equation}\label{eq:kadison-inner-map}
Q(x)=\sum_k y_kxy_k^*\qquad(x\in P).
\end{equation}
The restriction of $Q$ to $M$ preserves $\phi$, and $Q$ is the map
$\CP_\varphi^o$ of Proposition~\ref{double ergodicity} for $\CA=P$.
We will also use this construction for the corners and central summands
in Lemma~\ref{lem:kadison-refinement} and
Proposition~\ref{prop:kadison-local}.

We first outline the proof. Let
$C_n=(1/n)\sum_{\ell=0}^{n-1}Q^\ell$ be the Ces\`aro means of $Q$, and let
$$M_\perp=\{\theta\in P_*\mid \theta|_M=0\}.$$
Since $P_*$ is separable, we can take a sequence $(\theta_n)_{n\geq1}$
which is norm dense in $M_\perp$. Let $\theta\in M_\perp$ and
$\varepsilon>0$; finitely many functionals, such as
$\theta_1,\ldots,\theta_n$, are treated simultaneously. When $M$ is
\textbf{continuous} (i.e., $M$ has no type $\mathrm I$ direct summand)
and properly infinite, the proof follows the chain
\begin{align}
&\har(Q,P)=\mathcal Z(M)
&&\text{(Proposition~\ref{double ergodicity})}
\notag\\
\Longrightarrow\quad&\|\theta\circ C_n\|\to0\quad(n\to\infty)
&&\text{(Corollary~\ref{cor:kadison-predual})}
\label{eq:kadison-outline-cesaro}\\
\Longrightarrow\quad&\exists\text{ matrix algebra }
F_{\theta,\varepsilon}\subset M:
\label{eq:kadison-outline-matrix}\\
&\qquad\|\theta|_{F_{\theta,\varepsilon}'\cap P}\|<\varepsilon
&&\text{(Proposition~\ref{prop:kadison-matrix})}
\notag\\
\Longrightarrow\quad&\exists\text{ finite-dimensional abelian }
D_{\theta,\varepsilon}\subset M:
\label{eq:kadison-outline-abelian}\\
&\qquad\|\theta\circ \Phi_{D_{\theta,\varepsilon}}\|
=\|\theta|_{D_{\theta,\varepsilon}'\cap P}\|<\varepsilon
&&\text{(Corollary~\ref{cor:kadison-pinch})}
\notag\\
\Longrightarrow\quad&\exists\text{ finite-dimensional abelian }
D_1\subset D_2\subset\cdots\subset M:
\label{eq:kadison-outline-refinement}\\
&\qquad\|\theta_j|_{D_n'\cap P}\|<2^{-n}\quad(j\leq n)
&&\text{(Lemma~\ref{lem:kadison-refinement})}
\notag\\
\Longrightarrow\quad&\theta_j|_{A_0'\cap P}=0\text{ for }
A_0=\textstyle\bigvee_nD_n\quad(j\geq1)
&&\text{(proof of Theorem~\ref{letterthm kadison})}
\label{eq:kadison-outline-limit}\\
\Longrightarrow\quad&A_0'\cap P\subset M
&&\text{(proof of Theorem~\ref{letterthm kadison})}
\label{eq:kadison-outline-commutant}\\
\Longrightarrow\quad&\text{every MASA }A\text{ of }M\text{ containing }A_0
\text{ satisfies}
\label{eq:kadison-outline-masa}\\
&\qquad A'\cap P=A
&&\text{(proof of Theorem~\ref{letterthm kadison})}.
\notag
\end{align}

The Poisson boundary method gives the generating inner ucp map $Q$ and,
by Proposition~\ref{double ergodicity} and
$M'\cap P=\mathcal Z(M)$, the fixed-point equality
$\har(Q,P)=\mathcal Z(M)$. The passage to
(\ref{eq:kadison-outline-cesaro}) is the standard predual Ces\`aro argument.
The main simplification is the passage from
(\ref{eq:kadison-outline-cesaro}) to
(\ref{eq:kadison-outline-matrix}): we obtain the matrix approximation
directly from the inner ucp maps, without passing through an AFD
subalgebra with the same relative commutant as in
\cite[Theorem~B]{Ma26}. The steps
(\ref{eq:kadison-outline-abelian})--(\ref{eq:kadison-outline-masa})
are well-established steps originating in Popa's work
\cite{Popa1981Kadison} and also used by Marrakchi \cite{Ma25,Ma26}.
For the passage to
(\ref{eq:kadison-outline-abelian}), we give a separate argument in
Proposition~\ref{prop:kadison-abelian}, which has the same purpose as
\cite[Lemma~1.1]{Ma26} but uses a different proof: we enlarge $F$ inside
the centralizer of a suitable state and use
(\ref{eq:kadison-haar-L2}). By (\ref{eq:pinching-norm}),
(\ref{eq:kadison-outline-abelian}) is the formulation of local
quantization for normal functionals vanishing on
$M'\cap P=\mathcal Z(M)$; see \cite[Definition~10.2]{Ma25}.
The recursive refinement
(\ref{eq:kadison-outline-refinement}) follows Popa's construction
\cite{Popa1981Kadison} and is essentially the same as
\cite[Lemma~1.3]{Ma26}, while the passage through
(\ref{eq:kadison-outline-limit}) and
(\ref{eq:kadison-outline-commutant}) to
(\ref{eq:kadison-outline-masa}) follows Popa's construction and the
predual argument in \cite[Proposition~10.5]{Ma25} and
\cite[Theorem~1.4]{Ma26}. We include these steps for completeness.
For finite $M$, Lemma~\ref{lem:kadison-finite} is essentially Popa's
averaging and refinement argument \cite{Popa1981Kadison}, using the
tracial case of Example~\ref{exists nrsg hyperstate} to express unitary
averaging through an inner ucp map.
\medskip

The following corollary follows from
Proposition~\ref{double ergodicity} and $M'\cap P=\mathcal Z(M)$.

\begin{corollary}\label{cor:kadison-predual}
Let $M\subset P$ be as in Theorem~\ref{letterthm kadison}, and let $Q$ be
defined by (\ref{eq:kadison-inner-map}). Then $\har(Q,P)=\mathcal Z(M)$.
Moreover, the Ces\`aro means $C_n=(1/n)\sum_{j=0}^{n-1}Q^j$ satisfy
$$\|\theta\circ C_n\|\longrightarrow0\quad(n\to\infty)$$
for every $\theta\in P_*$ with $\theta|_{\mathcal Z(M)}=0$.
\end{corollary}

\begin{proof}
The composition $P\xrightarrow{E}M\subset\CB_\varphi$ is a normal
faithful ucp map whose restriction to $M$ is the identity. By
Proposition~\ref{double ergodicity}, $\har(Q,P)=M'\cap P=\mathcal Z(M)$.

Let $T=Q_*$ be the predual map on $P_*$, so that $T\theta=\theta\circ Q$.
The annihilator of $\operatorname{Ran}(\id-T)$ in $P=(P_*)^*$ is
$\har(Q,P)=\mathcal Z(M)$. Hence by the Hahn--Banach theorem, we have
$$
\overline{\operatorname{Ran}(\id-T)}^{\|\,\cdot\,\|}
=\{\theta\in P_*\mid \theta|_{\mathcal Z(M)}=0\}.
$$
If $\theta=(\id-T)\eta$ for some $\eta\in P_*$, then we have
$$
\|\theta\circ C_n\|
=\left\|\frac{1}{n}\sum_{j=0}^{n-1}T^j\theta\right\|
=\frac{1}{n}\|\eta-T^n\eta\|
\leq\frac{2\|\eta\|}{n}.
$$
Since $\|\theta\circ C_n\|\leq\|\theta\|$ for all $\theta\in P_*$ and
$n\geq1$, the convergence extends to the norm closure of
$\operatorname{Ran}(\id-T)$, which finishes the proof.
\end{proof}

We next approximate normal $M$-inner ucp maps by $M$-inner ucp maps with
finitely many inner ucp coefficients.

\begin{lemma}\label{lem:kadison-truncation}
Let $M\subset P$ be a W$^*$-inclusion, and let
$R(x)=\sum_{i\geq1}a_ixa_i^*$ be a normal $M$-inner ucp map on $P$.
Then there are $M$-inner ucp maps $R_m$ on $P$, each with finitely many
inner ucp coefficients, such that
$$\|\theta\circ R_m-\theta\circ R\|\longrightarrow0\quad(m\to\infty)$$
for every $\theta\in P_*$.
\end{lemma}

\begin{proof}
For $m\geq1$, define
$$
b_m=\left(1-\sum_{i=1}^m a_ia_i^*\right)^{1/2},\qquad
R_m(x)=\sum_{i=1}^m a_ixa_i^*+b_mxb_m.
$$
Since $b_m\in M$, each $R_m$ is an $M$-inner ucp map with $m+1$ inner
ucp coefficients. For $\theta\in P_*^+$, the functional
$\theta\circ R_m-\theta\circ R$ is the difference of the positive
functionals $\theta(b_m\,\cdot\,b_m)$ and
$\sum_{i>m}\theta(a_i\,\cdot\,a_i^*)$. Since
$\sum_{i>m}a_ia_i^*=b_m^2$, we have
$$
\|\theta\circ R_m-\theta\circ R\|\leq2\theta(b_m^2)\longrightarrow0
\quad(m\to\infty).
$$
Every normal functional is a linear combination of positive normal
functionals, which proves the lemma.
\end{proof}

When $M$ is properly infinite, an $M$-inner ucp map with finitely many
inner ucp coefficients is a compression of an endomorphism of $P$ whose
range is the relative commutant of a full matrix algebra in $M$. The
following lemma removes the compression asymptotically.

\begin{lemma}\label{lem:kadison-endomorphism}
Let $M\subset P$ be a W$^*$-inclusion such that $M$ is a properly
infinite von Neumann algebra with separable predual. Let
$R(x)=\sum_{i=1}^r a_ixa_i^*$ be an $M$-inner ucp map on $P$. Then there
are normal unital injective endomorphisms $\alpha_n:P\to P$ and unital
full matrix algebras $F_n\subset M$ such that
$$
\alpha_n(P)=F_n'\cap P,\qquad
\|\theta\circ\alpha_n-\theta\circ R\|\longrightarrow0
\quad(n\to\infty,\ \theta\in P_*).
$$
\end{lemma}

\begin{proof}
We use the same matrix construction as in the proof of
Theorem~\ref{Thm inner UCP eq to Dixmier}. Let $d=r+1$, and fix a
projection $e\in M$ with $e\sim1-e\sim1$. Take matrix units
$(e_{ij})_{1\leq i,j\leq d}$ in $\mathrm M_d(\C)\otimes1$.
Take an isometry $v_e\in M$ with $v_ev_e^*=e$ and an isomorphism
$$
\Theta_e:M\xrightarrow{\sim}\mathrm M_d(\C)\bar\otimes M,
\qquad \Theta_e(e)=e_{11},
$$
which extends to an isomorphism
$P\xrightarrow{\sim}\mathrm M_d(\C)\bar\otimes P$, still denoted by
$\Theta_e$, such that
$$
\Theta_e^{-1}\begin{pmatrix}
x&0_{1\times r}\\
0_{r\times1}&0_{r\times r}
\end{pmatrix}=v_exv_e^*
\qquad(x\in P).
$$
In $\mathrm M_d(\C)\bar\otimes M$, let
$$
Z=\begin{pmatrix}
0&a_1&\cdots&a_r\\
0&0&\cdots&0\\
\vdots&\vdots&&\vdots\\
0&0&\cdots&0
\end{pmatrix}.
$$
Since $\sum_{i=1}^ra_ia_i^*=1$ and the first column of $Z$ is $0$,
$$ZZ^*=e_{11},\qquad 1-Z^*Z\geq e_{11}\sim1,\qquad 1-e_{11}\sim1.$$
Take a partial isometry $W\in\mathrm M_d(\C)\bar\otimes M$ with
$$W^*W=1-Z^*Z,\qquad WW^*=1-e_{11}.$$
Then $U=Z+W$ is unitary and its first row is $(0,a_1,\ldots,a_r)$.
For $x\in P$, by matrix multiplication, we have
$$
U\begin{pmatrix}
x&0&\cdots&0\\
0&x&\cdots&0\\
\vdots&\vdots&\ddots&\vdots\\
0&0&\cdots&x
\end{pmatrix}U^*
=\begin{pmatrix}R(x)&\ast\\\ast&\ast\end{pmatrix}.
$$
Define
$$
\alpha_e(x)=\Theta_e^{-1}\bigl(U(1_d\otimes x)U^*\bigr),\qquad
F_e=\Theta_e^{-1}\bigl(U(\mathrm M_d(\C)\otimes1)U^*\bigr).
$$
Then $\alpha_e$ is a normal unital injective endomorphism,
$F_e\subset M$ is a unital full matrix algebra, and
$$\alpha_e(P)=F_e'\cap P.$$
Since $\Theta_e(e)=e_{11}$, we have
\begin{equation}\label{eq:kadison-endomorphism-compression}
e\alpha_e(x)e
=\Theta_e^{-1}\begin{pmatrix}R(x)&0\\0&0\end{pmatrix}
=v_eR(x)v_e^*
\qquad(x\in P).
\end{equation}

Finally, take projections $e_n\nearrow1$ in $M$ with
$$e_n-e_{n-1}\sim1-e_n\sim1\qquad(n\geq1).$$
Take partial isometries $v_n\in M$ with
$$v_n^*v_n=1-e_{n-1},\qquad v_nv_n^*=e_n-e_{n-1},$$
and use $v_{e_n}=e_{n-1}+v_n$ in the construction above. Then
$$
v_{e_n}^*v_{e_n}=1,\qquad v_{e_n}v_{e_n}^*=e_n,\qquad
v_{e_n}e_{n-1}=v_{e_n}^*e_{n-1}=e_{n-1},
$$
so $v_{e_n}\to1$ $\ast$-strongly. Let $\alpha_n=\alpha_{e_n}$ and
$F_n=F_{e_n}$. For $\theta\in P_*$, by
(\ref{eq:kadison-endomorphism-compression}), we have
$$
\theta\circ\alpha_n-\theta\circ R
=(\theta-\theta(e_n\,\cdot\,e_n))\circ\alpha_n
 +(\theta(v_{e_n}\,\cdot\,v_{e_n}^*)-\theta)\circ R,
$$
and hence
$$
\|\theta\circ\alpha_n-\theta\circ R\|
\leq\|\theta-\theta(e_n\,\cdot\,e_n)\|
    +\|\theta(v_{e_n}\,\cdot\,v_{e_n}^*)-\theta\|
\longrightarrow0\qquad(n\to\infty).
$$
The convergence follows from $e_n\to1$ strongly and $v_{e_n}\to1$
$\ast$-strongly, first for vector functionals and then for every
$\theta\in P_*$ by norm approximation.
This finishes the proof.
\end{proof}

We now combine Corollary~\ref{cor:kadison-predual} with
Lemmas~\ref{lem:kadison-truncation} and~\ref{lem:kadison-endomorphism}.

\begin{proposition}\label{prop:kadison-matrix}
Let $M\subset P$ be as in Theorem~\ref{letterthm kadison}, and assume that
$M$ is properly infinite. Let $\theta_1,\ldots,\theta_s\in P_*$ satisfy
$\theta_j|_{\mathcal Z(M)}=0$, and let $\varepsilon>0$. Then there is a unital full
matrix algebra $F\subset M$ such that
$$
\|\theta_j\big|_{F'\cap P}\|<\varepsilon
\qquad(1\leq j\leq s).
$$
\end{proposition}

\begin{proof}
For $n\geq1$, let $C_n=(1/n)\sum_{\ell=0}^{n-1}Q^\ell$ as in
Corollary~\ref{cor:kadison-predual}. Each $C_n$ is a normal $M$-inner
ucp map.
By Corollary~\ref{cor:kadison-predual} and
Lemmas~\ref{lem:kadison-truncation} and~\ref{lem:kadison-endomorphism},
we can successively take $n\geq1$, an $M$-inner ucp map $R$ with
finitely many inner ucp coefficients, and a normal unital injective
endomorphism $\alpha:P\to P$ with $\alpha(P)=F'\cap P$ for a unital full
matrix algebra $F\subset M$, such that
$$
\|\theta_j\circ C_n\|<\frac{\varepsilon}{3},\quad
\|\theta_j\circ R-\theta_j\circ C_n\|<\frac{\varepsilon}{3},\quad
\|\theta_j\circ\alpha-\theta_j\circ R\|<\frac{\varepsilon}{3}
\quad(1\leq j\leq s).
$$
Since $\alpha$ is a $\ast$-isomorphism of $P$ onto $F'\cap P$, it maps the
unit ball of $P$ onto that of $F'\cap P$. Therefore
$$
\|\theta_j\big|_{F'\cap P}\|
=\|\theta_j\circ\alpha\|
\leq\|\theta_j\circ\alpha-\theta_j\circ R\|
     +\|\theta_j\circ R-\theta_j\circ C_n\|
     +\|\theta_j\circ C_n\|<\varepsilon
$$
for $1\leq j\leq s$, which proves the proposition.
\end{proof}

The next lemma computes the average of the maps $\Phi_D$ over the
diagonal subalgebras of a matrix algebra.

\begin{lemma}\label{lem:kadison-haar}
Let $F\subset P$ be a unital full matrix algebra with
$F\cong\mathrm M_d(\C)$, and let $D\subset F$ be a maximal abelian
subalgebra. Then
\begin{equation}\label{eq:kadison-haar}
\int_{\mathcal U(F)}\Phi_{uDu^*}\,\d u=\frac{\id+d\Psi_F}{d+1}.
\end{equation}
If $\rho$ is a normal faithful state on $P$ with $F\subset P_\rho$, then
\begin{equation}\label{eq:kadison-haar-L2}
\int_{\mathcal U(F)}\|\Phi_{uDu^*}(b)\|_{2,\rho}^2\,\d u
 =\frac{\|b\|_{2,\rho}^2}{d+1}
\end{equation}
for every $b\in P$ with $\Psi_F(b)=0$.
\end{lemma}

\begin{proof}
Throughout this section, $\operatorname{tr}_n$ denotes the normalized
trace on $\mathrm M_n(\C)$.
Under the identification $P=F\bar\otimes(F'\cap P)$, both sides of
(\ref{eq:kadison-haar}) act only on the first tensor factor. Hence we
only need to treat $P=F=\mathrm M_d(\C)$, where
$\Psi_F(x)=\operatorname{tr}_d(x)1$. The case $d=1$ is immediate, so assume that
$d\geq2$.
By \cite[Theorem~3.1.4]{AP17}, we may take matrix units $(e_{ij})$
such that $D=\bigoplus_{i=1}^d\C e_{ii}$. Hence
$$\Phi_D(x)=\sum_{i=1}^d e_{ii}xe_{ii}
=\operatorname{diag}(x_{11},\ldots,x_{dd}).$$

Let $\Psi$ denote the left-hand side of (\ref{eq:kadison-haar}). For
$v\in\mathcal U(F)$, by the invariance of Haar measure under $u\mapsto vu$,
we have
$$
\AD(v)\circ\Psi\circ\AD(v^*) =\int_{\mathcal U(F)} \AD(v)\circ \Phi_{uDu^*}\circ\AD(v^*)\,\d u =\int_{\mathcal U(F)}\Phi_{(vu)D(vu)^*}\,\d u=\Psi.
$$
Hence $\Psi(vxv^*)=v\Psi(x)v^*$ for $x\in F$ and $v\in\mathcal U(F)$.
Fix $i\ne j$, and write $\Psi(e_{ij})=\sum_{p,q}c_{pq}e_{pq}$.
For $w=\operatorname{diag}(z_1,\ldots,z_d)$ with $|z_\ell|=1$, we have
$$w\Psi(e_{ij})w^*=\Psi(we_{ij}w^*)
=z_i\overline{z_j}\Psi(e_{ij}),$$
so, by comparing the $(p,q)$ entries, we have
$$c_{pq}\bigl(z_p\overline{z_q}-z_i\overline{z_j}\bigr)=0
\qquad(|z_1|=\cdots=|z_d|=1).$$
Varying $z_1,\ldots,z_d$ independently shows that $c_{pq}=0$ unless
$(p,q)=(i,j)$. Hence $\Psi(e_{ij})=t_{ij}e_{ij}$.
For a permutation $\sigma$ of $\{1,\ldots,d\}$, let $u_\sigma$ be its
permutation matrix. Then
$$
\Psi(e_{\sigma(i)\sigma(j)})
=\Psi(u_\sigma e_{ij}u_\sigma^*)
=u_\sigma\Psi(e_{ij})u_\sigma^*
=t_{ij}e_{\sigma(i)\sigma(j)}.
$$
Hence $t_{\sigma(i)\sigma(j)}=t_{ij}$. Since permutations act
transitively on ordered pairs of distinct indices, there is $t\in\C$
such that
$$\Psi(e_{ij})=t e_{ij}\qquad(i\ne j).$$
Let
$$v=\frac{1}{\sqrt2}\begin{pmatrix}1&1\\1&-1\end{pmatrix}
\oplus1_{d-2}.$$
Since $v(e_{12}+e_{21})v^*=e_{11}-e_{22}$, we have
$$\Psi(e_{11}-e_{22})=t(e_{11}-e_{22}).$$
By conjugating by permutation matrices, we have the same identity for
$e_{ii}-e_{jj}$. Since $\Psi(1)=1$, it follows that
$$\Psi(x)=\operatorname{tr}_d(x)1
+t\bigl(x-\operatorname{tr}_d(x)1\bigr)
\qquad(x\in\mathrm M_d(\C)).$$
Each $\Phi_{uDu^*}$ is an idempotent of rank $d$. Taking traces as linear
operators on the $d^2$-dimensional space $\mathrm M_d(\C)$, we have
$$1+t(d^2-1)=d,\qquad t=\frac{1}{d+1}.$$
Hence
$$\Psi(x)=\frac{x+d\operatorname{tr}_d(x)1}{d+1},$$
which proves (\ref{eq:kadison-haar}).

Assume now that $F\subset P_\rho$. Then each $\Phi_{uDu^*}$ is the
$\rho$-preserving conditional expectation onto $(uDu^*)'\cap P$, and
hence acts as an orthogonal projection on $L^2(P,\rho)$. For $b\in P$
with $\Psi_F(b)=0$, by (\ref{eq:kadison-haar}) we have
$$
\int_{\mathcal U(F)}\|\Phi_{uDu^*}(b)\|_{2,\rho}^2\,\d u =\int_{\mathcal U(F)} \langle \Phi_{uDu^*}(b),b\rangle_{2,\rho}\,\d u =\frac{\langle b+d\Psi_F(b),b\rangle_{2,\rho}}{d+1} =\frac{\|b\|_{2,\rho}^2}{d+1}.
$$
This proves (\ref{eq:kadison-haar-L2}).
\end{proof}

We next construct matrix algebras in the centralizer of a suitable state.

\begin{lemma}\label{lem:centralizer-matrix}
Let $N$ be a continuous von Neumann algebra with separable predual. Then
there is a normal faithful state $\chi$ on $N$ such that, for every
integer $k\geq1$, the centralizer $N_\chi$ contains a unital subalgebra
isomorphic to $\mathrm M_k(\C)$.
\end{lemma}

\begin{proof}
By \cite[Theorem~11.1]{HS90}, there is a normal faithful state $\chi$
on $N$ such that $N_\chi$ is of type $\mathrm{II}_1$. Fix $k\geq1$.
Since $N_\chi$ is of type $\mathrm{II}_1$, we can take mutually
orthogonal projections $p_1,\ldots,p_k\in N_\chi$ such that
$$\sum_{i=1}^kp_i=1,\qquad \tau_{N_\chi}(p_i)=\frac{1}{k}1,$$
where $\tau_{N_\chi}$ is its normalized center-valued trace. By
\cite[Proposition~9.1.8]{AP17}, the $p_i$ are equivalent. Take
partial isometries $v_i\in N_\chi$ with $v_i^*v_i=p_1$ and
$v_iv_i^*=p_i$. Then $e_{ij}=v_iv_j^*$ form matrix units, and
$$K=\operatorname{span}\{e_{ij}\mid 1\leq i,j\leq k\}
\cong\mathrm M_k(\C),\qquad \sum_{i=1}^ke_{ii}=1.$$
\end{proof}

We can now replace the matrix algebra in
Proposition~\ref{prop:kadison-matrix} by a finite-dimensional abelian
subalgebra, at the cost of an arbitrarily small error.

\begin{proposition}\label{prop:kadison-abelian}
Let $M\subset P$ be a W$^*$-inclusion with a normal faithful conditional
expectation $E:P\to M$. Assume that $M$ is a continuous von Neumann algebra
with separable predual.
Let $F\subset M$ be a unital full matrix algebra. For every finite
family $\theta_1,\ldots,\theta_s\in P_*$ and every $\varepsilon>0$,
there is a finite-dimensional unital abelian subalgebra $D\subset M$ with
$$
\|\theta_j\circ \Phi_D\|
 <\|\theta_j\big|_{F'\cap P}\|+\varepsilon
\qquad(1\leq j\leq s).
$$
\end{proposition}

\begin{proof}
Let $F\cong\mathrm M_r(\C)$ and $N=F'\cap M$. Then
$M=F\bar\otimes N$, and $N$ is a continuous von Neumann algebra.
By Lemma~\ref{lem:centralizer-matrix}, there is a normal faithful state
$\chi$ on $N$ such that, for every $k\geq1$, the centralizer $N_\chi$
contains a unital subalgebra isomorphic to $\mathrm M_k(\C)$. Let
$$\psi=\operatorname{tr}_r\otimes\chi\in M_*,\qquad\rho=\psi\circ E\in P_*.$$

By (\ref{eq:faithful-density}), we can take $a_1,\ldots,a_s\in P$ and
$k\geq1$ such that
$$
\|\theta_j-\rho(a_j\,\cdot\,)\|<\frac{\varepsilon}{4},\qquad
\left(\frac{4\sum_{j=1}^s\|a_j\|^2}{rk+1}\right)^{1/2}
<\frac{\varepsilon}{2}.
$$
Let $K\subset N_\chi$ be a unital subalgebra with
$K\cong\mathrm M_k(\C)$, and let $F_1=F\vee K$. Then
$$F_1\cong\mathrm M_{rk}(\C),\qquad
F_1\subset M_\psi\subset P_\rho.$$

Let $c_j=a_j-\Psi_F(a_j)$ for $1\leq j\leq s$.
Since $\mathcal U(F)\subset\mathcal U(F_1)$, by the
invariance of Haar measure we have $\Psi_{F_1}\Psi_F=\Psi_{F_1}$, and hence $\Psi_{F_1}(c_j^*)=0$.
Fix a maximal abelian subalgebra $A_1\subset F_1$. Since $\rho(1)=1$
and $\|\Psi_F\|=1$, we have
$$\|c_j^*\|_{2,\rho}\leq\|c_j\|
\leq\|a_j\|+\|\Psi_F(a_j)\|\leq2\|a_j\|.$$
Using $F_1\cong\mathrm M_{rk}(\C)$, $F_1\subset P_\rho$ and
$\Psi_{F_1}(c_j^*)=0$, by (\ref{eq:kadison-haar-L2}) we have
$$
\int_{\mathcal U(F_1)} \sum_{j=1}^s\|\Phi_{uA_1u^*}(c_j^*)\|_{2,\rho}^2\,\d u =\sum_{j=1}^s\int_{\mathcal U(F_1)} \|\Phi_{uA_1u^*}(c_j^*)\|_{2,\rho}^2\,\d u =\frac{\sum_{j=1}^s\|c_j^*\|_{2,\rho}^2}{rk+1} \leq\frac{4\sum_{j=1}^s\|a_j\|^2}{rk+1} <\frac{\varepsilon^2}{4}.
$$
Since $\d u$ has total mass $1$, there is $u\in\mathcal U(F_1)$
for which the sum is no greater than its average. Hence the
finite-dimensional unital abelian subalgebra $D=uA_1u^*\subset M$
satisfies
$$\sum_{j=1}^s\|\Phi_D(c_j^*)\|_{2,\rho}^2
\leq\frac{\sum_{j=1}^s\|c_j^*\|_{2,\rho}^2}{rk+1}
<\frac{\varepsilon^2}{4}.$$

Since $F,D\subset P_\rho$, the conditional expectations $\Psi_F$ and $\Phi_D$
preserve $\rho$, and by bimodularity we have
$$
\rho(c_j\,\cdot\,)=\rho(a_j\,\cdot\,)\circ(\id-\Psi_F),\qquad
\rho(c_j\,\cdot\,)\circ \Phi_D=\rho(\Phi_D(c_j)\,\cdot\,).
$$
Hence
\begin{equation}\label{eq:kadison-total-error}
\theta_j\circ \Phi_D =\theta_j\circ \Psi_F\circ \Phi_D+\rho(\Phi_D(c_j)\,\cdot\,)+(\theta_j-\rho(a_j\,\cdot\,))\circ(\id-\Psi_F)\circ \Phi_D.
\end{equation}
By (\ref{eq:kadison-total-error}), the triangle inequality, and the
Cauchy--Schwarz inequality,
$$
\|\theta_j\circ \Phi_D\| \leq\|\theta_j\circ \Psi_F\|+\|\Phi_D(c_j^*)\|_{2,\rho} +2\|\theta_j-\rho(a_j\,\cdot\,)\| <\|\theta_j\big|_{F'\cap P}\|+\varepsilon \qquad(1\leq j\leq s).
$$
\end{proof}

Combining Propositions~\ref{prop:kadison-matrix}
and~\ref{prop:kadison-abelian}, we have the continuous properly
infinite case.

\begin{corollary}\label{cor:kadison-pinch}
Let $M\subset P$ be as in Theorem~\ref{letterthm kadison}, and assume that
$M$ is a properly infinite continuous von Neumann algebra. For any $\theta_1,\ldots,\theta_s\in P_*$
with $\theta_j|_{\mathcal Z(M)}=0$ and any $\varepsilon>0$, there is a
finite-dimensional unital abelian subalgebra $D\subset M$ such that
$$\|\theta_j\circ \Phi_D\|<\varepsilon\qquad(1\leq j\leq s).$$
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:kadison-matrix}, there is a unital full matrix
algebra $F\subset M$ such that $\|\theta_j\big|_{F'\cap P}\|<\varepsilon/2$
for $1\leq j\leq s$. By Proposition~\ref{prop:kadison-abelian}, applied with
$\varepsilon/2$, we have a finite-dimensional unital abelian subalgebra
$D\subset M$ with
$$\|\theta_j\circ \Phi_D\|
<\|\theta_j\big|_{F'\cap P}\|+\frac{\varepsilon}{2}<\varepsilon
\qquad(1\leq j\leq s).$$
This proves the corollary.
\end{proof}

The following lemma collects the facts on corners used below.

\begin{lemma}\label{lem:corners}
Let $M\subset P$ be an inclusion of von Neumann algebras with a
normal faithful conditional expectation $E:P\to M$, and assume that
$M'\cap P\subset M$. Then $M'\cap P=\mathcal Z(M)$, and the following
hold.
\begin{itemize}
\item[(i)] For every nonzero projection $e\in M$, the restriction
$E|_{ePe}:ePe\to eMe$ is a normal faithful conditional expectation, and
\begin{equation}\label{eq:kadison-corner-relative-commutant}
(eMe)'\cap ePe=e(M'\cap P)=e\mathcal Z(M)=\mathcal Z(eMe).
\end{equation}
In particular, $(eMe)'\cap ePe\subset eMe$.
\item[(ii)] For every finite-dimensional unital abelian subalgebra
$D\subset M$,
$$(D'\cap M)'\cap P=D\vee\mathcal Z(M)\subset M.$$
\item[(iii)] Let $e_1,\ldots,e_m\in M$ be mutually orthogonal nonzero
projections with $\sum_ie_i=1$, and let $D_i\subset e_iMe_i$ be
finite-dimensional unital abelian subalgebras. Then
$D=\bigoplus_{i=1}^mD_i$ is a finite-dimensional unital abelian
subalgebra of $M$, and
$$\|\theta\circ \Phi_D\|\leq\sum_{i=1}^m
\|\theta|_{e_iPe_i}\circ \Phi_{D_i}\|\qquad(\theta\in P_*).$$
\end{itemize}
\end{lemma}

\begin{proof}
Since $\mathcal Z(M)\subset M'\cap P$, by the assumption
$M'\cap P\subset M$ we have $M'\cap P=\mathcal Z(M)$.

(i) Since $E$ is $M$-bimodular, $E(exe)=eE(x)e$ for $x\in P$. Hence
$E|_{ePe}$ is a normal faithful conditional expectation onto $eMe$.
By \cite[Propositions~4.2.1 and~4.2.2]{AP17} (see also \cite{Jo83}) and
$M'\cap P=\mathcal Z(M)$, we have
(\ref{eq:kadison-corner-relative-commutant}).

(ii) Let $e_1,\ldots,e_r$ be the minimal projections of $D$, and let
$N=D'\cap M$, so that
$$D=\bigoplus_{i=1}^r\C e_i,\qquad N=\bigoplus_{i=1}^r e_iMe_i.$$
If $x\in N'\cap P$, then $x$ commutes with every $e_i\in N$, and
by (\ref{eq:kadison-corner-relative-commutant}) we have
$$x=\sum_{i=1}^r e_i x e_i,\qquad
e_i x e_i\in(e_iMe_i)'\cap e_iPe_i=e_i\mathcal Z(M).$$
Hence $N'\cap P\subset\bigoplus_i e_i\mathcal Z(M)=D\vee\mathcal Z(M)$.
The reverse inclusion follows from $D\vee\mathcal Z(M)\subset\mathcal Z(N)$.

(iii) Since $\operatorname{At}(D)$ is the disjoint union of the sets
$\operatorname{At}(D_i)$, and $p\leq e_i$ for $p\in\operatorname{At}(D_i)$,
we have
$$\Phi_D(x)=\sum_{i=1}^m\Phi_{D_i}(e_ixe_i)\qquad(x\in P).$$
Since the maps $x\mapsto e_ixe_i$ are contractive, the estimate follows.
\end{proof}

For finite $M$, the proof of the following lemma is essentially
Popa's averaging and refinement argument \cite{Popa1981Kadison}.
We include it for completeness, using the tracial case of
Example~\ref{exists nrsg hyperstate} to express the unitary averaging
through an inner ucp map.

\begin{lemma}\label{lem:kadison-finite}
Let $M\subset P$ be as in Theorem~\ref{letterthm kadison}, and assume that $M$
is finite. Let $\theta_1,\ldots,\theta_s\in P_*$ vanish on $M$, and let
$\varepsilon>0$. Then there is a finite-dimensional unital abelian
subalgebra $D\subset M$ such that
$$\|\theta_j\circ \Phi_D\|<\varepsilon\qquad(1\leq j\leq s).$$
\end{lemma}

\begin{proof}
Let $\tau$ be a normal faithful tracial state on $M$, and let
$\rho=\tau\circ E$. Since $M_\tau=M$, we have $M\subset P_\rho$.

We first reduce the lemma to an $L^2$ estimate. By
(\ref{eq:faithful-density}), we can take $a_1,\ldots,a_s\in P$ such
that
$$\|\theta_j-\rho(a_j^*\,\cdot\,)\|<\frac{\varepsilon}{8}.$$
Let $b_j=a_j-E(a_j)$ and $\eta_j=\rho(b_j^*\,\cdot\,)$.
Since $\rho\circ E=\rho$ and $E$ is $M$-bimodular,
$$\rho(a_j^*E(x))=\rho(E(a_j)^*x)\qquad(x\in P).$$
Using $\theta_j\circ E=0$ and $\|\id-E\|\leq2$, we have
$$E(b_j)=0,\qquad
\theta_j-\eta_j=(\theta_j-\rho(a_j^*\,\cdot\,))\circ(\id-E),\qquad
\|\theta_j-\eta_j\|<\frac{\varepsilon}{4}.$$
Let $D\subset M$ be a finite-dimensional unital abelian subalgebra.
Since $D\subset M\subset P_\rho$, we have
$$\eta_j(\Phi_D(x))
=\sum_{p\in\operatorname{At}(D)}\rho(b_j^*pxp)
=\rho(\Phi_D(b_j)^*x)\qquad(x\in P).$$
By the Cauchy--Schwarz inequality, we have
$$\|\rho(\Phi_D(b_j)^*\,\cdot\,)\|
\leq\|\Phi_D(b_j)\|_{2,\rho}.$$
Hence, by the triangle inequality and $\|\Phi_D\|=1$,
$$\|\theta_j\circ \Phi_D\|
\leq\|\theta_j-\eta_j\|+\|\rho(\Phi_D(b_j)^*\,\cdot\,)\|
<\frac{\varepsilon}{4}+\|\Phi_D(b_j)\|_{2,\rho}.$$
Let $\mathcal D$ be the family of finite-dimensional unital abelian
subalgebras of $M$, and let
$$t=\inf_{D\in\mathcal D}\sum_{j=1}^s\|\Phi_D(b_j)\|_{2,\rho}^2.$$
We only need to prove that $t=0$, since then some $D\in\mathcal D$
satisfies $\|\Phi_D(b_j)\|_{2,\rho}<\varepsilon/2$ for $1\leq j\leq s$.

Fix $\delta>0$, and take $D\in\mathcal D$ such that
$$\sum_{j=1}^s\|\Phi_D(b_j)\|_{2,\rho}^2<t+\delta.$$
Let $c_j=\Phi_D(b_j)$ and $N=D'\cap M$. By
Lemma~\ref{lem:corners}(ii), $N'\cap P=D\vee\mathcal Z(M)\subset M$.
Moreover, by the $M$-bimodularity of $E$, we have
$$E(c_j)=\Phi_D(E(b_j))=0.$$

The map $\Phi_D\circ E:P\to N$ is a normal faithful conditional
expectation. Applying Example~\ref{exists nrsg hyperstate} to
$(N,\tau|_N)$ and then Proposition~\ref{double ergodicity}, we have
$$Q_N(x)=\sum_k\lambda_k^2u_kxu_k^*,\qquad
u_k\in\mathcal U(N),\qquad\sum_k\lambda_k^2=1,\qquad
\har(Q_N,P)=N'\cap P=D\vee\mathcal Z(M).$$
Let $C_n^N=(1/n)\sum_{\ell=0}^{n-1}Q_N^\ell$. Since $EQ_N=Q_NE$,
$$E(C_n^N(c_j))=0,\qquad
\|C_n^N(c_j)\|\leq\|c_j\|,\qquad
\|Q_N(C_n^N(c_j))-C_n^N(c_j)\|
\leq\frac{2\|c_j\|}{n}.$$
Every ultraweak cluster point of $(C_n^N(c_j))_n$ belongs to
$(D\vee\mathcal Z(M))\cap\ker E=\{0\}$, so $C_n^N(c_j)\to0$ ultraweakly. In particular,
$$\sum_{j=1}^s\operatorname{Re}\rho(c_j^*C_n^N(c_j))
\longrightarrow0\qquad(n\to\infty).$$
Each $C_n^N$ is a countable convex combination of conjugations by unitary words
in the $u_k$. Hence there is $u\in\mathcal U(N)$ such that
$$\sum_{j=1}^s\operatorname{Re}\rho(c_j^*uc_ju^*)<\delta.$$
Approximating $u$ in norm by a finite-spectrum unitary
$v\in W^*(u)\subset N$, we may also arrange
$$\sum_{j=1}^s\operatorname{Re}\rho(c_j^*vc_jv^*)<\delta.$$
Let $B=D\vee W^*(v)$. Since $D$ is finite-dimensional and
$v\in D'\cap M$ has finite spectrum, $B$ is a finite-dimensional
unital abelian subalgebra of $M$ containing $D$, so $B\in\mathcal D$.
Since $M\subset P_\rho$, the map
$\Phi_B$ is a contraction on $L^2(P,\rho)$ and
$\|vc_jv^*\|_{2,\rho}=\|c_j\|_{2,\rho}$. Using
$\Phi_B\Phi_D=\Phi_B$ and $\Phi_B\circ\AD(v)=\Phi_B$, we have
$$
t\leq\sum_j\|\Phi_B(b_j)\|_{2,\rho}^2 =\sum_j\left\|\Phi_B\left(\frac{c_j+vc_jv^*}{2}\right)\right\|_{2,\rho}^2 \leq\frac{1}{2}\sum_j\|c_j\|_{2,\rho}^2 +\frac{1}{2}\sum_j\operatorname{Re}\rho(c_j^*vc_jv^*) <\frac{t}{2}+\delta.
$$
Letting $\delta\to0$, we have $t=0$, which proves the lemma.
\end{proof}

We now combine the three cases.

\begin{proposition}\label{prop:kadison-local}
Let $M\subset P$ be as in Theorem~\ref{letterthm kadison}. Let
$\theta_1,\ldots,\theta_s\in P_*$ vanish on $M$, and let
$\varepsilon>0$. Then there is a finite-dimensional unital abelian
subalgebra $D\subset M$ such that
$$\|\theta_j\circ \Phi_D\|<\varepsilon\qquad(1\leq j\leq s).$$
\end{proposition}

\begin{proof}
Take mutually orthogonal central projections
$z_1,z_2,z_3\in\mathcal Z(M)$ with $z_1+z_2+z_3=1$ such that
$$M=M_{\mathrm{fin}}\oplus M_{\mathrm I_\infty}\oplus M_{\mathrm c,\infty},$$
where $M_{\mathrm{fin}}=z_1M$ is finite, $M_{\mathrm I_\infty}=z_2M$
is of type $\mathrm I_\infty$, and $M_{\mathrm c,\infty}=z_3M$ is
continuous and properly infinite. By Lemma~\ref{lem:corners}(i), each
inclusion $z_iM\subset z_iPz_i$ with $z_i\ne0$ again satisfies the
hypotheses of Theorem~\ref{letterthm kadison}, and the restrictions
$\theta_j|_{z_iPz_i}$ vanish on $z_iM$. By Lemma~\ref{lem:corners}(iii),
we only need to find, for each $i$ with $z_i\ne0$, a finite-dimensional
unital abelian subalgebra $D_i\subset z_iM$ such that
$$\|\theta_j|_{z_iPz_i}\circ \Phi_{D_i}\|<\frac{\varepsilon}{3}
\qquad(1\leq j\leq s).$$
We may therefore assume that $M$ is finite, of type $\mathrm I_\infty$,
or continuous and properly infinite.

If $M$ is finite, the assertion is Lemma~\ref{lem:kadison-finite}. If
$M$ is continuous and properly infinite, it follows from
Corollary~\ref{cor:kadison-pinch}, since each $\theta_j$ vanishes on
$\mathcal Z(M)\subset M$.

Finally, assume that $M$ is of type $\mathrm I_\infty$. Write
$M=B(H)\bar\otimes\mathcal Z(M)$ for some separable Hilbert space $H$,
identify $B(H)$ with $B(H)\bar\otimes\C1$, and let
$P_0=\mathcal Z(M)'\cap P$. Then
$$B(H)'\cap P_0=(B(H)\vee\mathcal Z(M))'\cap P
=M'\cap P=\mathcal Z(M).$$
Since $B(H)$ is a type $\mathrm I$ factor,
$$P_0=B(H)\bar\otimes(B(H)'\cap P_0)
=B(H)\bar\otimes\mathcal Z(M)=M.$$
Let $A\subset M$ be a maximal abelian subalgebra. Since
$\mathcal Z(M)\subset A$,
$$A'\cap P\subset\mathcal Z(M)'\cap P=M,\qquad A'\cap P=A.$$
Take increasing finite-dimensional unital abelian subalgebras
$A_n\subset A$ with $(\bigcup_nA_n)''=A$. Then
$\bigcap_n(A_n'\cap P)=A$. By (\ref{eq:pinching-norm}), ultraweak
compactness of the unit ball of $P$, and normality of $\theta_j$,
$$\|\theta_j\circ \Phi_{A_n}\|
=\|\theta_j|_{A_n'\cap P}\|
\longrightarrow\|\theta_j|_A\|=0\qquad(n\to\infty).$$
We can therefore take $D=A_n$ for $n$ sufficiently large.
\end{proof}

The cornerwise refinement below is essentially the same as in
\cite[Lemma~1.3]{Ma26}, following Popa's construction
\cite{Popa1981Kadison}. We use
Proposition~\ref{prop:kadison-local} as the approximation estimate in
the corners and include the refinement argument for completeness.

\begin{lemma}\label{lem:kadison-refinement}
Let $M\subset P$ be as in Theorem~\ref{letterthm kadison}. Let $D_0\subset M$
be a finite-dimensional unital abelian subalgebra, let
$\theta_1,\ldots,\theta_s\in P_*$ vanish on $M$, and let
$\varepsilon>0$. Then there is a finite-dimensional unital abelian
subalgebra $D_1\subset M$ such that
$$
D_0\subset D_1,\qquad
\|\theta_j\circ \Phi_{D_1}\|<\varepsilon\quad(1\leq j\leq s).
$$
\end{lemma}

\begin{proof}
Let $e_1,\ldots,e_m$ be the minimal projections of $D_0$. By
Lemma~\ref{lem:corners}(i), each inclusion $e_iMe_i\subset e_iPe_i$
satisfies the hypotheses of Theorem~\ref{letterthm kadison}, and the
restrictions $\theta_j|_{e_iPe_i}$ vanish on $e_iMe_i$. By
Proposition~\ref{prop:kadison-local}, there are finite-dimensional unital
abelian subalgebras $D_{1,i}\subset e_iMe_i$ such that
$$\|\theta_j|_{e_iPe_i}\circ \Phi_{D_{1,i}}\|
<\frac{\varepsilon}{m}\qquad(1\leq j\leq s).$$
Let $D_1=\bigoplus_{i=1}^m D_{1,i}$. Then $D_0\subset D_1\subset M$, and
by Lemma~\ref{lem:corners}(iii) we have
$$\|\theta_j\circ \Phi_{D_1}\|
\leq\sum_{i=1}^m\|\theta_j|_{e_iPe_i}\circ \Phi_{D_{1,i}}\|
<\varepsilon\qquad(1\leq j\leq s).$$
\end{proof}

The final construction follows Popa \cite{Popa1981Kadison}.
The increasing sequence of abelian subalgebras and the predual
argument are essentially the same as in
\cite[Proposition~10.5]{Ma25} and \cite[Theorem~1.4]{Ma26}.
We include the argument for completeness.

\begin{proof}[Proof of Theorem~\ref{letterthm kadison}]
Let $M_\perp=\{\theta\in P_*\mid \theta\big|_M=0\}$. Since $P_*$ is
separable, take a norm-dense sequence $(\theta_j)_{j\geq1}$ in $M_\perp$.
Starting with $D_0=\C1$ and applying Lemma~\ref{lem:kadison-refinement}
to $\theta_1,\ldots,\theta_n$ with $\varepsilon=2^{-n}$ at the $n$th step,
we have
finite-dimensional unital abelian subalgebras $D_n\subset M$ such that
$$
D_{n-1}\subset D_n,\qquad
\|\theta_j\circ \Phi_{D_n}\|<2^{-n}\qquad(1\leq j\leq n).
$$
Let $A_0=(\bigcup_nD_n)''$, and let $x\in A_0'\cap P$. Then
$\Phi_{D_n}(x)=x$ for every $n$, and hence
$$|\theta_j(x)|
\leq\|\theta_j\circ \Phi_{D_n}\|\,\|x\|
\leq2^{-n}\|x\|\qquad(n\geq j).$$
Letting $n\to\infty$, we have $\theta_j(x)=0$ for every $j$. By density,
$\theta(x)=0$ for every $\theta\in M_\perp$. Since $M$ is ultraweakly
closed, by the Hahn--Banach theorem we have $x\in M$. Hence
$A_0'\cap P\subset M$. Let $A$ be a maximal abelian subalgebra of $M$
containing $A_0$. Then
$$A'\cap P\subset A_0'\cap P\subset M,$$
and hence $A'\cap P=A'\cap M=A$, which finishes the proof.
\end{proof}

\clearpage
\appendix
\section{\texorpdfstring{Weak Dixmier properties for actions of $\R$ and $\R^2$}{Weak Dixmier properties for actions of R and R2}}
\label{app:general-actions}

We extend the averaging argument to crossed products by actions of
$\R^2$ on semifinite von Neumann algebras. We then deduce the weak
Dixmier property for crossed products by equivariant actions of $\R$
on inclusions with expectation and properly infinite source algebras.

\begin{theorem}\label{app:letterthm semifinite R2}
Let $M\subset N$ be an inclusion of von Neumann algebras.
Assume that $M$ has separable predual, that $\tau$ is a normal faithful
semifinite trace on $M$, and that $E:N\to M$ is a normal faithful
conditional expectation. Let $\alpha:\R^2\curvearrowright N$ be an
ultraweakly continuous action such that
$$\alpha_t(M)=M,\qquad
\tau\circ\alpha_t|_M=e^{\ell(t)}\tau\qquad(t\in\R^2),$$
with $\ell:\R^2\to\R$ linear.
Then $M\subset N\rtimes_\alpha\R^2$ has the weak Dixmier property.
\end{theorem}

In particular, the trace condition holds with $\ell=0$ for every
action on a $\mathrm{II}_1$ factor.
The following theorem follows by passing to compatible continuous cores
and applying Takesaki duality.

\begin{theorem}\label{app:letterthm general R action}
Let $\mathcal M\subset\mathcal N$ be an inclusion of von Neumann algebras.
Assume that $\mathcal M$ is properly infinite with separable predual and that
$E:\mathcal N\to\mathcal M$ is a normal faithful conditional expectation.
Let $\alpha:\R\curvearrowright\mathcal N$ be an ultraweakly continuous action
such that
\begin{equation}\label{app:eq:general-R-equivariance}
\alpha_t(\mathcal M)=\mathcal M,\qquad
E\circ\alpha_t=\alpha_t|_{\mathcal M}\circ E\qquad(t\in\R).
\end{equation}
Then $\mathcal M\subset\mathcal N\rtimes_\alpha\R$ has the weak Dixmier property.
\end{theorem}

No $\alpha$-invariant state is assumed, and $\mathcal N$ need not have
separable predual.

\subsection{A commutative model.}

The estimates use a noncommutative analogue of the classical cutoff
argument for recurrence of symmetric Markov operators; see
\cite[Section~1.6, Theorem~1.6.3]{FOT11}.
To explain the partial-sum argument and the logarithmic cutoffs,
we give a two-dimensional commutative model. Integration against Lebesgue
measure plays the role of the semifinite trace in
Lemma~\ref{app:lem:general-R-partial}, and the symmetric measure $\nu$
corresponds to the symmetric unitary coefficients of $Q$.

\begin{proposition}\label{app:prop:commutative-recurrence-model}
Let $\nu\in\prob(\R^2)$ be symmetric, and assume that
$m_2=\int_{\R^2}|s|^2\,\d\nu(s)<\infty$. Define the Markov operator $Q$ on
$L^\infty(\R^2,\d t)$ by
$$Q(b)(t)=\int_{\R^2}b(t+s)\,\d\nu(s)\qquad(b\in L^\infty(\R^2,\d t)).$$
Let $x\in L^\infty(\R^2,\d t)_+$ with $\int_{\R^2}x(t)\,\d t<\infty$.
If there exists $0\leq C<\infty$ such that
\begin{equation}\label{app:eq:commutative-bounded-sums}
\sum_{k=0}^{n-1}Q^k(x)\leq C1\qquad(n\geq1),
\end{equation}
then $x=0$.
\end{proposition}

\begin{proof}
We first prove that $Q$ preserves the integral and is a self-adjoint
contraction on $L^2$ (cf. the discussion before
Lemma~\ref{app:lem:general-R-partial}).
Tonelli's theorem and translation invariance give
$\int_{\R^2}Q(b)\,\d t=\int_{\R^2}b\,\d t$ for $b\in L^1_+$.
By Kadison's inequality, $Q$ is contractive on $L^2$, and by symmetry of $\nu$
it is self-adjoint. Hence $1-Q\geq0$.

We may assume that $\int_{\R^2}x\,\d t>0$. Take
$f\in C_c^\infty(\R)$ with $0\leq f\leq1$, equal to $1$ near $0$,
and nonincreasing on $[0,\infty)$. For $R>1$, define
$$F_R(t)=f\left(\frac{\log(1+|t|^2)}{\log R}\right)\qquad(t\in\R^2).$$
Then $F_R\in C_c^\infty(\R^2)$, $0\leq F_R\leq1$, and
$F_R\nearrow1$ pointwise $(R\to\infty)$.

We next prove the partial-sum estimate (cf. Lemma~\ref{app:lem:general-R-partial})
\begin{equation}\label{app:eq:commutative-pairing-bound}
\int_{\R^2}x\,\d t\leq\liminf_{R\to\infty}C\|(1-Q)^{1/2}F_R\|_2^2.
\end{equation}
Let $a_n=\sum_{k=0}^{n-1}Q^k(x)$. Then $0\leq a_n\leq C1$,
$\int_{\R^2}a_n\,\d t=n\int_{\R^2}x\,\d t$, and
$a_n\in L^1\cap L^\infty\subset L^2$. Since $(1-Q)a_n=x-Q^n(x)$,
$$\|(1-Q)^{1/2}a_n\|_2^2=\int_{\R^2}a_n\bigl(x-Q^n(x)\bigr)\,\d t\leq C\int_{\R^2}x\,\d t.$$
For fixed $R$, by the Cauchy--Schwarz inequality we have
\begin{equation}\label{app:eq:commutative-partial-cutoff}
\left|\int_{\R^2}F_R\bigl(x-Q^n(x)\bigr)\,\d t\right|^2\leq C\left(\int_{\R^2}x\,\d t\right)\|(1-Q)^{1/2}F_R\|_2^2.
\end{equation}
By (\ref{app:eq:commutative-bounded-sums}) and monotone convergence,
$$\sum_{n=0}^\infty\int_{\R^2}F_RQ^n(x)\,\d t\leq C\int_{\R^2}F_R\,\d t<\infty.$$
Hence $\int_{\R^2}F_RQ^n(x)\,\d t\to0$ $(n\to\infty)$, so
by (\ref{app:eq:commutative-partial-cutoff}) we have
$$\left(\int_{\R^2}F_Rx\,\d t\right)^2\leq C\left(\int_{\R^2}x\,\d t\right)\|(1-Q)^{1/2}F_R\|_2^2.$$
Dominated convergence as $R\to\infty$ and division by
$\int_{\R^2}x\,\d t>0$ give (\ref{app:eq:commutative-pairing-bound}).

We now prove the cutoff estimate (cf. Lemma~\ref{app:lem:general-R-cutoffs}).
Expanding the squared difference, we have
\begin{equation}\label{app:eq:commutative-difference}
\|(1-Q)^{1/2}b\|_2^2=\frac12\int_{\R^2}\|b(\,\cdot\,+s)-b\|_2^2\,\d\nu(s)\qquad(b\in L^2).
\end{equation}
Polar coordinates give
\begin{equation}\label{app:eq:commutative-gradient}
\|\nabla F_R\|_2^2=\frac{4\pi}{\log R}\int_0^\infty(1-R^{-u})|f'(u)|^2\,\d u
\leq\frac{4\pi}{\log R}\int_0^\infty|f'(u)|^2\,\d u.
\end{equation}
By the translation estimate for $W^{1,2}(\R^2)$, we have
\begin{equation}\label{app:eq:commutative-translation}
\|F_R(\,\cdot\,+s)-F_R\|_2\leq|s|\|\nabla F_R\|_2\qquad(s\in\R^2).
\end{equation}
By (\ref{app:eq:commutative-difference})--(\ref{app:eq:commutative-translation}),
\begin{equation}\label{app:eq:commutative-cutoff-bound}
\|(1-Q)^{1/2}F_R\|_2^2\leq\frac{2\pi m_2}{\log R}\int_0^\infty|f'(u)|^2\,\d u
\longrightarrow0\qquad(R\to\infty).
\end{equation}
Combining this with (\ref{app:eq:commutative-pairing-bound}), we have
$\int_{\R^2}x\,\d t=0$, and hence $x=0$.
\end{proof}

\begin{remark}\label{app:rem:commutative-dimension-three}
We do not extend Theorem~\ref{app:letterthm semifinite R2} to actions of
$\R^3$ here because the present cutoff and partial-sum method no longer
applies in general.
The cutoff argument used in Theorem~\ref{app:letterthm semifinite R2} does not
extend to $\R^3$ in this form. In fact, the conclusion of
Proposition~\ref{app:prop:commutative-recurrence-model} fails in dimension $3$.
Let $\nu$ be the standard Gaussian probability measure on $\R^3$,
so that $\nu$ is symmetric and $\int|s|^2\,\d\nu(s)=3$.
Let $Q$ be its convolution operator, and let $x=\mathds{1}_B$, where
$B\subset\R^3$ is the unit ball. For every $n\geq1$,
$$Q^n(x)(t)=\int_B\frac{e^{-|s-t|^2/(2n)}}{(2\pi n)^{3/2}}\,\d s\leq\frac{|B|}{(2\pi n)^{3/2}}\qquad(t\in\R^3),$$
with $|B|$ denoting Lebesgue measure. Hence,
$$\sum_{n=0}^\infty Q^n(x)\leq C1\qquad\text{with }C=1+\frac{|B|}{(2\pi)^{3/2}}\sum_{n=1}^\infty n^{-3/2}<\infty,$$
although $x\ne0$ and $\int_{\R^3}x\,\d t<\infty$.
\end{remark}

\subsection{Proof of Theorem~\ref{app:letterthm semifinite R2}.}
\label{app:sec:general-R-semifinite}

Recall the assumptions of Theorem~\ref{app:letterthm semifinite R2}.
We fix an inclusion $M\subset N$ of von Neumann algebras with $M$
having separable predual, a normal faithful semifinite trace $\tau$
on $M$, a normal faithful conditional expectation $E:N\to M$, and
an ultraweakly continuous action $\alpha:\R^2\curvearrowright N$ such that
$$\alpha_t(M)=M,\qquad
\tau\circ\alpha_t|_M=e^{\ell(t)}\tau\qquad(t\in\R^2),$$
with $\ell:\R^2\to\R$ linear.
Let $\CA=N\rtimes_\alpha\R^2$, let $\rho=\tau\circ E$, and let
$\varphi_\CA$ be the dual weight of $\rho$ on $\CA$.
Since $E$ is $M$-bimodular and $\tau$ is tracial, $M\subset N_\rho$.
The modular group of $\varphi_\CA$ restricts to that of $\rho$ on $N$, so
$M\subset\CA_{\varphi_\CA}$; see \cite{GeneralRHaagerup1978II}.
We write $\|\cdot\|_2$ for the norm of $L^2(M,\tau)$.

We first construct the coefficients of the unitary averaging map $Q$.

\begin{lemma}\label{app:lem:general-R-generators}
There are unitaries $u_n\in M$ $(n\geq1)$ which generate $M$ and satisfy
$u_n-1\in L^2(M,\tau)$. For these unitaries, there exist constants
$0\leq D_n<\infty$ such that
\begin{equation}\label{app:eq:general-R-scaled-orbits}
\max\{\|\alpha_t(u_n)-u_n\|_2^2,
\|\alpha_t(u_n^*)-u_n^*\|_2^2\}
\leq D_n^2|t|^2(1+e^{\ell(t)})\qquad(t\in\R^2).
\end{equation}
\end{lemma}
\begin{proof}
Since $\tau\circ\alpha_t|_M=e^{\ell(t)}\tau$, for
$b\in M\cap L^2(M,\tau)$ and $t\in\R^2$ we have
\begin{equation}\label{app:eq:general-R-L2-scaling}
\|\alpha_t(b)\|_2=e^{\ell(t)/2}\|b\|_2.
\end{equation}
The action on $L^2(M,\tau)$ is strongly continuous: for bounded $b$ with
finite-trace support, the identity
$$\|\alpha_t(b)-b\|_2^2
=(e^{\ell(t)}+1)\|b\|_2^2-2\operatorname{Re}\tau(b^*\alpha_t(b))$$
proves continuity, and the general case follows by density.

Take finite-trace projections $p_k\in M$ increasing strongly to $1$.
Let $(a_j)_{j\geq1}$ be a strong$^*$-dense sequence in the self-adjoint
unit ball of $M$. Take $\kappa_n\in C_c^\infty(\R^2)_+$ such that
$$\int_{\R^2}\kappa_n(t)\,\d t=1,\qquad
\operatorname{supp}\kappa_n\subset\{t\in\R^2\mid |t|<1/n\},$$
and define
$$b_{j,k,n}=\int_{\R^2}\kappa_n(t)\alpha_t(p_ka_jp_k)\,\d t
\qquad(j,k,n\geq1).$$
Since $\|p_ka_jp_k\|_2^2\leq\tau(p_k)<\infty$, each $b_{j,k,n}$ is
a self-adjoint contraction in $M\cap L^2(M,\tau)$.

For $\kappa\in C_c^\infty(\R^2)$ and $b\in M\cap L^2(M,\tau)$, the convolution
$b_\kappa=\int_{\R^2}\kappa(t)\alpha_t(b)\,\d t$ satisfies
$$\partial_jb_\kappa=-\int_{\R^2}(\partial_j\kappa)(t)\alpha_t(b)\,\d t
\qquad(j=1,2),$$
where $\partial_j$ denotes the derivative of $t\mapsto\alpha_t(b_\kappa)$
at $t=0$ in the $j$th coordinate. All these derivatives belong to
$L^2(M,\tau)$, since $\|\alpha_t(b)\|_2=e^{\ell(t)/2}\|b\|_2$ and $\kappa$
has compact support. Moreover,
$$b_{j,k,n}\xrightarrow[n\to\infty]{\mathrm{strong}^*}p_ka_jp_k,
\qquad p_ka_jp_k\xrightarrow[k\to\infty]{\mathrm{strong}^*}a_j.$$
Hence the family $(b_{j,k,n})_{j,k,n\geq1}$ generates $M$.
Enumerating this family, we have self-adjoint contractions
$b_n\in M\cap L^2(M,\tau)$ which generate $M$ and are smooth in
$L^2(M,\tau)$ in the sense that the orbit maps
$t\mapsto\alpha_t(b_n)$ are infinitely differentiable in the
$L^2(M,\tau)$ norm.

Let $u_n=e^{ib_n}$ and
$D_n=\bigl(\sum_{j=1}^2\|\partial_jb_n\|_2^2\bigr)^{1/2}$.
The unitaries $u_n$ generate $M$. By the exponential difference formula, we have
$\|e^{ix}-e^{iy}\|_2\leq\|x-y\|_2$ for self-adjoint $x,y\in M$ with
$x-y\in L^2(M,\tau)$. Taking $(x,y)=(b_n,0)$, we have
$\|u_n-1\|_2\leq\|b_n\|_2<\infty$, so $u_n-1\in L^2(M,\tau)$.
Fix $t=(t_1,t_2)\in\R^2$. By integration along $s\mapsto st$ in
$L^2(M,\tau)$, we have
$$\alpha_t(b_n)-b_n=\int_0^1\alpha_{st}
\left(\sum_{j=1}^2t_j\partial_jb_n\right)\,\d s.$$
By (\ref{app:eq:general-R-L2-scaling}), the Cauchy--Schwarz inequality, and
the definition of $D_n$, we have
$$
\begin{aligned}
\|\alpha_t(b_n)-b_n\|_2
&\leq\int_0^1e^{s\ell(t)/2}
\left\|\sum_{j=1}^2t_j\partial_jb_n\right\|_2\,\d s\\
&\leq|t|D_n\int_0^1e^{s\ell(t)/2}\,\d s
\leq|t|D_n\max\{1,e^{\ell(t)/2}\}.
\end{aligned}
$$
Applying the exponential difference estimate with
$(x,y)=(\pm\alpha_t(b_n),\pm b_n)$
proves (\ref{app:eq:general-R-scaled-orbits}).
\end{proof}

Let $d_n=\|u_n-1\|_2$, and take
$$\lambda_n=\frac{2^{-n}}{Z(1+d_n^2+D_n^2)}
\qquad\text{with }Z=\sum_n\frac{2^{-n}}{1+d_n^2+D_n^2}.$$
Then $\sum_n\lambda_n=1$ and
$\sum_n\lambda_n(d_n^2+D_n^2)<\infty$.
Define the normal $M$-inner ucp map
\begin{equation}\label{app:eq:general-R-inner-map}
Q(a)=\frac12\sum_n\lambda_n(u_n a u_n^*+u_n^*a u_n)
\qquad(a\in\CA).
\end{equation}
Since $u_n\in M\subset\CA_{\varphi_\CA}$, the map $Q$ preserves
$\varphi_\CA$, and its implementation on $L^2(\CA,\varphi_\CA)$ is a
self-adjoint contraction.

We first outline the proof. Since $Q$ is a countable convex combination
of unitary conjugations by elements of $M$, Ces\`aro averaging reduces
the weak Dixmier property to the identity $\har(Q,\CA)=M'\cap\CA$.
Let $a\in\har(Q,\CA)$, and let $d=Q(aa^*)-aa^*$. By Kadison's inequality,
$d\geq0$, and the partial sums telescope:
$$\sum_{j=0}^{r-1}Q^j(d)=Q^r(aa^*)-aa^*
\leq C1\qquad\text{with }C=\|a\|^2.$$
We therefore only need to prove that every positive element with bounded
partial sums is $0$; then (\ref{eq:intro-commutator}) shows that $a$
commutes with every $u_n$. We first prove
Lemma~\ref{app:lem:general-R-band}, and then prove the partial-sum estimate in
Lemma~\ref{app:lem:general-R-partial}. The cutoffs constructed in
Lemma~\ref{app:lem:general-R-cutoffs} make this estimate tend to $0$.
Proposition~\ref{app:prop:general-R-fixed} then identifies $\har(Q,\CA)$.

Since $\varphi_\CA$ need not be a trace, we use the continuous core
$\mathcal C=c_{\varphi_\CA}(\CA)$, with canonical trace
$\tau_{\mathcal C}$. Let
$h=\d\widehat{\varphi_\CA}/\d\tau_{\mathcal C}$, where
$\widehat{\varphi_\CA}$ is the dual weight of $\varphi_\CA$.
Fix $p=\mathds{1}_{[1/2,1]}(h)$. The following identity relates the
trace pairing in $\mathcal C$ to the weight on $\CA$.

\begin{lemma}\label{app:lem:general-R-band}
We have
\begin{equation}\label{app:eq:general-R-band}
\tau_{\mathcal C}(pxp)=\varphi_\CA(x)
\qquad(x\in\CA_+),
\end{equation}
with equality in $[0,\infty]$. Hence,
\begin{equation}\label{app:eq:general-R-band-L2}
\|pXp\|_{2,\tau_{\mathcal C}}^2
\leq\varphi_\CA(X^*X)\qquad(X\in\CA).
\end{equation}
\end{lemma}
\begin{proof}
Let $\theta$ and $T$ be the dual action and the canonical operator-valued
weight of $\mathcal C$. The operator-valued calculation in
(\ref{eq:core-operator-valued-normalization}) remains valid for normal
faithful semifinite weights, so $T(p)=(\log2)1$.
Define $\Phi_p(x)=\tau_{\mathcal C}(pxp)$ for $x\in\CA_+$.
Since $\int_\R e^{-s}\mathds{1}_{[1/2,1]}(e^sh)\,\d s=h$, by
(\ref{eq:dual-action-H}) and the trace-scaling identity
$\tau_{\mathcal C}\circ\theta_s=e^{-s}\tau_{\mathcal C}$
\cite{GeneralRHaagerup1978II}, for $z\in\mathcal C_+$ we have
$$\Phi_p(T(z))=\tau_{\mathcal C}\left(z^{1/2}\left[\int_\R e^{-s}\mathds{1}_{[1/2,1]}(e^sh)\,\d s\right]z^{1/2}\right)=\tau_{\mathcal C}(z^{1/2}hz^{1/2})=\varphi_\CA(T(z)).$$
Taking $z=x^{1/2}px^{1/2}$, we have $T(z)=(\log2)x$ by
$\CA$-bimodularity, which proves (\ref{app:eq:general-R-band}).
Finally, since $(pXp)^*(pXp)\leq pX^*Xp$, we have
(\ref{app:eq:general-R-band-L2}).
\end{proof}

Extend $Q$ to $\mathcal C$ by the same coefficient formula
(\ref{app:eq:general-R-inner-map}). Since $u_n\in\CA_{\varphi_\CA}$, each
$u_n$ commutes with $h$ and with $p$. The restriction
$Q_p=Q|_{p\mathcal Cp}$ is therefore
unital, with unit $p$, and preserves $\tau_{\mathcal C}$. Its
implementation on $L^2(p\mathcal Cp,\tau_{\mathcal C})$ is a
self-adjoint contraction. Expanding the commutators, we have
\begin{equation}\label{app:eq:general-R-quadratic}
\|(1-Q_p)^{1/2}b\|_{2,\tau_{\mathcal C}}^2
=\frac14\sum_n\lambda_n
\bigl(\|[u_n,b]\|_{2,\tau_{\mathcal C}}^2
+\|[u_n^*,b]\|_{2,\tau_{\mathcal C}}^2\bigr)
\end{equation}
for $b\in L^2(p\mathcal Cp,\tau_{\mathcal C})$.

We next apply the partial-sum argument of
Lemma~\ref{lem:partial-sum-estimate} to the tracial algebra $p\mathcal Cp$.

\begin{lemma}\label{app:lem:general-R-partial}
Let $x\in(p\mathcal Cp)_+$ satisfy $\tau_{\mathcal C}(x)<\infty$, and assume that there is a constant
$0\leq C<\infty$ such that
\begin{equation}\label{app:eq:general-R-bounded-sums}
\sum_{k=0}^{n-1}Q_p^k(x)\leq Cp\qquad(n\geq1).
\end{equation}
Then, for every positive contraction $z\in p\mathcal Cp$ with
$\tau_{\mathcal C}(z)<\infty$,
\begin{equation}\label{app:eq:general-R-pairing}
|\tau_{\mathcal C}(xz)|^2\leq C\tau_{\mathcal C}(x)\|(1-Q_p)^{1/2}z\|_{2,\tau_{\mathcal C}}^2.
\end{equation}
\end{lemma}
\begin{proof}
The argument leading to (\ref{eq:cutoff-pairing-bound}) in the proof of
Lemma~\ref{lem:partial-sum-estimate} applies to
$(p\mathcal Cp,\tau_{\mathcal C})$, with $S=Q_p$, $\xi(b)=b$,
$\omega_x(b)=\tau_{\mathcal C}(xb)$, and $H_R$ replaced by $z$.
Indeed, $Q_p$ preserves $\tau_{\mathcal C}$ and is self-adjoint on
$L^2(p\mathcal Cp,\tau_{\mathcal C})$, while $\omega_x$ is a finite
normal positive functional. Hence we have (\ref{app:eq:general-R-pairing}).
\end{proof}

We now construct the cutoffs for the partial-sum estimate. We use the
logarithmic cutoffs of Proposition~\ref{app:prop:commutative-recurrence-model},
with Gaussian smoothing to handle the trace-scaling factor.

\begin{lemma}\label{app:lem:general-R-cutoffs}
There are positive contractions $a_n\in\CA$ such that
\begin{equation}\label{app:eq:general-R-weight-cutoff}
\begin{gathered}
a_n\to1\text{ strongly},\qquad \varphi_\CA(a_n)<\infty,\\
\varepsilon_n:=\frac12\sum_j\lambda_j
\bigl(\|[u_j,a_n]\|_{2,\varphi_\CA}^2
+\|[u_j^*,a_n]\|_{2,\varphi_\CA}^2\bigr)\longrightarrow0.
\end{gathered}
\end{equation}
The positive contractions $z_n=pa_np$ satisfy $z_n\to p$ strongly,
$\tau_{\mathcal C}(z_n)<\infty$, and
\begin{equation}\label{app:eq:general-R-corner-cutoff}
\|(1-Q_p)^{1/2}z_n\|_{2,\tau_{\mathcal C}}^2
\leq\frac{\varepsilon_n}{2}\longrightarrow0.
\end{equation}
\end{lemma}
\begin{proof}
As in the proof of
Proposition~\ref{app:prop:commutative-recurrence-model}, define
$$F_n(s)=f\left(\frac{\log(1+|s|^2)}{n}\right)\qquad(s\in\R^2).$$
Then $F_n\in C_c^\infty(\R^2)$, $0\leq F_n\leq1$, and
$F_n\nearrow1$ pointwise $(n\to\infty)$. By (\ref{app:eq:commutative-gradient}),
$$\|\nabla F_n\|_2^2\leq\frac{4\pi}{n}\int_0^\infty|f'(u)|^2\,\d u
\longrightarrow0\qquad(n\to\infty).$$
We use the unitary Fourier transform
$\widehat g(t)=(2\pi)^{-1}\int_{\R^2}e^{-it\cdot s}g(s)\,\d s$
for $g\in\mathcal S(\R^2)$, extended to $L^2(\R^2)$ by density.
Let $\eta(s)=(4\pi)^{-1}e^{-|s|^2/4}$ and define $f_n=F_n*\eta$.
Then $\widehat f_n(t)=e^{-|t|^2}\widehat{F_n}(t)$,
$f_n$ is a Schwartz function, $0\leq f_n\leq1$, and $f_n\nearrow1$
pointwise $(n\to\infty)$. Define
\begin{equation}\label{app:eq:general-R-scaled-integrals}
\begin{aligned}
L_n&=\int_{\R^2}(1+e^{-\ell(t)})|\widehat f_n(t)|^2\,\d t<\infty,\\
W_n&=\int_{\R^2}|t|^2(1+e^{-\ell(t)})|\widehat f_n(t)|^2\,\d t.
\end{aligned}
\end{equation}
Let $C_\ell=\sup_{t\in\R^2}(1+e^{-\ell(t)})e^{-2|t|^2}<\infty$.
By Plancherel and (\ref{app:eq:commutative-gradient}),
$$
\begin{aligned}
W_n&=\int_{\R^2}|t|^2(1+e^{-\ell(t)})e^{-2|t|^2}|\widehat{F_n}(t)|^2\,\d t
\leq C_\ell\|\nabla F_n\|_2^2\\
&\leq\frac{4\pi C_\ell}{n}\int_0^\infty|f'(u)|^2\,\d u
\longrightarrow0\qquad(n\to\infty).
\end{aligned}
$$

We next compute the relevant weight norms. Write $v_t=e^{it\cdot H}$
$(t\in\R^2)$ for the implementing unitaries of $\CA=N\rtimes_\alpha\R^2$. We take the
scalar normalization of the dual weight so
that the crossed-product $L^2$ formula reads
$$\varphi_\CA(X^*X)=\int_{\R^2}\rho\bigl(\alpha_{-t}(a_t^*a_t)\bigr)\,\d t
\qquad\text{with }X=(2\pi)^{-1}\int_{\R^2}a_tv_t\,\d t.$$
For coefficients $a_t\in M$, we have $\rho|_M=\tau$, and hence
\begin{equation}\label{app:eq:general-R-scaled-plancherel}
\varphi_\CA(X^*X)=\int_{\R^2}e^{-\ell(t)}\tau(a_t^*a_t)\,\d t.
\end{equation}
Only coefficients in $M$ are used below.
Let $y\in M\cap L^2(M,\tau)$ and $g\in L^2\cap L^\infty(\R^2)$ satisfy
$$\int_{\R^2}(1+|t|^2)(1+e^{-\ell(t)})|\widehat g(t)|^2\,\d t<\infty.$$
First assume that $\widehat g\in C_c^\infty(\R^2)$. Fourier inversion and
$v_ty=\alpha_t(y)v_t$ give
$$
\begin{aligned}
yg(H)&=(2\pi)^{-1}\int_{\R^2}\widehat g(t)yv_t\,\d t,\\
g(H)y&=(2\pi)^{-1}\int_{\R^2}\widehat g(t)\alpha_t(y)v_t\,\d t,\\
[u_j,g(H)]&=(2\pi)^{-1}\int_{\R^2}\widehat g(t)
\bigl(u_j-\alpha_t(u_j)\bigr)v_t\,\d t.
\end{aligned}
$$
By (\ref{app:eq:general-R-scaled-plancherel}) and
$\|\alpha_t(y)\|_2^2=e^{\ell(t)}\|y\|_2^2$, we have
\begin{equation}\label{app:eq:general-R-scaled-products}
\begin{aligned}
\|yg(H)\|_{2,\varphi_\CA}^2&=\|y\|_2^2
  \int_{\R^2}e^{-\ell(t)}|\widehat g(t)|^2\,\d t,\\
\|g(H)y\|_{2,\varphi_\CA}^2&=\|y\|_2^2
  \int_{\R^2}|\widehat g(t)|^2\,\d t,\\
\|[u_j,g(H)]\|_{2,\varphi_\CA}^2&=
 \int_{\R^2}e^{-\ell(t)}\|u_j-\alpha_t(u_j)\|_2^2
     |\widehat g(t)|^2\,\d t.
\end{aligned}
\end{equation}
The crossed-product $L^2$ isometry extends these identities to every $g$
satisfying the above conditions; see \cite{GeneralRHaagerup1978II}.
By (\ref{app:eq:general-R-scaled-orbits}), the last expression with $g=f_n$ is
at most $D_j^2W_n$, and the same bound holds for $u_j^*$.

Finally, we compress the cutoffs by finite-trace projections, since
$\tau(1)$ may be infinite. Take finite-trace projections $p_k\in M$
increasing strongly to $1$, and let
$\delta_k=\sum_j\lambda_j\|[u_j,p_k]\|_2^2$. Then $\delta_k\to0$: use
$u_j-1\in L^2(M,\tau)$, $p_k\to1$ strongly, and the dominating bound
$4d_j^2$. Take $k(n)\geq n$ with $L_n\delta_{k(n)}\leq1/n$, and let
$a_n=p_{k(n)}f_n(H)p_{k(n)}$.
Then $0\leq a_n\leq1$ and $a_n-1\to0$ strongly $(n\to\infty)$.
Since
$f_n\geq0$ is a Schwartz function, $\sqrt{f_n}\in L^2(\R^2)$.
Applying the second identity in (\ref{app:eq:general-R-scaled-products})
with $y=p_{k(n)}$ and $g=\sqrt{f_n}$, using its extension to
$L^2\cap L^\infty(\R^2)$, we have
$$\varphi_\CA(a_n)=\|f_n(H)^{1/2}p_{k(n)}\|_{2,\varphi_\CA}^2
=\tau(p_{k(n)})\int_{\R^2}f_n(s)\,\d s<\infty.$$
For $e=p_{k(n)}$ and $u\in\{u_j,u_j^*\}$, we have
$$[u,ef_n(H)e]=[u,e]f_n(H)e+e[u,f_n(H)]e+ef_n(H)[u,e].$$
Since $e\in\CA_{\varphi_\CA}$, we have
$\|eX\|_{2,\varphi_\CA},\|Xe\|_{2,\varphi_\CA}\leq\|X\|_{2,\varphi_\CA}$.
By (\ref{app:eq:general-R-scaled-products}) and
(\ref{app:eq:general-R-scaled-orbits}),
$$
\begin{aligned}
\|[u,e]f_n(H)e\|_{2,\varphi_\CA}^2
&\leq\|[u,e]\|_2^2\int_{\R^2}e^{-\ell(t)}|\widehat f_n(t)|^2\,\d t,\\
\|e[u,f_n(H)]e\|_{2,\varphi_\CA}^2&\leq D_j^2W_n,\\
\|ef_n(H)[u,e]\|_{2,\varphi_\CA}^2
&\leq\|[u,e]\|_2^2\int_{\R^2}|\widehat f_n(t)|^2\,\d t.
\end{aligned}
$$
Hence, by the Cauchy--Schwarz inequality,
$$\|[u,a_n]\|_{2,\varphi_\CA}^2
\leq3\bigl(L_n\|[u,e]\|_2^2+D_j^2W_n\bigr).$$
Since $W_n\to0$ and $\sum_j\lambda_jD_j^2<\infty$, using
$\|[u_j^*,e]\|_2=\|[u_j,e]\|_2$ and $L_n\delta_{k(n)}\leq1/n$ and
summing with weights $\lambda_j/2$, we have
$$
\varepsilon_n\leq3\left(L_n\delta_{k(n)}+W_n\sum_j\lambda_jD_j^2\right)\leq\frac3n+3W_n\sum_j\lambda_jD_j^2\longrightarrow0\qquad(n\to\infty).
$$
This proves (\ref{app:eq:general-R-weight-cutoff}).

Let $z_n=pa_np$. By (\ref{app:eq:general-R-band}),
$$\tau_{\mathcal C}(z_n)=\varphi_\CA(a_n)<\infty.$$
Moreover, $0\leq z_n\leq p$ and $z_n\to p$ strongly. Since
$[u_j,z_n]=p[u_j,a_n]p$, equations (\ref{app:eq:general-R-quadratic}) and
(\ref{app:eq:general-R-band-L2}) give
$$\|(1-Q_p)^{1/2}z_n\|_{2,\tau_{\mathcal C}}^2
\leq\frac14\sum_j\lambda_j
\bigl(\|[u_j,a_n]\|_{2,\varphi_\CA}^2
+\|[u_j^*,a_n]\|_{2,\varphi_\CA}^2\bigr)
=\frac{\varepsilon_n}{2}.$$
This proves (\ref{app:eq:general-R-corner-cutoff}).
\end{proof}

We can now identify the harmonic space.

\begin{proposition}\label{app:prop:general-R-fixed}
The fixed-point space of the map $Q$ in (\ref{app:eq:general-R-inner-map}) is
$$\har(Q,\CA)=M'\cap\CA.$$
\end{proposition}
\begin{proof}
As in the proof of Proposition~\ref{prop:fixed}, we only need to show that
$d=Q(aa^*)-aa^*=0$ for $a\in\har(Q,\CA)$; Kadison's inequality and
telescoping give
$$d\geq0,\qquad\sum_{k=0}^{r-1}Q^k(d)\leq\|a\|^21\qquad(r\geq1).$$
Suppose that $d\ne0$. By (\ref{app:eq:general-R-band}) and faithfulness,
$\tau_{\mathcal C}(pdp)=\varphi_\CA(d)>0$, so $pdp\ne0$.
By semifiniteness of $\tau_{\mathcal C}$, there exists $0\ne x\leq pdp$ with
$\tau_{\mathcal C}(x)<\infty$. Since $Q_p^k(pdp)=pQ^k(d)p$, we have
$$\sum_{k=0}^{r-1}Q_p^k(x)\leq
p\left(\sum_{k=0}^{r-1}Q^k(d)\right)p\leq\|a\|^2p.$$
Let $z_n=pa_np$, with $a_n$ as in
Lemma~\ref{app:lem:general-R-cutoffs}. Applying
(\ref{app:eq:general-R-pairing}) and (\ref{app:eq:general-R-corner-cutoff}),
we have
$$|\tau_{\mathcal C}(xz_n)|^2
\leq\frac{\|a\|^2}{2}\tau_{\mathcal C}(x)\varepsilon_n
\longrightarrow0.$$
Since $z_n\to p$ strongly and $\tau_{\mathcal C}(x)<\infty$, the
left-hand side tends to $\tau_{\mathcal C}(x)^2$, a contradiction.
Hence $d=0$. By the commutator argument at the end of the proof of
Proposition~\ref{prop:fixed}, we have $a\in M'\cap\CA$, since the $u_n$
generate $M$. The reverse inclusion follows from
(\ref{app:eq:general-R-inner-map}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{app:letterthm semifinite R2}]
By Proposition~\ref{app:prop:general-R-fixed}, $\har(Q,\CA)=M'\cap\CA$.
Since $Q$ is a countable convex combination of unitary conjugations from
$M$, by the Ces\`aro averaging argument in the proof of
Theorem~\ref{letterthm relative bicentralizer} we have the weak Dixmier
property for $M\subset\CA$.
\end{proof}

\subsection{Proof of Theorem~\ref{app:letterthm general R action}.}
\label{app:sec:general-R-general}

\begin{proof}
Fix a normal faithful state $\phi$ on $\mathcal M$ and let $\rho=\phi\circ E$.
Let $M=c_\phi(\mathcal M)\subset N=c_\rho(\mathcal N)$, with the normal
faithful expectation $\widehat E:N\to M$ induced by $E$ and the canonical
trace $\tau$ on $M$. Write $w_r$ for the common implementing unitaries,
$\theta$ for the dual action, and $\CA=\mathcal N\rtimes_\alpha\R$.

By equivariance of $E$ and
\cite[Lemmas~1.4.3--1.4.4]{Connes1973Classification},
$$c_t(r):=(D(\rho\circ\alpha_{-t}):D\rho)_r
=(D(\phi\circ\alpha_{-t}|_{\mathcal M}):D\phi)_r\in\mathcal M.$$
The canonical extension $\widetilde\alpha$ to $N$ satisfies
$\widetilde\alpha_t|_{\mathcal N}=\alpha_t$ and
$\widetilde\alpha_t(w_r)=c_t(r)w_r$. It commutes with $\theta$, and its
restriction to $M$ is the canonical extension of $\alpha|_{\mathcal M}$,
so it preserves $\tau$; see
\cite[Propositions~12.1--12.2]{HS90}.
It is ultraweakly continuous, as follows from the standard implementation
$V_t$ of $\alpha$ and the implementation $(U_t\xi)(r)=c_t(-r)^*V_t\xi(r)$,
using continuity of $c_t(r)$.

Define $\beta_{(t,s)}=\widetilde\alpha_t\theta_s$. Then
$$\beta_{(t,s)}(M)=M,\qquad
\tau\circ\beta_{(t,s)}|_M=e^{-s}\tau\qquad((t,s)\in\R^2).$$
Since $M$ has separable predual, Theorem~\ref{app:letterthm semifinite R2}
applies to $M\subset N$, $\tau$, $\widehat E$, and $\beta$, with
$\ell(t,s)=-s$. Hence $M\subset N\rtimes_\beta\R^2$ has the weak
Dixmier property. Let $\mu_s\in N\rtimes_\beta\R^2$ implement $\theta$.
Since $\mu_sM\mu_s^*=M$, by further Ces\`aro averaging under
$(\operatorname{Ad}\mu_s)_{s\in\R}$ we have the weak Dixmier property for
$M\rtimes_\theta\R\subset N\rtimes_\beta\R^2$.

By Takesaki duality \cite[Theorem~4.5]{GeneralRTakesaki1973} and proper
infiniteness of $\mathcal M$, we have
$$\begin{gathered}
M\rtimes_\theta\R\cong\mathcal M\bar\otimes B(L^2\R)\cong\mathcal M,\\
N\rtimes_\beta\R^2\cong\CA\bar\otimes B(L^2\R)\cong\CA.
\end{gathered}$$
Since $c_t(r)\in\mathcal M$, these identifications can be taken
compatibly with the inclusions. Hence $\mathcal M\subset\CA$ has the
weak Dixmier property, which finishes the proof.
\end{proof}

\bibliographystyle{alphaurl}
\bibliography{refv8}
\end{document}